\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\FB}{\mathrm{FB}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\BO}{\mathrm{BO}}
\newcommand{\RO}{\mathrm{RO}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\esssup}{\operatorname{ess\,sup}}

\title{\textbf{The Exact Efficiency Bound for the\\
Random-Offerer Mechanism in Bilateral Trade}}

\author{
Heyang Shang\\
Tsinghua University\\
\texttt{shanghy22@mails.tsinghua.edu.cn}
}

\date{}

\begin{document}

\maketitle

\begin{abstract}
We determine the exact worst-case efficiency of the random-offerer mechanism in bilateral trade relative to the first-best gains from trade. Let $\cH(x) = -x\log x - (1-x)\log(1-x)$ denote the binary entropy function. We prove that for every pair of independent nonnegative seller cost and buyer value distributions with finite positive first-best gains from trade $\FB$, and under every measurable profit-maximizing tie-breaking rule (including randomized tie-breaking), the expected gains from trade $\RO$ of the random-offerer mechanism satisfy the strict inequality
\[
\frac{\RO}{\FB} > \rho_* := \min_{M,N \ge 2} \frac{1 + \log N}{2\bigl[\cH(1/M) + N\cH(1/N)\bigr]} = 0.403008508421110033567607\ldots.
\]
Conversely, for every pair of real numbers $M, N \ge 2$, we construct an explicit family of finite-support independent distributions with unique positive-profit optimal offers whose ratio $\RO/\FB$ converges to the expression on the right-hand side; taking the minimizing pair $(2, N_*)$ establishes that $\rho_{\RO} := \inf_{0 < \FB < \infty} \RO/\FB = \rho_*$. Our proof is purely analytic and rests on an exact equivalence between general bilateral-trade markets and fixed-offer markets in which all buyers offer $0$ and all sellers offer $1$. Inducting on the number of two-way trade pairs reduces any minimal finite counterexample to such a fixed-offer market via a single-sided convex deficit polyline and a tangent-extension inequality across buyer-offer switches.
\end{abstract}

\section{Introduction}

Bilateral trade is a fundamental model for studying economic efficiency under private information and incentive constraints. A seller owns a single indivisible item, and a buyer wishes to acquire it. Their cost $S \ge 0$ and value $B \ge 0$ are drawn independently from publicly known distributions, while each agent privately observes only their own realization. Trade generates positive social surplus $B - S$ whenever the buyer's value exceeds the seller's cost. Without strategic constraints, trading whenever $B \ge S$ achieves the first-best gains from trade $\FB := \E[(B - S)_+]$. The classical impossibility theorem of Myerson and Satterthwaite~\cite{MyersonSatterthwaite1983}, however, shows that under mild overlapping-support conditions, no mechanism can achieve full efficiency while simultaneously satisfying Bayesian incentive compatibility, individual rationality, and weak budget balance. This motivates a central quantitative question in mechanism design: what fraction of the first-best gains from trade can simple, incentive-compatible mechanisms guarantee in the worst case?

Because the second-best mechanism maximizing expected gains from trade subject to incentive and budget constraints depends intricately on both distributions, substantial attention has focused on simple posted-price and one-sided offering protocols. The \emph{random-offerer mechanism}, introduced by Br\"ustle, Cai, Wu, and Zhao~\cite{BrustleCaiWuZhao2017}, selects the seller or the buyer with equal probability $1/2$ to post a take-it-or-leave-it price maximizing their own expected profit, which the other agent accepts whenever doing so yields nonnegative utility. Br\"ustle et al.~\cite{BrustleCaiWuZhao2017} showed that the random-offerer mechanism achieves at least $1/2$ of the second-best gains from trade. Here we study its worst-case efficiency relative to the first-best benchmark,
\[
\rho_{\RO} := \inf_{0 < \FB < \infty} \frac{\RO}{\FB},
\]
where the infimum ranges over all pairs of independent nonnegative seller cost and buyer value distributions with finite positive first-best welfare, and over all measurable profit-maximizing offer choices.

Unlike the $1/2$ guarantee relative to the second-best benchmark, the random-offerer mechanism cannot retain half of the first-best gains from trade. Cai, Goldner, Ma, and Zhao~\cite{CaiGoldnerMaZhao2021} constructed bilateral trade instances with $\RO/\FB < 1/2$, and Babaioff, Dobzinski, and Kupfer~\cite{BabaioffDobzinskiKupfer2021} independently gave an explicit family with ratio below $0.495$. Using AI-guided evolutionary search paired with discrete equal-revenue buyer distributions, Cai, Gupta, Li, and Mehta~\cite{CaiGuptaLiMehta2026} found instances with $\FB/\RO \ge 2.0749$, corresponding to $\RO/\FB \le 0.481951$. Jo~\cite{Jo2026} subsequently constructed an analytic family lowering the upper bound to $0.460242308\ldots$, and Shang and Chen~\cite{ShangChen2026} introduced recursively nested hyperbolic seller distributions with downward buyer transport to push the upper bound down to $0.436943488\ldots$.

On the lower-bound side, Deng, Mao, Sivan, and Wang~\cite{DengMaoSivanWang2022} established the first constant-factor guarantee, $\rho_{\RO} \ge 1/8.23 \approx 0.121507$. Fei~\cite{Fei2022} improved this lower bound to $1/3.15 \approx 0.317844$, Hartline and Wang~\cite{HartlineWang2025} developed a geometric analysis of gains from trade, and Jo~\cite{Jo2026} improved the lower bound to $1/\pi \approx 0.318310$ by extending the lattice Lagrangian method of Liu, Qin, Ren, and Wang~\cite{LiuQinRenWang2026}. Most recently, Bei, Wu, and Zhou~\cite{BeiWuZhou2026} proved a tight $1/e$-approximation ($\approx 0.367879$) for a generalized random-offerer mechanism in matching markets, yielding $\rho_{\RO} \ge 1/e$ in bilateral trade. Despite this rapid convergence from both sides, a gap between $1/e \approx 0.367879$ and $0.436943$ remained open, and it was unknown whether single-item bilateral trade admits a strictly better guarantee than general matching markets.

\subsection{Our result}

We close this gap completely and determine the exact value of $\rho_{\RO}$, together with a closed-form variational formula in terms of the binary entropy $\cH(x) := -x\log x - (1-x)\log(1-x)$, strict non-attainability for every positive-welfare market, and finite-support approachability.

\medskip
\noindent\textbf{Main result} (Theorems~\ref{thm:main-lower} and~\ref{thm:main-upper})\textbf{.}
\emph{Define}
\begin{equation}\label{eq:intro-variational}
\rho_* := \frac{\lambda_*}{2} := \min_{M,N \ge 2} \frac{1 + \log N}{2\bigl[\cH(1/M) + N\cH(1/N)\bigr]}.
\end{equation}
\emph{The minimum in~\eqref{eq:intro-variational} is uniquely attained at $M_* = 2$ and $N_* = 1/\tau_* > 2$, where $\tau_* \in (0, 1/2)$, $\lambda_* \in (0, 1)$, and $h_* := \lambda_*\log 2$ are uniquely determined by the critical system}
\begin{equation}\label{eq:intro-system}
\tau_* + \lambda_* \log(1 - \tau_*) = 0, \qquad \tau_* - (1 - \lambda_*)\log \tau_* = \lambda_* \log 2.
\end{equation}
\emph{Numerically, $\rho_* = 0.403008508421110033567607\ldots$. Moreover:}
\begin{enumerate}
\item \emph{\textbf{Strict universal lower bound:} For every pair of independent nonnegative seller cost and buyer value distributions satisfying $0 < \FB < \infty$, and for every measurable profit-maximizing offer selection (including randomized tie-breaking),}
\[
\frac{\RO}{\FB} > \rho_*.
\]
\item \emph{\textbf{Finite-support approachability:} For every pair of real numbers $M, N \ge 2$ and every $\eta > 0$, there exist independent finite-support nonnegative seller cost and buyer value distributions such that every type with positive optimal profit has a unique profit-maximizing offer, $0 < \FB < \infty$, and}
\[
\left|\frac{\RO}{\FB} - \frac{1 + \log N}{2\bigl[\cH(1/M) + N\cH(1/N)\bigr]}\right| < \eta.
\]
\end{enumerate}
\emph{Consequently, $\rho_{\RO} = \rho_* = 0.403008508421110033567607\ldots$.}
\medskip

Table~\ref{tab:critical-parameters} summarizes the exact critical parameters characterizing the worst-case limit. Under the reciprocal $\FB/\RO$ approximation convention used by Cai et al.~\cite{CaiGuptaLiMehta2026}, the exact worst-case approximation factor of the random-offerer mechanism in bilateral trade is $1/\rho_* = 2.481337201189\ldots$.

\begin{table}[ht]
\centering
\begin{tabular}{ll}
\toprule
Parameter & Value \\
\midrule
$\tau_*$ & $0.361094140032098628954565\ldots$ \\
$N_* = 1/\tau_*$ & $2.769360917218613726925862\ldots$ \\
$\lambda_*$ & $0.806017016842220067135214\ldots$ \\
$h_* = \lambda_*\log 2$ & $0.558688422707522784805092\ldots$ \\
$\rho_* = \lambda_*/2$ & $0.403008508421110033567607\ldots$ \\
$1/\rho_*$ & $2.481337201189448009893280\ldots$ \\
\bottomrule
\end{tabular}
\caption{Critical parameters for the exact worst-case ratio of the random-offerer mechanism.}
\label{tab:critical-parameters}
\end{table}

Three qualitative aspects of our result deserve emphasis:
\begin{itemize}
\item \emph{Separation from matching markets.} Because $\rho_* \approx 0.403009 > 1/e \approx 0.367879$, single-item bilateral trade is strictly more efficient under the random-offerer mechanism than general matching markets, where Bei, Wu, and Zhou~\cite{BeiWuZhou2026} showed that $1/e$ is tight.
\item \emph{No distributional regularity or tie-breaking assumptions.} The strict inequality $\RO > \rho_* \FB$ holds without assuming continuous densities, bounded supports, or finite seller expectation $\E[S] < \infty$ (finiteness of $\FB$ automatically implies $\E[B] < \infty$ once $\Prob(S \le K) > 0$ for some $K$), and applies to all measurable deterministic or randomized profit-maximizing offer selections. Meanwhile, the approaching finite-support markets have unique optimal offers at all positive-profit types, making $\rho_{\RO}$ invariant to the tie-breaking rule.
\item \emph{Purely analytic proof.} Every step of our proof can be verified by hand without computer grid searches, interval-arithmetic branch-and-bound, or numerical root approximations. All constant comparisons rely only on four elementary rational bounds derived from a two-term integral expansion of the logarithm in Appendix~\ref{app:constants}.
\end{itemize}

\subsection{Overview of the proof and construction}

To establish $\SO + \BO \ge \lambda_* \FB$, the fundamental difficulty is the global coupling between the two offering directions: a seller distribution that forces low buyer-offering surplus near one end of the market also constrains the seller's own optimal offers, while a reflected hard structure at the opposite end creates a symmetric seller-offering deficit. The question is whether intermediate trades across the middle of the market must always generate enough surplus to pay for both endpoint deficits simultaneously.

\paragraph{1. Equivalence with fixed-offer markets and the two critical platforms (Section~\ref{sec:fixed-offer}).}
We begin by isolating the simplest nontrivial regime: normalized markets on $[0, 1]$ in which the seller cumulative function $F$ has a unit atom at $0$ and obeys the profit cap $(1-s)F(s) \le 1$ on $[0, 1)$, while the buyer upper-tail function $Q(s) = \widetilde{F}(1-s)$ comes from reflecting another cumulative function $\widetilde{F}$ in the same class $\cP$. Under adverse tie-breaking, every buyer offers $0$ and every seller offers $1$.

Why do such \emph{fixed-offer markets} govern general markets? Suppose we compress an existing single-end hard market of unit seller mass into the atom at cost $0$ and attach an outer pair $(F, \widetilde{F}) \in \cP \times \cP$ of total seller mass $m_F = F(1^-) > 1$. In the small-scale limit, the single-end buyer-offering deficit $r = \lambda\FB_0 - \BO_0$ updates via the affine contraction
\[
r \longmapsto \frac{r + \lambda\cW(F, \widetilde{F}) - g_{\widetilde{F}}}{m_F},
\]
whose fixed point is $\bigl(\lambda\cW(F, \widetilde{F}) - g_{\widetilde{F}}\bigr)/(m_F - 1)$, where $g_{\widetilde{F}} = \int_0^1 \widetilde{F}$ and $\cW(F, \widetilde{F}) = \int_0^1 F(s)\widetilde{F}(1-s)\,ds$. Attaching two symmetric copies of this recursive end to the two sides of a central fixed-offer market $(A, \widetilde{A}) \in \cP \times \cP$ leaves total net surplus $g_A + g_{\widetilde{A}} - \lambda\cW(A, \widetilde{A}) - 2r$. Thus $\SO + \BO \ge \lambda\FB$ can hold universally \emph{if and only if} the maximum single-end recursive deficit does not exceed half of the minimum central surplus (the \emph{fixed-offer criterion}, Equation~\eqref{eq:fixed-offer-criterion}).

Testing truncated hyperbolic \emph{platforms} $F_M(s) = \min\{M, 1/(1-s)\}$ yields the exact convolution identity $\cW(F_M, F_N) = M\cH(1/M) + N\cH(1/N)$ whenever $1/M + 1/N \le 1$. Substituting $(F_M, F_N)$ on the end and $(F_N, F_N)$ in the center immediately yields the variational upper bound~\eqref{eq:intro-variational}. Maximizing binary entropy selects $M_* = 2$ for the recursive end, and minimizing over $N$ selects $N_* = 1/\tau_*$ for the central bridge, equating both sides of the fixed-offer criterion to $h_* = \lambda_*\log 2$. In Section~\ref{subsec:platform-stopping}, we prove that $(F_2, F_{N_*})$ and $(F_{N_*}, F_{N_*})$ are indeed the exact extremizers over \emph{all} pairs in $\cP \times \cP$. Both extremality proofs rest on a single observation---the \emph{zero-residual-weight lemma} (Lemma~\ref{lem:zero-weight}): when integrating a nondecreasing function against a weight that changes sign from nonnegative to nonpositive with zero total integral on $[c, 1]$, the integral is nonpositive, so the worst-case cumulative function saturates its hyperbolic cap up to $c$ and stays flat thereafter. For the single-end deficit, the remaining weight after $1/2$ integrates to $\log 2 = h_*/\lambda_*$, stopping the platform at $1/2$ ($M_* = 2$); for the central surplus, the weight $1/s - 1/\lambda_*$ has zero integral on $[1-\tau_*, 1]$, stopping the platform at $1-\tau_*$ ($N_* = 1/\tau_*$).

\paragraph{2. Why a minimal finite counterexample must be a fixed-offer market (Section~\ref{sec:minimal-counterexample}).}
To prove sufficiency for arbitrary markets with non-constant offers, we pass to finite-support markets and strengthen the target inequality symmetrically at both extremes by reserving $h_*$ times the lowest seller's and highest buyer's optimal profits:
\[
\SO + \BO - \lambda_* \FB \ge h_* m_0 U(s_0) + h_* m_T P(T).
\]
We prove this strengthened inequality by induction on the number $k$ of \emph{two-way trade pairs}---support pairs $(s, v)$ that trade under both buyer-offering ($s \le p(v)$) and seller-offering ($a(s) \le v$). By monotonicity of optimal offers, every finite market with positive welfare possesses a \emph{mutually optimal offer pair} $p(v_*) = s_*$ and $a(s_*) = v_*$, which we normalize to $s_* = 0$, $v_* = 1$, $F(0) = Q(1) = 1$. If there are neither negative seller costs nor buyer values above $1$, the market is already a fixed-offer market in $\cP \times \cP$ and is settled by Section~\ref{sec:fixed-offer}.

Otherwise, by reflection symmetry we may assume negative seller costs exist ($s_0 < 0$). We perform a one-sided surgery: collapse all nonpositive seller costs $(-\infty, 0]$ into a unit atom at $0$, keep all positive seller costs and high buyer rows ($v \ge 1$), and replace all low buyer rows ($v < 1$) by an arbitrary finite-support measure $\nu$ on $(0, 1)$ obeying the seller-incentive tail cap $\nu([x, 1)) \le 1/x - 1$. All surviving high-row buyers and nonnegative sellers retain their exact optimal offers; high-row surplus drops by $(1 + \beta_*)M$, where $\beta_* = 1 - \lambda_*$ and $M = \int_{s \le 0} (-s)\,dF(s)$ is the collapsed negative-cost depth; and the supremum of the new low-row deficit over $\nu$ equals $b(G) := h_* + \int_0^1 [\lambda_* G(x) - x]_+ x^{-2}\,dx$. Crucially, every two-way trade pair between a negative cost $s < 0$ and buyer $1$ disappears, while no new two-way trade pairs are created. Thus the new market has at most $k$ two-way trade pairs, and the inductive step reduces completely to a single one-sided bound on the original low-row deficit $\Phi$:
\[
\Phi \le (1 + \beta_*)M + b(G).
\]
This one-sided reduction completely eliminates the need for any separate global analysis when seller acceptance thresholds exceed the terminal buyer offer.

\paragraph{3. Convex deficit polylines and moving reference offer curves (Section~\ref{sec:reference-curves} and Appendix~\ref{app:tangent-extension}).}
To bound $\Phi$, we temporarily merge the high rows to $1$, fix the seller acceptance thresholds $d_i < x_i$ at the low buyer rows $x_i$, and maximize the low-row deficit over all row masses $\omega_i \ge 0$ compatible with seller optimality. A top-down/bottom-up dynamic program (Proposition~\ref{prop:polyline-duality}) reveals that every row is either deleted or filled to capacity, and the exact maximum deficit as a function of the top-row location is a convex polyline $X$ updated at each trial $(x, d)$ by
\[
\rho \longleftarrow \max\left\{\rho,\ \frac{X(x) + L(x, d)}{x - d}\right\},
\]
and realized by an actual finite buyer distribution.

A subtlety revealed by the two critical platforms is that at $N = 2$, the ordinary area bound $H(v) := \beta_* V(v) + W_B(v) - X(v) \ge h_* P(v)$ is strictly looser than the arrival height required to prevent the next slope update from exceeding $h_* F(v^-)$. To maintain both slope and height simultaneously, for each candidate buyer offer $p$ with $\pi = F(p) > 0$ we introduce an explicit convex \emph{reference offer curve}
\[
Y_p(v) = h_*(v - p)\pi + \beta_* V(p) + J(p, \pi) + (v - p)\int_p^v \frac{[\lambda_*(V(s) - V(p)) - (s - p)\pi]_+}{(s - p)^2}\,ds,
\]
where $J(p, \pi) = \int_{-\infty}^p \min(F(s), h_*\pi)\,ds$ records the distance to $p$ of the cheapest $h_*\pi$ seller mass. Whenever $p = p(v)$, $Y_p$ simultaneously satisfies $Y_p'(v) \le h_* F(v^-)$ and $Y_p(v) \le \beta_* V(v) + W_B(v) - h_* P(v)$. Inducting on the number of trials for polylines with at most $k$ internal trade pairs then splits cleanly at the final lifting trial $(t, d)$:
\begin{itemize}
\item When $p(t) < d$, prefix markets have at most $k$ two-way trade pairs and supply the ordinary area bound $H \ge h_* P$ up to $t$. Combining the upper-tail average threshold with a half-point chord bounds the new slope $\rho(t) \le h_* F(t^-)$ (Section~\ref{subsec:slope-proof}); if a later terminal buyer offer covers the threshold ($p(t) < d \le p(v)$), applying the zero-residual-weight lemma once more reduces positive costs to a platform $F_K$ ($K \le 1/(1-\tau_*)$), where the opposing effects of the buyer's accepted mass $\pi = F(p(t))$ on slope and arrival height yield $X(v) \le Y_{p(v)}(v)$ (Section~\ref{subsec:delayed-height}).
\item When $d \le p(t) \le p(v)$, propagation from $t$ to $v$ reduces to a deterministic \emph{tangent-extension inequality} between two reference curves when the buyer's optimal offer jumps from $p = p(t)$ to $q = p(v)$:
\[
Y_p(t) + (v - t)Y_p'(t) \le Y_q(v).
\]
In Appendix~\ref{app:tangent-extension}, we prove this inequality (and show it is necessary for the polyline invariant) by moving the origin to the intersection $b$ of the two profit caps, redistributing the atom at the old endpoint so that the old and new upper tails have \emph{equal integrals} past a cutoff $c$---canceling all seller costs beyond $c$ via the zero-residual-weight lemma---and closing the remaining scalar comparison on $b \le \beta_*$ and $b \ge \beta_*$ with elementary logarithmic chords.
\end{itemize}

\paragraph{4. General distributions, strictness, and two-ended hard instances (Section~\ref{sec:general} and Appendix~\ref{app:necessity}).}
Section~\ref{sec:general} transfers the finite-market polyline bounds to arbitrary seller distributions by upward grid rounding preserving selected optimal buyer offers, and then to arbitrary buyer distributions via a countable dense trial sequence containing all discontinuities of the seller acceptance-length map $d(v)$, yielding the sharpened expectation inequality
\[
\E\Bigl[W_B(B) + \min\bigl\{W_S(B),\, V(B) - h_* P(B)\bigr\}\Bigr] \ge \lambda_* \FB.
\]
Near the essential supremum of $B$, missed seller-offering surplus $V(v) - W_S(v)$ vanishes relative to $v$ whereas $h_* P(v)$ grows linearly, forcing the minimum to be strictly smaller than $W_S(B)$ with positive probability and proving strictness $\RO > \rho_* \FB$. Finally, Appendix~\ref{app:necessity} constructs the matching finite-support markets for any $(M, N)$ by iterating single-ended compression and reflecting two identical ends across a central bridge.

\subsection{Related work}

\paragraph{Second-best and posted-price approximations in bilateral trade.}
Following Myerson and Satterthwaite~\cite{MyersonSatterthwaite1983}, a large literature in economics and algorithmic game theory has studied how well incentive-compatible, individually rational, and budget-balanced mechanisms can approximate first-best or second-best gains from trade; see, e.g., McAfee~\cite{McAfee1992} and Blumrosen and Mizrahi~\cite{BlumrosenMizrahi2016}. For dominant-strategy posted-price mechanisms---where a fixed price is posted using prior knowledge without eliciting reports---Blumrosen and Mizrahi~\cite{BlumrosenMizrahi2016}, Cai, Goldner, Ma, and Zhao~\cite{CaiGoldnerMaZhao2021}, Fei~\cite{Fei2022}, and Kang, Pernice, and Vondr\'ak~\cite{KangPerniceVondrak2022} established tight or near-tight approximation bounds under general and regular priors. Very recently, Liu, Qin, Ren, and Wang~\cite{LiuQinRenWang2026} resolved a long-standing question by proving that the optimal Bayesian incentive-compatible, individually rational, budget-balanced (second-best) mechanism always achieves at least $1/2$ of the first-best gains from trade.

\paragraph{The random-offerer mechanism in bilateral trade and matching markets.}
Unlike fixed-price mechanisms, the random-offerer mechanism requires no prior-dependent price computation by a central designer: each agent simply posts their optimal monopoly or monopsony price when selected. Br\"ustle, Cai, Wu, and Zhao~\cite{BrustleCaiWuZhao2017} showed that random-offerer achieves at least $1/2$ of the second-best gains from trade. Combining their theorem black-box with the $1/2$ first-best guarantee of Liu et al.~\cite{LiuQinRenWang2026} yields $\rho_{\RO} \ge 1/4$. Direct analyses against the first-best benchmark progressed from $1/8.23$~\cite{DengMaoSivanWang2022} to $1/3.15$~\cite{Fei2022}, geometric duality characterizations~\cite{HartlineWang2025}, $1/\pi$~\cite{Jo2026}, and $1/e$~\cite{BeiWuZhou2026}. In particular, Bei, Wu, and Zhou~\cite{BeiWuZhou2026} proved that for generalized random-offerer mechanisms in multi-agent matching markets, $1/e$ is exact. Our theorem shows that in classical two-agent bilateral trade, the absence of cross-agent matching competition raises the tight constant strictly from $1/e \approx 0.367879$ to $\rho_* \approx 0.403009$.

\paragraph{Recursive hard instances.}
Early upper-bound constructions for $\rho_{\RO}$ used single-scale discrete or power-law/hyperbolic distributions~\cite{CaiGoldnerMaZhao2021,BabaioffDobzinskiKupfer2021,CaiGuptaLiMehta2026,Jo2026}. Shang and Chen~\cite{ShangChen2026} observed that embedding scaled copies of a seller distribution into the lowest-cost atom beneath a hyperbolic cap while transporting an equal-revenue $u^{-2}$ buyer density downward preserves inner-layer deficits across arbitrarily small scales, yielding a closed-form geometric recurrence with limiting ratio $0.436943488\ldots$ and optimal inner mass $q_* = (\sqrt{5}-1)/2$. That construction, however, remained one-sided: seller-offering welfare was paid entirely at a single outer boundary atom. By coupling \emph{two} symmetric recursive ends (where the optimal inner mass shifts from $(\sqrt{5}-1)/2$ to $1/M_* = 1/2$) across a central hyperbolic bridge $F_{1/\tau_*}$ so that both ends share the same macroscopic cross-market incentives, our Appendix~\ref{app:necessity} eliminates the one-sided boundary overhead and reaches the universal lower bound $\rho_* \approx 0.403009$.

\paragraph{Organization.}
Section~\ref{sec:model} introduces the bilateral-trade model, tie-breaking reductions, and conditional welfare notation. Section~\ref{sec:fixed-offer} formulates the fixed-offer criterion, derives $\rho_*$, and proves the fixed-offer inequalities via the zero-residual-weight lemma. Section~\ref{sec:minimal-counterexample} reduces minimal finite counterexamples to fixed-offer markets and derives the convex deficit polyline. Section~\ref{sec:reference-curves} constructs the reference offer curves $Y_p$ and proves the one-sided polyline lemma. Section~\ref{sec:general} transfers the bound to arbitrary distributions and establishes strictness. Detailed proofs of the tangent-extension inequality across offer switches, the rational constant bounds, and the finite-support hard-instance constructions are given in Appendices~\ref{app:tangent-extension}, \ref{app:constants}, and~\ref{app:necessity}, respectively.

\section{Model and Preliminaries}\label{sec:model}

\subsection{Bilateral trade}

Consider a seller who owns an indivisible item and a buyer who wishes to purchase it. The seller's cost $S \ge 0$ and the buyer's value $B \ge 0$ are independent, almost surely finite real-valued random variables on a probability space, with cumulative distribution functions $F(p) := \Prob(S \le p)$ and $F_B(p) := \Prob(B \le p)$, respectively. Let $Q(p) := \Prob(B \ge p)$ denote the buyer's closed upper-tail probability function. Note that $F$ is nondecreasing and right-continuous, whereas $Q$ is nonincreasing and left-continuous. Both distributions are common knowledge, while $S$ is privately observed by the seller and $B$ by the buyer. We allow arbitrary distributions, including atoms, continuous or singular components, and unbounded supports. Throughout, receiving agents accept indifferent offers: an offer at price $p$ is accepted by the buyer if $B \ge p$ and by the seller if $S \le p$.

Agents have quasilinear utilities. When trade occurs at price $p$, the buyer obtains utility $B - p$ and the seller obtains utility $p - S$, so the realized gains from trade are $B - S$ regardless of $p$; when no trade occurs, both utilities are $0$.

\subsection{Efficiency benchmarks, tie-breaking, and the random-offerer mechanism}

\paragraph{First-best gains from trade.}
The first-best benchmark trades whenever $B \ge S$ and achieves expected gains from trade
\[
\FB := \E[(B - S)_+], \qquad (x)_+ := \max\{x, 0\}.
\]
Throughout the paper, we restrict attention to distribution pairs satisfying $\FB < \infty$. If $\FB = 0$, then $B \le S$ almost surely, so every individually rational trade has $B = S$ and produces zero gains from trade. Our main theorem addresses all markets with $0 < \FB < \infty$.

\paragraph{Seller-offering and buyer-offering mechanisms.}
When selected to offer, a seller of cost $s \ge 0$ chooses a price $p$ maximizing expected profit $(p - s)Q(p)$, and a buyer of value $v \ge 0$ chooses a price $p$ maximizing expected profit $(v - p)F(p)$. Define the optimal profit functions
\begin{equation}\label{eq:optimal-profits}
U(s) := \sup_{p \ge s} (p - s)Q(p), \qquad P(v) := \sup_{0 \le p \le v} (v - p)F(p).
\end{equation}
Offers $p < s$ for the seller (or $p > v$ for the buyer) yield nonpositive profit and are dominated by offering one's own type, which yields profit $0$; for a buyer with $v \ge 0$, offers $p < 0$ are likewise dominated by $p = 0$ since $S \ge 0$.

Because optimal offers need not be unique, a general profit-maximizing tie-breaking rule consists of a Markov kernel (or, in the deterministic case, a Borel-measurable selector) assigning to each seller cost $s$ a probability distribution over $\arg\max_{p \ge s}(p - s)Q(p)$ and to each buyer value $v$ a probability distribution over $\arg\max_{0 \le p \le v}(v - p)F(p)$ (provided these maximizer sets are nonempty). The next lemma shows that finiteness of $\FB$ guarantees the existence of well-defined \emph{adverse} deterministic optimal offers---the highest optimal seller price and the lowest optimal buyer price---which are monotone, measurable, and simultaneously minimize $\SO$ and $\BO$ over all measurable deterministic or randomized tie-breaking rules.

\begin{lemma}[Existence and reduction to adverse optimal offers]\label{lem:adverse-offers}
Assume $S \ge 0$ and $B \ge 0$ are independent with $\FB = \E[(B - S)_+] < \infty$. Then:
\begin{enumerate}
\item $\E[B] < \infty$, and consequently $\lim_{p \to \infty} p Q(p) = 0$.
\item For every $v \ge 0$, the set $\arg\max_{0 \le p \le v} (v - p)F(p)$ is nonempty and closed. Define the \emph{adverse buyer offer} $p(v)$ by setting $p(v) := \min \arg\max_{0 \le p \le v} (v - p)F(p)$ whenever $P(v) > 0$, and $p(v) := v$ whenever $P(v) = 0$.
\item For every $s \ge 0$, the set $\arg\max_{p \ge s} (p - s)Q(p)$ is nonempty and compact whenever $U(s) > 0$ (and contains $s$ when $U(s) = 0$). Define the \emph{adverse seller offer} $a(s)$ by setting $a(s) := \max \arg\max_{p \ge s} (p - s)Q(p)$ whenever $U(s) > 0$, and $a(s) := s$ whenever $U(s) = 0$.
\item Both $p : [0, \infty) \to [0, \infty)$ and $a : [0, \infty) \to [0, \infty)$ are nondecreasing (hence Borel measurable), and under every measurable deterministic or randomized profit-maximizing offer rule $(\tilde{a}, \tilde{p})$, the resulting expected gains from trade $\widetilde{\SO}$ and $\widetilde{\BO}$ satisfy
\[
\widetilde{\SO} \ge \SO := \E\bigl[(B - S)\ind_{\{B \ge a(S)\}}\bigr], \qquad
\widetilde{\BO} \ge \BO := \E\bigl[(B - S)\ind_{\{S \le p(B)\}}\bigr].
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Since $S$ is almost surely finite, there exists $K < \infty$ such that $F(K) = \Prob(S \le K) > 0$. By independence, $\FB \ge F(K)\E[(B - K)_+]$, so $\E[(B - K)_+] < \infty$ and hence $\E[B] \le K + \E[(B - K)_+] < \infty$. Markov's inequality on $\{B \ge p\}$ gives $p Q(p) \le \E[B \ind_{\{B \ge p\}}] \to 0$ as $p \to \infty$, proving~(1).

For~(2), fix $v \ge 0$. Because $F$ is nondecreasing and right-continuous while $p \mapsto v - p$ is continuous and nonnegative on $[0, v]$, the objective $p \mapsto (v - p)F(p)$ is upper semicontinuous on the compact interval $[0, v]$, attaining its supremum $P(v)$ on a nonempty closed set. Thus $p(v)$ is well-defined.

For~(3), fix $s \ge 0$. Because $Q$ is nonincreasing and left-continuous, $p \mapsto (p - s)Q(p)$ is upper semicontinuous on $[s, \infty)$ and vanishes as $p \to \infty$ by~(1). If $U(s) > 0$, the superlevel set $\{p \ge s : (p - s)Q(p) \ge U(s)/2\}$ is bounded and closed, so the maximizer set is nonempty and compact, and its maximum $a(s) > s$ exists.

For~(4), consider $0 \le v_1 < v_2$. If $P(v_1) = 0$, then $F(p) = 0$ for all $p < v_1$; hence if $P(v_2) = 0$ we have $p(v_1) = v_1 < v_2 = p(v_2)$, while if $P(v_2) > 0$ any maximizer $p_2 = p(v_2)$ must have $F(p_2) > 0$ and therefore $p_2 \ge v_1 = p(v_1)$. If $P(v_1) > 0$, then $P(v_2) \ge (v_2 - p_1)F(p_1) > P(v_1) > 0$ where $p_1 = p(v_1)$. For any $p < p_1$, optimality at $v_1$ gives $(v_1 - p_1)F(p_1) > (v_1 - p)F(p)$ (strictly, as $p_1$ is the lowest maximizer) and thus $F(p) \le \frac{v_1 - p_1}{v_1 - p} F(p_1) < F(p_1)$. Adding $(v_2 - v_1)F(p) < (v_2 - v_1)F(p_1)$ gives $(v_2 - p)F(p) < (v_2 - p_1)F(p_1) \le P(v_2)$, so $p(v_2) \ge p_1 = p(v_1)$. An analogous two-line profit comparison shows $a(s_1) \le a(s_2)$ for $0 \le s_1 < s_2$.

Finally, let $\tilde{p}$ be any profit-maximizing offer for buyer value $v \ge 0$. If $P(v) > 0$, then $p(v) \le \tilde{p} \le v$, so for every $S \ge 0$ we have $(v - S)\ind_{\{S \le \tilde{p}\}} - (v - S)\ind_{\{S \le p(v)\}} = (v - S)\ind_{\{p(v) < S \le \tilde{p}\}} \ge 0$. If $P(v) = 0$, then $F(p) = 0$ for all $p < v$, so $\Prob(S < v) = 0$; hence for every $\tilde{p} \in [0, v]$, $(v - S)\ind_{\{S \le \tilde{p}\}} = 0$ almost surely. Integrating over $S$, $B$, and any randomization of $\tilde{p}$ yields $\widetilde{\BO} \ge \BO$. Symmetrically, if $U(s) > 0$ then $s < \tilde{a} \le a(s)$ for every optimal seller offer $\tilde{a}$, giving $(B - s)\ind_{\{B \ge \tilde{a}\}} \ge (B - s)\ind_{\{B \ge a(s)\}}$ pointwise, while if $U(s) = 0$ then $\Prob(B > s) = 0$ so $(B - s)\ind_{\{B \ge \tilde{a}\}} = 0$ almost surely for all $\tilde{a} \ge s$. Thus $\widetilde{\SO} \ge \SO$.
\end{proof}

By Lemma~\ref{lem:adverse-offers}, proving a strict universal lower bound $\SO + \BO > \lambda_* \FB$ for the adverse offer pair $(a, p)$ immediately establishes the same strict inequality for \emph{every} measurable deterministic or randomized profit-maximizing offer selection. Hereafter, $\SO$, $\BO$, and $\RO := (\SO + \BO)/2$ always refer to the adverse optimal offers $(a, p)$ unless explicitly noted otherwise.

\subsection{Worst-case ratio and conditional welfare functions}

Fix $0 < \lambda < 1$ and write $\beta := 1 - \lambda$. Since
\[
\frac{\RO}{\FB} - \frac{\lambda}{2} = \frac{\SO + \BO - \lambda\FB}{2\FB},
\]
proving $\RO/\FB > \lambda/2$ for all markets with $0 < \FB < \infty$ is equivalent to proving $\SO + \BO > \lambda\FB$.

For a fixed seller distribution (or more generally, any finite nonnegative Borel measure $\mu_S$ on $\R$ with cumulative function $F(s) := \mu_S((-\infty, s])$ whose negative tail is integrable), we define at each buyer value $v \in \R$ the conditional first-best welfare $V(v)$, the buyer's optimal profit $P(v)$, the conditional buyer-offering welfare $W_B(v)$ under the lowest optimal offer $p(v)$ (with $W_B(v) := 0$ when $P(v) = 0$), and the strict-threshold seller welfare $C(v, d)$ by
\begin{equation}\label{eq:conditional-welfares}
\begin{aligned}
V(v) &:= \int_{(-\infty, v]} (v - s)\,d\mu_S(s) = \int_{-\infty}^v F(s)\,ds, \qquad
P(v) := \max_{p \le v} (v - p)F(p), \\
W_B(v) &:= P(v) + V(p(v)), \qquad
C(v, d) := \int_{(-\infty, d)} (v - s)_+\,d\mu_S(s).
\end{aligned}
\end{equation}
Observe that $p(v)$, $P(v)$, and $W_B(v) - P(v) = V(p(v))$ are all nondecreasing functions of $v$ (for $P(v) > 0$, $p(v)$ is nondecreasing and $V$ is nondecreasing, while $W_B(v) = P(v) = 0$ whenever $P(v) = 0$). Consequently, $W_B(v)$ is also nondecreasing. For a threshold $d$, we write the conditional row deficit as
\begin{equation}\label{eq:row-deficit}
L(v, d) := \lambda V(v) - W_B(v) - C(v, d).
\end{equation}
In our general probability model, we also write $W_S(v) := \E_S[(v - S)\ind_{\{a(S) \le v\}}]$ for the actual conditional seller-offering gains from trade at buyer value $v$, so that $\FB = \E[V(B)]$, $\BO = \E[W_B(B)]$, and $\SO = \E[W_S(B)]$.

\section{The Fixed-Offer Criterion and the Two Critical Platforms}\label{sec:fixed-offer}

Before analyzing markets in which offers vary across types, we examine normalized markets on $[0, 1]$ in which all buyers optimally offer $0$ and all sellers optimally offer $1$. Solving this fixed-offer problem completely reveals the variational formula~\eqref{eq:intro-variational}, the critical system~\eqref{eq:intro-system}, and the two hyperbolic platforms that govern the entire proof.

\subsection{Endpoint-offering markets and the fixed-offer criterion}\label{subsec:fixed-offer-criterion}

\begin{definition}[Normalized profit-capped class $\cP$]\label{def:class-P}
Let $\cP$ denote the class of cumulative functions $F : [0, 1) \to [1, \infty)$ of finite nonnegative Borel measures $\mu$ on $[0, 1)$ (so $F(s) = \mu([0, s])$ is nondecreasing and right-continuous) satisfying
\begin{equation}\label{eq:class-P}
F(0) = 1, \qquad (1 - s)F(s) \le 1 \quad (0 \le s < 1).
\end{equation}
For each $F \in \cP$, denote its total mass and integrated cumulative value by
\[
m_F := F(1^-) = \mu([0, 1)) \ge 1, \qquad g_F := \int_0^1 F(s)\,ds \ge 1.
\]
\end{definition}

Because normalizing both agents' measures divides $\SO$, $\BO$, and $\FB$ by the same positive product $m_F m_{\widetilde{F}}$ without altering optimal offers or welfare ratios, we may compute gains from trade directly under unnormalized product measures.

\begin{lemma}[Fixed-offer markets generated by $\cP \times \cP$]\label{lem:fixed-offer-market}
Let $F, \widetilde{F} \in \cP$ with associated measures $\mu_S, \mu_{\widetilde{S}}$ on $[0, 1)$. Take $\mu_S$ as the seller cost measure on $[0, 1)$, and let the buyer value measure $\mu_B$ on $(0, 1]$ be the pushforward of $\mu_{\widetilde{S}}$ under the reflection $s \mapsto 1 - s$, so that the buyer's closed upper tail on $(0, 1]$ is $Q(s) := \mu_B([s, 1]) = \widetilde{F}(1 - s)$. Then under adverse tie-breaking, every buyer $v \in (0, 1]$ chooses offer $p(v) = 0$, every seller $c \in [0, 1)$ chooses offer $a(c) = 1$, and the unnormalized welfares are
\begin{equation}\label{eq:fixed-offer-welfares}
\BO = g_{\widetilde{F}}, \qquad \SO = g_F, \qquad
\FB = \cW(F, \widetilde{F}) := \int_0^1 F(s)\widetilde{F}(1 - s)\,ds = \cW(\widetilde{F}, F).
\end{equation}
\end{lemma}

\begin{proof}
Since $\widetilde{F} \in \cP$, we have $Q(1) = \widetilde{F}(0) = 1$ and $s Q(s) = s\widetilde{F}(1 - s) \le 1$ for all $s \in (0, 1]$. For any buyer value $v \in (0, 1]$, offering $0$ yields profit $v F(0) = v > 0$. Offering any price $p \in (0, 1)$ with $p \le v$ yields profit $(v - p)F(p) \le (v - p)/(1 - p) \le v$ (as $(v - p) - v(1 - p) = -p(1 - v) \le 0$), while $p = 1$ yields profit $0$. Thus $0$ is always an optimal offer, and being the lowest nonnegative price, $p(v) = 0$. Consequently, buyers trade exclusively with the unit seller atom at $0$, giving
\[
\BO = \int_{(0, 1]} v\,d\mu_B(v) = \int_0^1 Q(s)\,ds = \int_0^1 \widetilde{F}(1 - s)\,ds = g_{\widetilde{F}}.
\]
By reflection symmetry ($s \leftrightarrow 1 - s$), every seller $c \in [0, 1)$ obtains profit $1 - c > 0$ from offering $1$ and at most $(p - c)Q(p) \le (p - c)/p = 1 - c/p \le 1 - c$ from any $p \in (c, 1)$, so the highest optimal offer is $a(c) = 1$. Sellers therefore trade exclusively with the unit buyer atom at $1$, giving $\SO = \int_{[0, 1)} (1 - c)\,d\mu_S(c) = \int_0^1 F(s)\,ds = g_F$. Finally, writing $(v - c)_+ = \int_0^1 \ind_{\{c \le s < v\}}\,ds$ and noting that $\{s : v \ge s\}$ differs from $\{s : v > s\}$ at a single point, Tonelli's theorem yields
\[
\FB = \iint (v - c)_+\,d\mu_S(c)\,d\mu_B(v) = \int_0^1 F(s)Q(s)\,ds = \int_0^1 F(s)\widetilde{F}(1 - s)\,ds = \cW(F, \widetilde{F}),
\]
and substituting $u = 1 - s$ gives $\cW(F, \widetilde{F}) = \cW(\widetilde{F}, F)$.
\end{proof}

Our entire characterization hinges on the equivalence between the universal inequality $\SO + \BO \ge \lambda\FB$ over all bilateral-trade markets and a single minimax comparison over $\cP \times \cP$.

\begin{theorem}[Fixed-offer criterion]\label{thm:fixed-offer-criterion}
Fix $0 < \lambda < 1$. Every pair of independent nonnegative seller cost and buyer value distributions with $\FB < \infty$ satisfies $\SO + \BO \ge \lambda\FB$ if and only if
\begin{equation}\label{eq:fixed-offer-criterion}
\sup_{\substack{F, \widetilde{F} \in \cP \\ m_F > 1}} \frac{\lambda\cW(F, \widetilde{F}) - g_{\widetilde{F}}}{m_F - 1}
\ \le\
\inf_{A, \widetilde{A} \in \cP} \frac{g_A + g_{\widetilde{A}} - \lambda\cW(A, \widetilde{A})}{2}.
\end{equation}
\end{theorem}

The structural meaning of~\eqref{eq:fixed-offer-criterion} was outlined in the introduction: when a submarket of normalized seller mass $1$ and single-end buyer deficit $r = \lambda\FB_0 - \BO_0$ is scaled down into the unit atom at cost $0$ of $(F, \widetilde{F})$, the normalized deficit maps via $r \mapsto \bigl(r + \lambda\cW(F, \widetilde{F}) - g_{\widetilde{F}}\bigr)/m_F$, whose fixed point under iteration is the left-hand ratio in~\eqref{eq:fixed-offer-criterion}. Attaching two reflected copies of this recursive end across a central fixed-offer market $(A, \widetilde{A})$ pits twice the single-end deficit against the central surplus $g_A + g_{\widetilde{A}} - \lambda\cW(A, \widetilde{A})$. Appendix~\ref{app:necessity} turns this intuition into a rigorous construction of finite-support markets with unique positive-profit offers, proving the necessity of~\eqref{eq:fixed-offer-criterion} (Theorem~\ref{thm:main-upper}). Sufficiency is proved across Sections~\ref{subsec:platform-stopping}--\ref{sec:general}.

To extract the critical constant $\lambda_*$ from~\eqref{eq:fixed-offer-criterion}, we evaluate it on the simplest extremal candidates in $\cP$: truncated hyperbolic distributions, which we call \emph{platforms}. For each height $M \ge 1$, define on $[0, 1]$
\begin{equation}\label{eq:platform-def}
F_M(s) := \min\left\{M,\, \frac{1}{1 - s}\right\} \quad (0 \le s < 1), \qquad F_M(1) := M, \qquad G_M(x) := \int_0^x F_M(s)\,ds.
\end{equation}
Clearly $F_M \in \cP$, with total mass $m_{F_M} = M$ and integral
\[
g_M := g_{F_M} = \int_0^{1 - 1/M} \frac{ds}{1 - s} + M \cdot \frac{1}{M} = 1 + \log M.
\]
For $M > 1$, let $\cH(x) := -x\log x - (1 - x)\log(1 - x)$ denote binary entropy (with $\cH(0) := 0$) and write
\begin{equation}\label{eq:K-def}
K(M) := M\cH(1/M) = \log M - (M - 1)\log\left(1 - \frac{1}{M}\right).
\end{equation}

\begin{lemma}[Platform first-best identity]\label{lem:platform-convolution}
For all $M, N > 1$ satisfying $1/M + 1/N \le 1$ (in particular, for all $M, N \ge 2$),
\begin{equation}\label{eq:platform-convolution}
\cW(F_M, F_N) = \int_0^1 F_M(s)F_N(1 - s)\,ds = K(M) + K(N).
\end{equation}
\end{lemma}

\begin{proof}
Since $1/N \le 1 - 1/M$, the interval $[0, 1]$ splits at $1/N$ and $1 - 1/M$ into three subintervals on which $F_M(s)F_N(1 - s)$ equals $N/(1 - s)$, $1/[s(1 - s)] = 1/s + 1/(1 - s)$, and $M/s$, respectively. Integrating and grouping the middle terms $1/(1-s)$ and $1/s$ with the right and left intervals gives
\begin{align*}
\cW(F_M, F_N)
&= N\int_0^{1/N} \frac{ds}{1 - s} + \int_{1/N}^{1 - 1/M} \left(\frac{1}{s} + \frac{1}{1 - s}\right)ds + M\int_{1 - 1/M}^1 \frac{ds}{s} \\
&= \left[\int_{1/N}^1 \frac{ds}{s} + (N - 1)\int_0^{1/N} \frac{ds}{1 - s}\right] + \left[\int_0^{1 - 1/M} \frac{ds}{1 - s} + (M - 1)\int_{1 - 1/M}^1 \frac{ds}{s}\right] \\
&= K(N) + K(M). \qedhere
\end{align*}
\end{proof}

Now test~\eqref{eq:fixed-offer-criterion} with $(F, \widetilde{F}) = (F_M, F_N)$ on the left and $(A, \widetilde{A}) = (F_N, F_N)$ on the right for any $M, N \ge 2$. Writing $D_\lambda(N) := g_N - \lambda K(N)$, Lemma~\ref{lem:platform-convolution} requires
\[
\frac{\lambda\bigl(K(M) + K(N)\bigr) - g_N}{M - 1} = \frac{\lambda K(M) - D_\lambda(N)}{M - 1} \le D_\lambda(N)
\iff \lambda \cdot \frac{K(M)}{M} = \lambda\cH(1/M) \le D_\lambda(N),
\]
which rearranges immediately to
\[
\lambda \le \frac{1 + \log N}{\cH(1/M) + N\cH(1/N)}.
\]
Thus~\eqref{eq:fixed-offer-criterion} forces $\lambda \le \lambda_*$, where $\lambda_* = 2\rho_*$ is defined by~\eqref{eq:intro-variational}.

Let us verify that the minimum defining $\lambda_*$ is uniquely attained and characterizes the critical system~\eqref{eq:intro-system}. On $[2, \infty)$, $\cH(1/M)$ is uniquely maximized at $M_* = 2$, where $\cH(1/2) = \log 2$. Consider $\psi(N) := (1 + \log N)/(K(N) + \log 2)$ for $N \ge 2$. We have $\lim_{N \to \infty} \psi(N) = 1$ (since $K(N) = \log N + 1 + o(1)$), $\psi(2) = (1 + \log 2)/(3\log 2) < 1$ (as $2\log 2 > 1$), and at $N = 2$ the numerator of $\psi'(2)$ equals
\[
\frac{1}{2}(3\log 2) - (1 + \log 2)\log 2 = (\log 2)\left(\frac{1}{2} - \log 2\right) < 0.
\]
Hence $\psi$ attains its global minimum $\lambda_* \in (0, 1)$ on $[2, \infty)$ at some interior point $N_* > 2$.

\medskip
\noindent\textbf{Convention for critical parameters.}
\emph{From this point onward (except in Appendix~\ref{app:necessity}, where arbitrary parameters are revisited), we fix $\lambda = \lambda_*$, $\beta = 1 - \lambda_*$, and omit the asterisk subscript from $\lambda, \beta, \tau, h$, retaining $N_* := 1/\tau$.}
\medskip

At $(M, N) = (2, N_*)$, equality holds in $\lambda\cH(1/2) \le D_\lambda(N_*)$, so if~\eqref{eq:fixed-offer-criterion} holds at $\lambda = \lambda_*$, both sides of~\eqref{eq:fixed-offer-criterion} must equal the common value
\[
h := D_\lambda(N_*) = \lambda\log 2.
\]
Moreover, since $N_* > 2$ minimizes $\psi(N)$ (and hence minimizes $D_\lambda(N) = g_N - \lambda K(N)$ because $\psi(N) \ge \lambda$ with equality at $N_*$), we have $D_\lambda'(N_*) = 0$. Differentiating $D_\lambda(N) = 1 + \log N - \lambda\bigl[\log N - (N - 1)\log(1 - 1/N)\bigr]$ yields
\[
D_\lambda'(N) = \frac{1}{N} + \lambda\log\left(1 - \frac{1}{N}\right) = -L_\infty\left(\frac{1}{N}\right), \qquad L_\infty(s) := -\lambda\log(1 - s) - s.
\]
Because $L_\infty$ is strictly convex on $[0, 1)$ with $L_\infty(0) = 0$, $L_\infty'(0) = \lambda - 1 < 0$, and $\lim_{s \uparrow 1} L_\infty(s) = \infty$, $L_\infty$ has a unique positive root $\tau \in (0, 1)$. Thus $D_\lambda$ is strictly decreasing on $(1, 1/\tau]$ and strictly increasing on $[1/\tau, \infty)$, proving that $N_* = 1/\tau > 2$ is unique (so $0 < \tau < 1/2$). Substituting $-\log(1 - \tau) = \tau/\lambda$ into $D_\lambda(1/\tau) = h$ gives
\[
h = 1 - \log\tau - \lambda\left[-\log\tau + \left(\frac{1}{\tau} - 1\right)\frac{\tau}{\lambda}\right] = \tau - \beta\log\tau,
\]
recovering the exact critical system
\begin{equation}\label{eq:critical-system}
-\lambda\log(1 - \tau) = \tau, \qquad \beta = 1 - \lambda, \qquad h = \lambda\log 2 = \tau - \beta\log\tau, \qquad N_* = \frac{1}{\tau}.
\end{equation}

\subsection{Worst-case distributions under fixed offers}\label{subsec:platform-stopping}

We now prove that~\eqref{eq:fixed-offer-criterion} indeed holds at $\lambda = \lambda_*$, with both sides equal to $h$. Fix $F \in \cP$ and write $Q(s) = \widetilde{F}(1 - s)$ for $\widetilde{F} \in \cP$. Define the buyer-deficit functional and its worst-case value over $\widetilde{F} \in \cP$:
\begin{equation}\label{eq:LF-TF}
\cL_F(Q) := \lambda\cW(F, \widetilde{F}) - g_{\widetilde{F}} = \int_0^1 \bigl(\lambda F(s) - 1\bigr)Q(s)\,ds, \qquad
T(F) := \sup_{\widetilde{F} \in \cP} \cL_F(Q).
\end{equation}
Establishing that the left-hand side of~\eqref{eq:fixed-offer-criterion} is at most $h$ and the right-hand side is at least $h$ is equivalent to proving, for every $F \in \cP$, the pair of inequalities
\begin{equation}\label{eq:two-platform-bounds}
T(F) \le h(m_F - 1) \qquad \text{and} \qquad T(F) \le g_F - 2h.
\end{equation}
(Indeed, for the right-hand side of~\eqref{eq:fixed-offer-criterion}, $\lambda\cW(A, \widetilde{A}) - g_{\widetilde{A}} = \cL_A(Q_{\widetilde{A}}) \le T(A) \le g_A - 2h$, which rearranges to $g_A + g_{\widetilde{A}} - \lambda\cW(A, \widetilde{A}) \ge 2h$.)

\begin{lemma}[Worst-case buyer tail for a fixed seller]\label{lem:worst-buyer-tail}
Fix $F \in \cP$, and define $G(v) := \int_0^v F(s)\,ds$ and $L(v) := \lambda G(v) - v$ on $[0, 1]$. Then $L$ is convex with $L(0) = 0$ and $[L]_+$ is continuous and nondecreasing. Let $r := \inf\{s \in (0, 1] : L(s) > 0\}$ (setting $r := 1$ if $L \le 0$ on $[0, 1]$). Then $r \ge \tau$, and the supremum $T(F)$ in~\eqref{eq:LF-TF} is attained by $\widetilde{F} = F_{1/r} \in \cP$, whose reflected upper tail is $Q_r(s) := \min(1/r, 1/s)$:
\begin{equation}\label{eq:TF-formula}
T(F) = \cL_F(Q_r) = L(1) + \int_0^1 \frac{[L(s)]_+}{s^2}\,ds.
\end{equation}
\end{lemma}

\begin{proof}
Since $F(s) \le 1/(1 - s)$, we have $G(v) \le -\log(1 - v)$ and hence $L(v) \le L_\infty(v)$, which implies $r \ge \tau$ because $L_\infty \le 0$ on $[0, \tau]$. For $v \ge 0$ near $0$, $F(0) = 1$ gives $L'_+(0) = \lambda - 1 < 0$, so $L$ is negative just to the right of $0$; by convexity, $[L]_+$ vanishes on $[0, r]$ and equals $L$ (which is strictly increasing) on $[r, 1]$.

Let $\mu_B$ be the buyer measure on $(0, 1]$ associated with any $\widetilde{F} \in \cP$. Then $\mu_B(\{1\}) = \widetilde{F}(0) = 1$, and its restriction $\nu := \mu_B|_{(0, 1)}$ satisfies $Q(s) = 1 + \nu([s, 1))$ and $\nu([s, 1)) \le 1/s - 1$ for all $s \in (0, 1)$. By Fubini's theorem,
\[
\cL_F(Q) = \int_0^1 (\lambda F(s) - 1)\bigl(1 + \nu([s, 1))\bigr)\,ds = L(1) + \int_{(0, 1)} L(v)\,d\nu(v).
\]
Write $f(s) := ([L]_+)'_+(s) = \ind_{\{s \ge r\}}(\lambda F(s) - 1) \ge 0$, so $[L(v)]_+ = \int_r^v f(s)\,ds$ for $v \in [0, 1]$. Using $L(v) \le [L(v)]_+$ and Tonelli's theorem,
\[
\int_{(0, 1)} L(v)\,d\nu(v) \le \int_{(0, 1)} [L(v)]_+\,d\nu(v) = \int_r^1 f(s)\nu((s, 1))\,ds \le \int_r^1 f(s)\left(\frac{1}{s} - 1\right)ds = \int_0^1 \frac{[L(s)]_+}{s^2}\,ds,
\]
where the last equality follows by integrating by parts and using $[L(r)]_+ = 0$. Taking $\widetilde{F} = F_{1/r} \in \cP$ gives $Q_r(s) = \min(1/r, 1/s)$, for which $\nu$ is supported on $[r, 1)$ (where $L = [L]_+$) with $\nu((s, 1)) = 1/s - 1$ on $[r, 1)$, making both inequalities above hold with equality.
\end{proof}

Thus the worst-case buyer distribution against any $F \in \cP$ is itself the reflection of a platform. To maximize $T(F)$ over $F \in \cP$, we isolate a simple monotonicity principle that will recur three times in our proof (here, in Section~\ref{subsec:delayed-height}, and in Appendix~\ref{subsec:equal-tails}).

\begin{lemma}[Zero-residual-weight lemma]\label{lem:zero-weight}
Let $c < d$ be real numbers, let $w : [c, d] \to \R$ be an integrable function such that $\int_c^d w(s)\,ds = 0$ and there exists $z \in [c, d]$ with $w(s) \ge 0$ for $s \in [c, z)$ and $w(s) \le 0$ for $s \in (z, d]$. Then for every bounded nondecreasing function $f : [c, d] \to \R$,
\[
\int_c^d w(s)f(s)\,ds \le 0.
\]
\end{lemma}

\begin{proof}
Let $f_0 := \sup_{s < z} f(s)$ if $z > c$ (and $f_0 := f(c)$ if $z = c$), so $f(s) \le f_0$ for $s \in [c, z)$ and $f(s) \ge f_0$ for $s \in (z, d]$. Therefore $w(s)\bigl(f(s) - f_0\bigr) \le 0$ almost everywhere on $[c, d]$, and since $\int_c^d w(s)\,ds = 0$,
\[
\int_c^d w(s)f(s)\,ds = \int_c^d w(s)\bigl(f(s) - f_0\bigr)\,ds \le 0. \qedhere
\]
\end{proof}

\begin{proposition}[Proof of the fixed-offer bounds]\label{prop:fixed-offer-bounds}
For $\lambda = \lambda_*$ and $h = \lambda_*\log 2$, every $F \in \cP$ satisfies both inequalities in~\eqref{eq:two-platform-bounds}:
\[
T(F) \le h(m_F - 1) \qquad \text{and} \qquad T(F) \le g_F - 2h,
\]
with equality attained at $F = F_2$ and $F = F_{N_*}$, respectively. Furthermore, every $F \in \cP$ satisfies
\begin{equation}\label{eq:positive-part-slope}
\int_\tau^1 \bigl[\lambda F(s) - 1\bigr]_+\,\frac{ds}{s} \le h(m_F - 1).
\end{equation}
\end{proposition}

\begin{proof}
If $L(1) = \lambda g_F - 1 \le 0$, then $[L]_+ \equiv 0$, so~\eqref{eq:TF-formula} gives $T(F) = L(1) \le 0 \le h(m_F - 1)$. Moreover, $g_F \ge 1$ and $\lambda \le \psi(2) = (1 + \log 2)/(3\log 2) < 2/(1 + 2\log 2)$ (since $2(3\log 2) - (1 + \log 2)(1 + 2\log 2) = 2(2\log 2 - 1)(1 - \log 2) > 0$), which rearranges to $2h = 2\lambda\log 2 < 2 - \lambda = 1 + \beta$; hence $T(F) = \lambda g_F - 1 \le (\lambda - 1) + 0 < g_F - 2h$ (as $g_F - (\lambda g_F - 1) = \beta g_F + 1 \ge 1 + \beta > 2h$).

Now assume $L(1) > 0$. As in Lemma~\ref{lem:worst-buyer-tail}, let $f(s) := ([L]_+)'_+(s) = \ind_{\{s \ge r\}}(\lambda F(s) - 1)$ on $[\tau, 1)$, where $r \in [\tau, 1)$. Then $f$ is nondecreasing on $[\tau, 1)$ and satisfies
\[
0 \le f(s) \le u(s) := \frac{\lambda}{1 - s} - 1, \qquad \lim_{s \uparrow 1} f(s) = \lambda m_F - 1 > 0.
\]
Since $[L(s)]_+ = \int_\tau^s f(t)\,dt$ and $L(1) = \int_\tau^1 f(s)\,ds = \lambda g_F - 1$, integrating~\eqref{eq:TF-formula} by parts gives
\begin{equation}\label{eq:TF-f-representations}
T(F) = \int_\tau^1 \frac{f(s)}{s}\,ds, \qquad
T(F) - g_F = -\frac{1}{\lambda} + \int_\tau^1 \left(\frac{1}{s} - \frac{1}{\lambda}\right)f(s)\,ds.
\end{equation}

\emph{First bound (stopping at $1/2$).} Split the integral for $T(F)$ at $s = 1/2 \in (\tau, 1)$. On $[\tau, 1/2]$ use $f(s) \le u(s)$, and on $[1/2, 1)$ use $f(s) \le \lambda m_F - 1$. Noting that $\frac{u(s)}{s} = \frac{\lambda - (1 - s)}{s(1 - s)} = \frac{\lambda}{1 - s} - \frac{\beta}{s}$ and $\int_{1/2}^1 \frac{ds}{s} = \log 2$, we obtain by~\eqref{eq:critical-system}
\begin{align*}
T(F) &\le \int_\tau^{1/2} \left(\frac{\lambda}{1 - s} - \frac{\beta}{s}\right)ds + (\lambda m_F - 1)\log 2 \\
&= \Bigl[-\lambda\log(1 - s) - \beta\log s\Bigr]_\tau^{1/2} + \lambda m_F\log 2 - \log 2 \\
&= (\log 2 - h) + h m_F - \log 2 = h(m_F - 1).
\end{align*}
For $F = F_2$, $F_2(s) = 1/(1 - s)$ on $[0, 1/2]$ gives $r = \tau$, $f = u$ on $[\tau, 1/2]$, and $f = 2\lambda - 1$ on $[1/2, 1)$, so equality holds. Notice that the exact same upper bound applies if $f(s)$ is replaced by $\tilde{f}(s) := [\lambda F(s) - 1]_+$ on $[\tau, 1)$ (since $\tilde{f}$ is nondecreasing with $0 \le \tilde{f} \le u$ and $\tilde{f}(1^-) = [\lambda m_F - 1]_+$): when $m_F > 1/\lambda$ the same calculation bounds $\int_\tau^1 \tilde{f}(s)\,ds/s \le h(m_F - 1)$, while when $m_F \le 1/\lambda$ the integrand vanishes identically and $h(m_F - 1) \ge 0$. This proves~\eqref{eq:positive-part-slope}.

\emph{Second bound (stopping where the residual weight integrates to zero).} Consider $w(s) := 1/s - 1/\lambda$ on $[\tau, 1]$. By~\eqref{eq:critical-system}, $1 - \tau < 1 - \tau/\lambda < \lambda$ (in fact $L_\infty(\tau) = 0$ gives $\int_{1 - \tau}^1 w(s)\,ds = -\log(1 - \tau) - \tau/\lambda = 0$), and $w$ changes sign from positive to negative at $z = \lambda \in (1 - \tau, 1)$. On $[\tau, 1 - \tau]$ we have $w(s) > 0$ and $f(s) \le u(s)$, while on $[1 - \tau, 1)$ Lemma~\ref{lem:zero-weight} gives $\int_{1 - \tau}^1 w(s)f(s)\,ds \le \int_{1 - \tau}^1 w(s) u(1 - \tau)\,ds = 0$ (since $u(1 - \tau) = \lambda/\tau - 1$ is constant). For $F_{N_*}$ ($N_* = 1/\tau$), $r = \tau$, $f_{\!N_*}(s) = u(s)$ on $[\tau, 1 - \tau]$, and $f_{\!N_*}(s) = u(1 - \tau)$ on $[1 - \tau, 1)$, so
\[
T(F) - g_F \le -\frac{1}{\lambda} + \int_\tau^1 w(s)f_{\!N_*}(s)\,ds = T(F_{N_*}) - g_{N_*}.
\]
Finally, for any $M \ge 2$, Lemma~\ref{lem:worst-buyer-tail} (with $r = \tau$ for $F_M$) and Lemma~\ref{lem:platform-convolution} give
\[
T(F_M) = \cL_{F_M}(Q_\tau) = \lambda\cW(F_M, F_{N_*}) - g_{N_*} = \lambda\bigl[K(M) + K(N_*)\bigr] - g_{N_*} = \lambda K(M) - h.
\]
Setting $M = N_*$ yields $T(F_{N_*}) - g_{N_*} = \lambda K(N_*) - h - g_{N_*} = -D_\lambda(N_*) - h = -2h$, completing the proof.
\end{proof}

Throughout the main text we will also use three coarse rational bounds on the critical constants, proved analytically in Appendix~\ref{app:constants} (Lemma~\ref{lem:coarse-constants}):
\begin{equation}\label{eq:coarse-bounds}
\frac{4}{5} < \lambda < \frac{5}{6}, \qquad \frac{8}{15} < h < \frac{7}{12}, \qquad \tau < 2\beta.
\end{equation}

\section{Minimal Finite Counterexamples Are Fixed-Offer Markets}\label{sec:minimal-counterexample}

Proposition~\ref{prop:fixed-offer-bounds} settles all markets in which buyers offer $0$ and sellers offer $1$. We now show that if a finite-support counterexample to a suitably symmetrized version of $\SO + \BO \ge \lambda\FB$ existed, choosing one with the smallest number of two-way trade pairs would force it to be a fixed-offer market, provided a single one-sided inequality holds.

\subsection{Endpoint-strengthened surplus inequality and mutual optimal offers}

Consider finite-support markets in which $\mu_S$ and $\mu_B$ are nonzero finite nonnegative measures supported on finitely many real numbers (allowing negative values so that the class is closed under affine coordinate shifts $x \mapsto (x - c)/D$ with $D > 0$, as well as arbitrary positive rescalings of $\mu_S$ and $\mu_B$). Write $F(p) := \mu_S((-\infty, p])$ and $Q(p) := \mu_B([p, \infty))$, define $U(s)$ and $P(v)$ as in~\eqref{eq:optimal-profits} (without restricting $p \ge 0$ for the buyer, i.e., $P(v) := \max_{p \le v}(v - p)F(p)$), and let $a(s)$ and $p(v)$ be the highest optimal seller offer and lowest optimal buyer offer (setting $a(s) = s$ when $U(s) = 0$ and $p(v) = v$ when $P(v) = 0$).

Suppose $\FB = \iint (v - s)_+\,d\mu_S(s)\,d\mu_B(v) > 0$, and let $s_{\min} := \min\supp\mu_S$ and $T_{\max} := \max\supp\mu_B$, so $s_{\min} < T_{\max}$. Observe that deleting all seller atoms with $s \ge T_{\max}$ and all buyer atoms with $v \le s_{\min}$ leaves $s_0 := s_{\min}$, $T := T_{\max}$, their atom masses $m_0 := \mu_S(\{s_0\})$ and $m_T := \mu_B(\{T\})$, all positive-profit optimal offers $a(s)$ ($s < T$) and $p(v)$ ($v > s_0$), and the three welfares $\SO, \BO, \FB$ completely unchanged. After this pruning, every seller $s \in \supp\mu_S$ satisfies $s < T$ (hence $U(s) \ge (T - s)m_T > 0$) and every buyer $v \in \supp\mu_B$ satisfies $v > s_0$ (hence $P(v) \ge (v - s_0)m_0 > 0$).

\begin{theorem}[Endpoint-strengthened finite-market inequality]\label{thm:finite-strengthened}
For every finite-support market $(\mu_S, \mu_B)$, let $s_0 = \min\supp\mu_S$ with mass $m_0 = \mu_S(\{s_0\})$ and $T = \max\supp\mu_B$ with mass $m_T = \mu_B(\{T\})$. Then
\begin{equation}\label{eq:finite-strengthened}
\cJ(\mu_S, \mu_B) := \SO + \BO - \lambda\FB \ge h m_0 U(s_0) + h m_T P(T),
\end{equation}
where the right-hand side is $0$ whenever $\FB = 0$.
\end{theorem}

Notice that~\eqref{eq:finite-strengthened} is invariant under affine type transformations, independent positive rescalings of $\mu_S$ and $\mu_B$, and reflection $(S, B) \mapsto (1 - B, 1 - S)$. Moreover, for any fixed-offer market $(F, \widetilde{F}) \in \cP \times \cP$ with $m_0 = m_T = U(0) = P(1) = 1$, inequality~\eqref{eq:finite-strengthened} reduces to $g_F + g_{\widetilde{F}} - \lambda\cW(F, \widetilde{F}) \ge 2h$, which is already established by Proposition~\ref{prop:fixed-offer-bounds}.

\begin{definition}[Two-way trade pairs]\label{def:two-way-pairs}
In a pruned finite-support market $(\mu_S, \mu_B)$, a support pair $(s, v) \in \supp\mu_S \times \supp\mu_B$ is called a \emph{two-way trade pair} if it trades under both mechanisms:
\[
s \le p(v) \qquad \text{and} \qquad a(s) \le v.
\]
We count only the number of such support pairs $(s, v)$, regardless of their probability masses.
\end{definition}

\begin{lemma}[Existence of a mutually optimal offer pair]\label{lem:mutual-offer}
Every pruned finite-support market with $\FB > 0$ possesses at least one pair $(s_*, v_*) \in \supp\mu_S \times \supp\mu_B$ such that
\[
p(v_*) = s_* \qquad \text{and} \qquad a(s_*) = v_*.
\]
In particular, $(s_*, v_*)$ is a two-way trade pair, so any market with zero two-way trade pairs has $\FB = 0$.
\end{lemma}

\begin{proof}
In a pruned market with $\FB > 0$, every $v \in \supp\mu_B$ has $P(v) > 0$, so its lowest optimal offer $p(v)$ must belong to $\supp\mu_S$ (otherwise lowering $p(v)$ slightly to the next seller atom would preserve $F(p)$ while strictly increasing $v - p$). Symmetrically, every $s \in \supp\mu_S$ has $U(s) > 0$, so $a(s) \in \supp\mu_B$. Starting from $v_0 := T = \max\supp\mu_B$, define $v_{j+1} := a(p(v_j)) \in \supp\mu_B$ for $j \ge 0$. Since $v_1 \le T = v_0$ and $v \mapsto a(p(v))$ is nondecreasing, we obtain a nonincreasing sequence $v_0 \ge v_1 \ge v_2 \ge \cdots$ in the finite set $\supp\mu_B$. It must stabilize at some $v_* = v_j = v_{j+1}$, so $s_* := p(v_*) \in \supp\mu_S$ satisfies $a(s_*) = v_*$ and $p(v_*) = s_*$.
\end{proof}

\subsection{One-sided compression of low buyer rows}\label{subsec:one-sided-compression}

We prove Theorem~\ref{thm:finite-strengthened} by induction on the number $k$ of two-way trade pairs in the pruned market. For $k = 0$, Lemma~\ref{lem:mutual-offer} implies $\FB = 0$, so both sides of~\eqref{eq:finite-strengthened} vanish.

Assume~\eqref{eq:finite-strengthened} holds for all finite-support markets with at most $k$ two-way trade pairs ($k \ge 0$), and take a pruned positive-welfare finite-support market $(\mu_S, \mu_B)$ with $k + 1$ two-way trade pairs. Choose a mutually optimal offer pair $(s_*, v_*)$ via Lemma~\ref{lem:mutual-offer}. By an affine shift and positive rescaling of types and masses, normalize
\begin{equation}\label{eq:mutual-normalization}
s_* = 0, \qquad v_* = 1, \qquad p(1) = 0, \qquad a(0) = 1, \qquad F(0) = Q(1) = 1.
\end{equation}
Because $0 \in \supp\mu_S$ and $1 \in \supp\mu_B$, optimality of offer $0$ for buyer $1$ and offer $1$ for seller $0$ gives
\begin{equation}\label{eq:mutual-caps}
F(s) \le \frac{1}{1 - s} \quad \text{and} \quad Q(s) \le \frac{1}{s} \qquad (0 < s < 1).
\end{equation}

If $s_0 = 0$ and $T = 1$ (no negative seller costs and no buyer values above $1$), then $\supp\mu_S \subset [0, 1)$ and $\supp\mu_B \subset (0, 1]$ (since the market is pruned), $m_0 = F(0) = 1$, $m_T = Q(1) = 1$, $U(0) = P(1) = 1$, and $(F, \widetilde{F}) \in \cP \times \cP$ where $\widetilde{F}(s) := Q(1 - s)$. Proposition~\ref{prop:fixed-offer-bounds} then directly yields $\cJ = g_F + g_{\widetilde{F}} - \lambda\cW(F, \widetilde{F}) \ge 2h = h m_0 U(0) + h m_T P(1)$.

Otherwise, either $s_0 < 0$ or $T > 1$. Applying the reflection $(S, B) \mapsto (1 - B, 1 - S)$ if necessary, we may assume that \emph{negative seller costs exist}: $s_0 < 0$. Call buyer support points $v \ge 1$ \emph{high rows} and $v < 1$ \emph{low rows}, and define
\begin{equation}\label{eq:M-G-Phi-bG}
\begin{aligned}
M &:= \int_{(-\infty, 0]} (-s)\,d\mu_S(s) = V(0) > 0, \qquad G(x) := \int_0^x F(s)\,ds \quad (0 \le x \le 1), \\
\Phi &:= h m_0 U(s_0) + \lambda\FB_{<1} - \SO_{<1} - \BO_{<1}, \qquad
b(G) := h + \int_0^1 \frac{[\lambda G(x) - x]_+}{x^2}\,dx,
\end{aligned}
\end{equation}
where $\FB_{<1}$, $\SO_{<1}$, and $\BO_{<1}$ integrate gains from trade over all low buyer rows $v < 1$ against all sellers. The next lemma reduces the inductive step for $k + 1$ pairs to a single inequality comparing $\Phi$ with $(1 + \beta)M + b(G)$.

\begin{lemma}[One-sided reduction of the inductive step]\label{lem:inductive-reduction}
Under the normalization~\eqref{eq:mutual-normalization} with $s_0 < 0$ and the inductive hypothesis that~\eqref{eq:finite-strengthened} holds for all finite-support markets with at most $k$ two-way trade pairs, if
\begin{equation}\label{eq:Phi-target}
\Phi \le (1 + \beta)M + b(G),
\end{equation}
then the original $(k + 1)$-pair market also satisfies~\eqref{eq:finite-strengthened}.
\end{lemma}

\begin{proof}
For each finite-support nonnegative measure $\nu$ on $(0, 1)$ obeying $\nu([x, 1)) \le 1/x - 1$ for all $x \in (0, 1)$, construct a new finite-support market $(\mu_S^{\mathrm{new}}, \mu_B^{\mathrm{new}})$ as follows:
\begin{itemize}
\item Collapse all nonpositive seller costs $(-\infty, 0]$ into a single unit atom at $0$ (since $F(0) = 1$), keeping all positive seller atoms $s > 0$ unchanged. Thus $F_{\mathrm{new}}(p) = F(p)$ for all $p \ge 0$ and $F_{\mathrm{new}}(p) = 0$ for $p < 0$.
\item Keep all high buyer rows $v \ge 1$ unchanged (total mass $Q(1) = 1$), delete all original low rows $v < 1$, and replace them by $\nu$ on $(0, 1)$. Thus $Q_{\mathrm{new}}(p) = Q(p)$ for $p \ge 1$, while $Q_{\mathrm{new}}(p) = 1 + \nu([p, 1)) \le 1/p$ for $0 < p < 1$.
\end{itemize}

Let us verify optimal offers and welfare changes in $(\mu_S^{\mathrm{new}}, \mu_B^{\mathrm{new}})$:
\begin{enumerate}
\item \emph{High rows ($v \ge 1$):} Originally $p(v) \ge p(1) = 0$. Since $F_{\mathrm{new}} = F$ on $[0, \infty)$ and negative offers now yield zero profit, every high row retains $p_{\mathrm{new}}(v) = p(v) \ge 0$ and $P_{\mathrm{new}}(v) = P(v)$; in particular, $m_T P_{\mathrm{new}}(T) = m_T P(T)$.
\item \emph{Sellers ($s \ge 0$):} Originally $a(s) \ge a(0) = 1$ for every $s \ge 0$. Since $Q_{\mathrm{new}} = Q$ on $[1, \infty)$ while any offer $p \in (s, 1)$ (when $s < 1$) yields profit $(p - s)Q_{\mathrm{new}}(p) \le (p - s)/p = 1 - s/p \le 1 - s = (1 - s)Q_{\mathrm{new}}(1)$, every surviving seller $s > 0$ and the unit atom at $s = 0$ retain their highest optimal offers $a_{\mathrm{new}}(s) = a(s) \ge 1$ (with $a_{\mathrm{new}}(0) = 1$ and $U_{\mathrm{new}}(0) = 1$).
\item \emph{Welfare change on high rows:} In the high rows $v \ge 1$ (total buyer mass $Q(1) = 1$), trades with positive costs $s > 0$ are unchanged, whereas every nonpositive cost $s \le 0$ originally traded with every high row $v \ge 1$ in both $\SO$ ($a(s) \le a(0) = 1 \le v$), $\BO$ ($s \le 0 = p(1) \le p(v)$), and $\FB$ ($s \le 0 < 1 \le v$). Moving each $s \le 0$ up to $0$ decreases $v - s$ by $-s$, so $\SO_{\ge 1}$, $\BO_{\ge 1}$, and $\FB_{\ge 1}$ each decrease by exactly $1 \cdot \int_{s \le 0} (-s)\,d\mu_S(s) = M$. Thus $\SO_{\ge 1} + \BO_{\ge 1} - \lambda\FB_{\ge 1}$ decreases by $(2 - \lambda)M = (1 + \beta)M$.
\item \emph{New low rows ($v \in (0, 1)$):} Because $a_{\mathrm{new}}(s) \ge 1$ for all $s \ge 0$, no seller trades with any new low row in $\SO$ ($\SO_{\mathrm{new}, <1} = 0$). Every new low-row buyer $v \in (0, 1)$ obtains profit $v$ at offer $0$ and at most $(v - p)F(p) \le (v - p)/(1 - p) < v$ at any $p \in (0, v]$, so $p_{\mathrm{new}}(v) = 0$ and $\BO_{\mathrm{new}, <1} = \int_{(0, 1)} v\,d\nu(v)$, while $\FB_{\mathrm{new}, <1} = \int_{(0, 1)} G(v)\,d\nu(v)$. The new lowest seller cost is $0$ with unit mass and $U_{\mathrm{new}}(0) = 1$, so its profit reserve is $h$. Hence
\[
\Phi_{\mathrm{new}}(\nu) = h + \int_{(0, 1)} \bigl(\lambda G(x) - x\bigr)\,d\nu(x).
\]
\end{enumerate}

By the same layer-cake integration as in Lemma~\ref{lem:worst-buyer-tail} (without the top atom at $1$, which is already counted in the high rows), $\sup_\nu \Phi_{\mathrm{new}}(\nu) \le b(G)$. Conversely, taking the continuous optimal measure on $[r, 1)$ with upper tail $1/x - 1$, rounding its support downward onto a fine finite grid in $[0, 1)$ and discarding any mass rounded to $0$ preserves $\nu([x, 1)) \le 1/x - 1$; since $x \mapsto [\lambda G(x) - x]_+$ is continuous and vanishes at $0$, finite-support measures $\nu$ approach $b(G)$ arbitrarily closely:
\begin{equation}\label{eq:sup-Phi-new}
\sup_{\nu} \Phi_{\mathrm{new}}(\nu) = b(G).
\end{equation}

Finally, count the two-way trade pairs of $(\mu_S^{\mathrm{new}}, \mu_B^{\mathrm{new}})$ (after pruning any redundant sellers, which can only remove pairs):
\begin{itemize}
\item No two-way trade pair involves a new low row $v < 1$, since $a_{\mathrm{new}}(s) \ge 1 > v$ for all sellers.
\item Every two-way trade pair $(s, v)$ with $s > 0$ and $v \ge 1$ was already a two-way trade pair in the original market.
\item Every two-way trade pair $(0, v)$ with $v \ge 1$ was \emph{also} already present in the original market, because $0 = p(1) \in \supp\mu_S$ satisfied $0 \le p(v)$ and $a(0) = 1 \le v$.
\item Meanwhile, since $s_0 < 0$, the original market contained the additional distinct two-way trade pair $(s_0, 1)$ (as $s_0 < 0 = p(1)$ and $a(s_0) \le a(0) = 1$), which has been eliminated.
\end{itemize}
Thus $(\mu_S^{\mathrm{new}}, \mu_B^{\mathrm{new}})$ has \emph{at most $k$ two-way trade pairs}. Writing $\cE := \cJ - h m_0 U(s_0) - h m_T P(T)$ for the net margin in~\eqref{eq:finite-strengthened}, the inductive hypothesis gives $\cE_{\mathrm{new}}(\nu) \ge 0$ for every admissible $\nu$, and therefore by~\eqref{eq:sup-Phi-new} and~\eqref{eq:Phi-target},
\[
0 \le \inf_\nu \cE_{\mathrm{new}}(\nu) = \cE - (1 + \beta)M + \Phi - \sup_\nu \Phi_{\mathrm{new}}(\nu) = \cE - (1 + \beta)M + \Phi - b(G) \le \cE. \qedhere
\]
\end{proof}

\subsection{Fixed trade thresholds and the convex deficit polyline}\label{subsec:polyline-dp}

To prove~\eqref{eq:Phi-target}, first merge all high rows $v \ge 1$ in the original market into a single unit atom at $1$, keeping the entire seller measure $\mu_S$ unchanged. Because $Q(p)$ is unchanged for $p \le 1$ and becomes $0$ for $p > 1$, every seller $s \le 0$ (whose original highest optimal offer satisfied $a(s) \le a(0) = 1$) keeps the exact same optimal profit $U(s)$ and highest optimal offer $a(s) \le 1$, whereas every seller $s \in (0, 1)$ uniquely offers $1$ (by~\eqref{eq:mutual-caps}, $(p - s)Q(p) \le 1 - s/p < 1 - s$ for $s < p < 1$) and sellers $s \ge 1$ earn zero profit. Thus neither $U(s_0)$, nor low-row seller trades $\SO_{<1}$, nor low-row buyer trades $\BO_{<1}$ and $\FB_{<1}$ change: $\Phi$ is completely preserved, and we need only analyze a finite market consisting of a unit-mass \emph{top row} at $t$ (initially $t = 1$) and finitely many low rows $s_0 < x_1 < \dots < x_m < t$ of masses $\omega_1, \dots, \omega_m > 0$.

For any buyer value $v \ge s_0$ (in either a finite unnormalized market or a general probability market on $[0, \infty)$ with $s_0 = 0$), define the \emph{seller acceptance threshold}
\begin{equation}\label{eq:dv-def}
d(v) := s_0 + \int_{s_0}^\infty \ind_{\{a(s) \le v\}}\,ds.
\end{equation}
Because $a(\cdot)$ is nondecreasing and $a(s) \ge s$, the function $d(v)$ is nondecreasing and satisfies $s_0 \le d(v) \le v$.

\begin{lemma}[Seller upper-tail inequality and strict threshold cutoff]\label{lem:seller-tail}
Let $\mu_B$ be any buyer probability distribution on $[0, \infty)$ with $\E[B] < \infty$ (with $s_0 := 0$), or any finite-support positive measure with $\min\supp\mu_B > s_0$ and top row $t = \max\supp\mu_B$. Then:
\begin{enumerate}
\item For every $s \ge s_0$, $U(s) = \int_s^\infty Q(a(y))\,dy = \int (d(v) - s)_+\,d\mu_B(v)$, and for every $x \ge s_0$,
\begin{equation}\label{eq:seller-tail-ineq}
A(x) := \int_{\{v \ge x\}} \bigl(d(v) - x\bigr)\,d\mu_B(v) = U(d(x)) - \bigl(x - d(x)\bigr)Q(x) \ge 0.
\end{equation}
\item In the finite-support case with top row $t$ of positive mass, $d(t) = t$, whereas for every $x \in (s_0, t)$, $d(x) < x$ strictly and a seller $s \in \supp\mu_S$ satisfies $a(s) \le x$ if and only if $s < d(x)$. Consequently, $W_S(x) = C(x, d(x))$.
\end{enumerate}
\end{lemma}

\begin{proof}
The function $U(s) = \max_{p \ge s} (p - s)Q(p)$ is convex and Lipschitz (with constant $Q(s_0)$) on $[s_0, \infty)$, and $0 \le U(s) \le \int (v - s)_+\,d\mu_B(v) \to 0$ as $s \to \infty$. At every point of differentiability, the supporting line $p = a(s)$ gives $U'(s) = -Q(a(s))$. By absolute continuity and Tonelli's theorem,
\[
U(s) = \int_s^\infty Q(a(y))\,dy = \int \left(\int_s^\infty \ind_{\{a(y) \le v\}}\,dy\right)d\mu_B(v) = \int \bigl(d(v) - s\bigr)_+\,d\mu_B(v).
\]
Testing the suboptimal offer $p = x \ge d(x)$ for a seller of cost $s = d(x)$ gives $U(d(x)) \ge (x - d(x))Q(x)$. On the other hand, since $d$ is nondecreasing, for every $v \ge 0$ we have:
\begin{itemize}
\item if $v < x$, then $d(v) \le d(x)$, so $(d(v) - d(x))_+ = 0$;
\item if $v \ge x$, then $d(v) \ge d(x)$, so $(d(v) - d(x))_+ = d(v) - d(x) = (d(v) - x) + (x - d(x))$.
\end{itemize}
Integrating over $\mu_B(dv)$ yields $U(d(x)) = \int_{\{v \ge x\}} (d(v) - x)\,d\mu_B(v) + (x - d(x))Q(x)$, proving~\eqref{eq:seller-tail-ineq}.

In the finite-support case with top row $t$, every seller $s < t$ has $a(s) \le t$ while $s \ge t$ offers $s$, so $d(t) = t$. For $x \in (s_0, t)$, any seller $s \in [s_0, x)$ sufficiently close to $x$ (specifically, $x - s < (t - x)\mu_B(\{t\})/Q(s_0)$) earns strictly more from offering $t$ than from any $p \le x$, so $a(s) > x$ on a left-neighborhood of $x$, giving $d(x) < x$. Finally, all $s \in [s_0, d(x))$ satisfy $a(s) \le x$ and all $s > d(x)$ satisfy $a(s) > x$. Because $\supp\mu_B$ is finite and $d(x) < x < t$, some fixed offer $\hat{p} \in \supp\mu_B$ with $\hat{p} > x$ is optimal for a sequence $s_n \downarrow d(x)$; by continuity of $s \mapsto (p - s)Q(p)$, $\hat{p}$ remains optimal at $s = d(x)$, so highest-price tie-breaking selects $a(d(x)) \ge \hat{p} > x$. Hence $a(s) \le x \iff s < d(x)$.
\end{proof}

Now fix the seller measure $\mu_S$ (with minimum support point $s_0$ of mass $m_0$), fix a finite sequence of \emph{trials} $(x_1, d_1), \dots, (x_m, d_m)$ with $s_0 \le d_i < x_i < t$, $x_1 < \dots < x_m$, and $d_1 \le \dots \le d_m$, and ask: how large can
\[
\Phi = h m_0 U(s_0) + \sum_{i=1}^m \omega_i L(x_i, d_i)
\]
be across all finite buyer markets consisting of a unit atom at the top row $t$ and nonnegative masses $\omega_i \ge 0$ on a subset of the rows $\{x_i\}$ whose realized seller thresholds coincide with $d_i$?

Relaxing first to all weights $\omega_i \ge 0$ that satisfy the upper-tail condition~\eqref{eq:seller-tail-ineq} at every active row ($\omega_i > 0$) and replacing $U(s_0)$ by $\int (d(v) - s_0)\,d\mu_B(v) = (t - s_0) + \sum_i \omega_i(d_i - s_0)$, we place rows from top to bottom. At any stage, the rows already placed strictly above $x_i$ (starting from the top row of mass $q = 1$ and threshold $z = t$) affect lower rows solely through their total mass $q$ and mass-weighted average threshold $z \ge x_i$. Placing mass $\omega \ge 0$ at $(x_i, d_i)$ satisfies~\eqref{eq:seller-tail-ineq} at $x_i$ if and only if
\[
q(z - x_i) + \omega(d_i - x_i) \ge 0 \iff \omega \le \frac{z - x_i}{x_i - d_i}\,q \iff z' := \frac{q z + \omega d_i}{q + \omega} \ge x_i.
\]
By homogeneity in $q$, the maximum relaxed objective contributed by rows $\{1, \dots, i\}$ plus the $s_0$-profit term from state $(q, z)$ has the form $q X_i(z)$, starting from $X_0(z) := h m_0(z - s_0)$ for $z \ge s_0$. Suppose inductively that $X_{i-1}$ is linear on $[x_i, \infty)$ with slope $\rho_{i-1}$, so $X_{i-1}(y) = X_{i-1}(x_i) + (y - x_i)\rho_{i-1}$ for $y \ge x_i$. Since $z, z' \ge x_i$, choosing weight $\omega \in \bigl[0, q(z - x_i)/(x_i - d_i)\bigr]$ yields total value
\[
(q + \omega)X_{i-1}(z') + \omega L(x_i, d_i) = q X_{i-1}(z) + \omega\Bigl[X_{i-1}(x_i) + L(x_i, d_i) - (x_i - d_i)\rho_{i-1}\Bigr].
\]
Because the right-hand side is affine in $\omega$, its maximum over $\omega \in \bigl[0, q(z - x_i)/(x_i - d_i)\bigr]$ is attained either at $\omega = 0$ (deleting row $i$) or at $\omega = q(z - x_i)/(x_i - d_i)$ (filling row $i$ to capacity, where $z' = x_i$). Dividing by $q$ shows that $X_i$ agrees with $X_{i-1}$ on $[s_0, x_i]$ and is linear on $[x_i, \infty)$ with updated slope
\begin{equation}\label{eq:slope-update}
\rho \longleftarrow \max\left\{\rho,\ \frac{X(x_i) + L(x_i, d_i)}{x_i - d_i}\right\}.
\end{equation}

This motivates the central one-dimensional object of the proof.

\begin{definition}[Deficit polyline]\label{def:polyline}
Given a seller measure $\mu_S$ with $s_0 = \min\supp\mu_S$ and $m_0 = \mu_S(\{s_0\})$ (or initial slope $\rho_{\mathrm{init}} = 0$ in Section~\ref{sec:general}) and a finite list of trials $(x_1, d_1), \dots, (x_m, d_m)$ with $s_0 \le d_i < x_i$, $x_1 < \dots < x_m$, and $d_1 \le \dots \le d_m$, the \emph{deficit polyline} $X : [s_0, \infty) \to \R$ starts at $X(s_0) = 0$ with slope $\rho = h m_0$, integrates $X' = \rho$ between trials, and updates its right-hand slope $\rho(x_i) := X'_+(x_i)$ at each trial $x_i$ according to~\eqref{eq:slope-update}. We say that a trial $x_i$ is a \emph{strict lift} if $\rho(x_i) > \rho(x_i^-)$. Deleting all non-lifting trials leaves $X$ unchanged.
\end{definition}

\begin{proposition}[Exact market realization and midpoint decomposition]\label{prop:polyline-duality}
Fix a finite-support seller measure $\mu_S$, a top-row value $t > s_0$, and a trial list $(x_i, d_i)_{i=1}^m$ with $s_0 \le d_i < x_i < t$. Let $X$ be the deficit polyline of Definition~\ref{def:polyline}.
\begin{enumerate}
\item Keeping only the strictly lifting trials, re-indexed as $x_1 < \dots < x_n < x_{n+1} := t$ (with $n = 0$ if no trial lifts), define upper-tail masses backwards from $q_{n+1} := 1$ by
\begin{equation}\label{eq:realizing-weights}
q_i := \frac{x_{i+1} - d_i}{x_i - d_i}\,q_{i+1}, \qquad \omega_i := q_i - q_{i+1} = \frac{x_{i+1} - x_i}{x_i - d_i}\,q_{i+1} > 0 \qquad (1 \le i \le n).
\end{equation}
In the buyer market $\mu_B^*$ placing mass $1$ at $t$ and mass $\omega_i$ at $x_i$ ($1 \le i \le n$), every row $x_i$ realizes the exact strict seller cutoff $\{s \in \supp\mu_S : a(s) \le x_i\} = \supp\mu_S \cap [s_0, d_i)$, and $\mu_B^*$ attains
\begin{equation}\label{eq:X-market-max}
X(t) = \max_{\mu_B} \left\{h m_0 U(s_0) + \sum_{i=1}^m \omega_i L(x_i, d_i)\right\},
\end{equation}
where $\mu_B$ ranges over all buyer markets with unit mass at $t$ and nonnegative masses $\omega_i$ on subsets of $\{x_1, \dots, x_m\}$ whose adverse seller offers realize the thresholds $d_i$ on all positive-mass rows.
\item Let $\mu_B^*$ be the realizing market~\eqref{eq:realizing-weights} for $X(v)$ ($v > s_0$). For any cut point $a \in [s_0, v)$, let $q := 1 + \sum_{a < x_i < v} \omega_i$ and $z := \bigl(v + \sum_{a < x_i < v} \omega_i d_i\bigr)/q$ denote the total mass and average threshold of all rows strictly above $a$. Then $z > a$ and
\begin{equation}\label{eq:midpoint-decomposition}
X(v) = q\bigl[X(a) + (z - a)\rho(a)\bigr] + \sum_{a < x_i < v} \omega_i L(x_i, d_i).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
By the dynamic-programming derivation preceding Definition~\ref{def:polyline}, $X(t)$ is an upper bound on the right-hand side of~\eqref{eq:X-market-max} (since every realizing market satisfies~\eqref{eq:seller-tail-ineq} at its positive-mass rows and $U(s_0) = (t - s_0) + \sum_i \omega_i(d_i - s_0)$ by Lemma~\ref{lem:seller-tail}), and $X(t)$ is achieved in the relaxed program by the positive weights~\eqref{eq:realizing-weights}. To verify that $\mu_B^*$ actually realizes the thresholds $d_i$ under adverse seller tie-breaking, note that the upper tail of $\mu_B^*$ at $x_j$ is $Q^*(x_j) = q_j$ ($1 \le j \le n + 1$), and direct algebra from~\eqref{eq:realizing-weights} gives, for every cost $s$ and every $1 \le i \le n$,
\[
(x_i - s)q_i - (x_{i+1} - s)q_{i+1} = \omega_i(d_i - s).
\]
Because $\omega_i > 0$ and $d_1 \le d_2 \le \dots \le d_n$, the sequence $j \mapsto (x_j - s)q_j$ ($1 \le j \le n + 1$) strictly decreases while $d_j > s$, stays flat where $d_j = s$, and strictly increases once $d_j < s$. Thus for every $s < t$, its largest maximizer $a(s) = x_k$ satisfies $x_k \le x_i$ if and only if $s < d_i$ (even when consecutive thresholds coincide). Summing the same identity at $s = s_0 \le d_1$ yields $U(s_0) = (x_1 - s_0)q_1 = (t - s_0) + \sum_{i=1}^n \omega_i(d_i - s_0)$, proving~(1).

For~(2), if there are no kept rows in $(a, v)$ then $q = 1$, $z = v > a$, and $X(v) = X(a) + (v - a)\rho(a)$. Otherwise let $x_{i_0}$ be the smallest kept row in $(a, v)$; applying~\eqref{eq:seller-tail-ineq} at $x_{i_0}$ gives $q(z - x_{i_0}) \ge 0$, so $z \ge x_{i_0} > a$. In the top-down recursion, after processing rows in $(a, v)$ we arrive at state $(q, z)$ with $z > a$, from which the remaining trials in $(s_0, a]$ contribute exactly $q X_{\le a}(z) = q\bigl[X(a) + (z - a)\rho(a)\bigr]$, giving~\eqref{eq:midpoint-decomposition}.
\end{proof}

Define the area-margin functional
\begin{equation}\label{eq:H-def}
H(v) := \beta V(v) + W_B(v) - X(v).
\end{equation}
By~\eqref{eq:X-market-max}, Theorem~\ref{thm:finite-strengthened} holds for all finite-support markets if and only if $H(v) \ge h P(v)$ holds for all finite-support deficit polylines. Together with the companion slope bound, the two fundamental polyline invariants are
\begin{equation}\label{eq:polyline-invariants}
\rho(x) \le h F(x^-) \quad (x > s_0), \qquad H(v) \ge h P(v) \quad (v > s_0).
\end{equation}
Using $X(x) + L(x, d) = V(x) - C(x, d) - H(x)$, the candidate quotient in~\eqref{eq:slope-update} can also be rewritten usefully as
\begin{equation}\label{eq:quotient-H-form}
\frac{X(x) + L(x, d)}{x - d} = \frac{V(x) - C(x, d) - H(x)}{x - d}.
\end{equation}

\section{Reference Offer Curves and the One-Sided Polyline Bound}\label{sec:reference-curves}

\subsection{Saturated upper-tail tangents and the zero-depth curve}

We first record the continuous upper-tail maximization formula that turns the fixed-offer bounds of Section~\ref{sec:fixed-offer} into a family of convex reference curves.

\begin{lemma}[Upper-tail maximization as a tangent extension]\label{lem:tangent-max}
Let $0 < t \le v$, and let $A : [0, t] \to [0, \infty)$ be a continuous nondecreasing function that vanishes in a neighborhood of $0$. Define
\begin{equation}\label{eq:Z-def}
Z(t) := t\int_0^t \frac{A(s)}{s^2}\,ds, \qquad \text{so that } t Z'(t) - Z(t) = A(t).
\end{equation}
Over all finite nonnegative Borel measures $\nu$ on $(0, t]$ satisfying $\nu([s, t]) \le v/s - 1$ for all $s \in (0, t]$ (with $\nu(\{v\}) = 0$ when $t = v$), we have
\begin{equation}\label{eq:tangent-max}
\max_{\nu} \int_{(0, t]} A(x)\,d\nu(x) = v\int_0^t \frac{A(s)}{s^2}\,ds + \frac{v - t}{t}\,A(t) = Z(t) + (v - t)Z'(t).
\end{equation}
If $A = [L]_+$ where $L$ is convex on $[0, t]$ with $L(0) = 0$ and $L'_+(0) < 0$, then $Z'(t) = \int_0^t A'(s)\,ds/s$ is nondecreasing (so $Z$ is convex), and $\max_\nu \int_{(0, t]} L(x)\,d\nu(x)$ has the same value~\eqref{eq:tangent-max}. Translating the origin to $p < t$ replaces $\nu([s, t]) \le (v - 0)/s - 1$ by $\nu([s, t]) \le (v - s)/(s - p)$, attained by density $(v - p)/(s - p)^2$ on the positive support of $A$ plus an atom of mass $(v - t)/(t - p)$ at $t$.
\end{lemma}

\begin{proof}
Write $A(x) = \int_0^x dA(s)$. For any feasible $\nu$, Tonelli's theorem and $\nu([s, t]) \le v/s - 1$ give
\[
\int_{(0, t]} A(x)\,d\nu(x) = \int_{(0, t]} \nu([s, t])\,dA(s) \le \int_0^t \left(\frac{v}{s} - 1\right)dA(s) = \frac{v - t}{t}A(t) + v\int_0^t \frac{A(s)}{s^2}\,ds,
\]
where the last step integrates by parts. Equality holds for the measure $\nu^*$ having density $v/s^2$ on $(r_0, t)$ (where $r_0 > 0$ is the start of $\supp A$) and an atom of mass $(v - t)/t$ at $t$ (or $\nu^* = 0$ if $A \equiv 0$). When $A = [L]_+$, $\nu^*$ is supported where $L \ge 0$, so maximizing $\int L\,d\nu$ gives the identical value; translation $s \mapsto p + (s - p)$ yields the shifted formula.
\end{proof}

Consider now the normalized zero-depth setting: $F(0) = 1$, $V(0) = 0$, $(1 - s)F(s) \le 1$ on $[0, 1)$, and $G(x) = \int_0^x F(s)\,ds$, so $W_B(x) = P(x) = x$ for $x \in [0, 1]$. If we restrict to polylines that only use threshold $d = 0$ at trials in $(0, t]$ ($0 < t \le 1$) and evaluate at a top row $v \ge t$, then in the realizing market~\eqref{eq:X-market-max} seller $0$ prefers $v$ over every $x_i \le t$ ($\iff \nu([s, t]) \le (v - s)/s$), $U(0) = v$, and $L(x, 0) = \lambda G(x) - x =: L(x)$. Setting $w(s) := [L(s)]_+$ and $Y(t) := h t + t\int_0^t w(s)s^{-2}\,ds$, Proposition~\ref{prop:polyline-duality} and Lemma~\ref{lem:tangent-max} (approximating $\nu^*$ from below by rounding support points leftward onto a fine grid and dropping mass at $0$) yield
\begin{equation}\label{eq:sup-zero-threshold}
\sup_{X : d_i \equiv 0 \text{ on } (0, t]} X(v) = Y(t) + (v - t)Y'(t), \qquad t Y'(t) - Y(t) = w(t).
\end{equation}
At $t = 1$, the endpoint height and left-derivative of $Y$ are
\begin{equation}\label{eq:bG-RG}
b(G) = Y(1) = h + \int_0^1 \frac{w(s)}{s^2}\,ds, \qquad R(G) = Y'(1) = h + \int_0^1 \frac{w'(s)}{s}\,ds = b(G) + w(1).
\end{equation}
Notice that deleting seller mass on $[1, \infty)$ gives $F|_{[0, 1)} \in \cP$ with $m_F = F(1^-)$ and $g_F = G(1)$, and Lemma~\ref{lem:worst-buyer-tail} relates $(b(G), R(G))$ directly to $T(F)$:
\[
b(G) = h + T(F) - L(1), \qquad R(G) = h + [T(F)]_+.
\]
Consequently, Proposition~\ref{prop:fixed-offer-bounds} ($T(F) \le h(m_F - 1)$ and $T(F) \le g_F - 2h$) translates into the exact endpoint slope and area inequalities for $Y$:
\begin{equation}\label{eq:bG-RG-bounds}
R(G) \le h F(1^-), \qquad b(G) \le 1 - h + \beta G(1).
\end{equation}

\paragraph{Why the ordinary area bound alone cannot close an induction.}
On a platform $F_N$ ($N \ge 2$), the ordinary area bound requires $X(1) \le \cA_N := 1 - h + \beta g_N$, whereas preventing a zero-threshold trial at $x = 1$ from lifting the slope above $h N$ via~\eqref{eq:slope-update} requires $X(1) \le h N - \lambda g_N + 1$. Evaluating $b_N := b(G_N)$ at the two critical platforms shows why tracking only $\cA_N$ fails:
\[
\begin{aligned}
N = 2 &: \quad b_2 = h\cdot 2 - \lambda g_2 + 1 < \cA_2, \\
N = N_* &: \quad b_{N_*} = \cA_{N_*} < h N_* - \lambda g_{N_*} + 1.
\end{aligned}
\]
At $N = 2$, an arrival height equal to $\cA_2$ is already too large and would cause the next slope to exceed $2h$. By contrast, the curve $Y$ satisfies \emph{both} tight bounds simultaneously across all platforms. Our strategy is therefore to extend $Y$ to incorporate costs below any buyer offer $p$.

\subsection{Embedding sub-offer costs into the reference curve}

Fix a seller measure $\mu_S$ and any price $p$ with $\pi := F(p) > 0$, and write $M_p := V(p)$. When $p$ is an optimal offer at $v$, $P(v) = (v - p)\pi$ and $W_{B,p}(v) := (v - p)\pi + M_p$. Define the \emph{reference offer curve} $Y_p : [p, \infty) \to \R$ by
\begin{equation}\label{eq:Yp-def}
\begin{aligned}
L_p(s) &:= \lambda\bigl[V(s) - V(p)\bigr] - (s - p)\pi, \qquad
E_p(v) := (v - p)\int_p^v \frac{[L_p(s)]_+}{(s - p)^2}\,ds, \\
J(p, \pi) &:= \min_{c \le p} \bigl\{V(c) + (p - c)h\pi\bigr\} = \int_{-\infty}^p \min\bigl(F(s), h\pi\bigr)\,ds, \\
Y_p(v) &:= h(v - p)\pi + \beta M_p + J(p, \pi) + E_p(v).
\end{aligned}
\end{equation}
The equivalence of the two formulas for $J(p, \pi)$ follows immediately by convexity of $V$ ($V' = F$): choosing a quantile $c_* \le p$ with $F(c_*^-) \le h\pi \le F(c_*)$ minimizes $c \mapsto V(c) + (p - c)h\pi$, and splitting the integral at $c_*$ gives $V(c_*) + (p - c_*)h\pi = \int_{-\infty}^p \min(F(s), h\pi)\,ds$. Geometrically, $J(p, \pi)$ is the aggregate distance to $p$ of the cheapest $h\pi$ units of seller mass, and satisfies $h M_p \le J(p, \pi) \le M_p$.

\begin{lemma}[Local step compatibility and domination of $Y_p$]\label{lem:Yp-properties}
Fix $p$ with $\pi = F(p) > 0$. The function $Y_p$ is convex on $[p, \infty)$ with $Y_p'(v) \ge h\pi$ and $(v - p)Y_p'(v) - Y_p(v) = [L_p(v)]_+ - \beta M_p - J(p, \pi)$. Moreover, at any buyer value $v > p$ for which $p = p(v)$ is the buyer's adverse optimal offer:
\begin{enumerate}
\item For every threshold $d \le p$, if $X(v) \le Y_p(v)$, then the updated slope at $(v, d)$ in~\eqref{eq:slope-update} satisfies
\begin{equation}\label{eq:Yp-step}
\frac{X(v) + L(v, d)}{v - d} \le Y_p'(v).
\end{equation}
\item Regardless of whether $p$ was optimal at earlier buyer values, $Y_p$ simultaneously obeys
\begin{equation}\label{eq:Yp-bounds}
Y_p'(v) \le h F(v^-), \qquad Y_p(v) \le \beta V(v) + W_B(v) - h P(v).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Since $L_p$ is convex with $L_p(p) = 0$ and $(L_p)'_+(p) = (\lambda - 1)\pi < 0$, Lemma~\ref{lem:tangent-max} implies that $E_p$ (and hence $Y_p$) is convex with $(v - p)E_p'(v) - E_p(v) = [L_p(v)]_+$, giving the differential identity for $Y_p$.

For~(1), when $p = p(v)$ and $d \le p$, we have $L(v, d) = L_p(v) - \beta M_p - C(v, d)$, $C(v, d) \ge V(d)$ (since $v > p \ge d$, $(v - s)_+ \ge (d - s)_+$ for $s < d$), and $Y_p'(v) \ge h\pi$. Testing $c = d$ in the minimum defining $J(p, \pi)$ yields
\[
C(v, d) + (p - d)Y_p'(v) \ge V(d) + (p - d)h\pi \ge J(p, \pi).
\]
Adding this to $(v - p)Y_p'(v) - Y_p(v) \ge L_p(v) - \beta M_p - J(p, \pi)$ gives $(v - d)Y_p'(v) - Y_p(v) \ge L(v, d)$, which rearranges to~\eqref{eq:Yp-step} once $X(v) \le Y_p(v)$.

For~(2), rescale $[p, v]$ to $[0, 1]$ by setting $\tilde{f}(x) := F(p + (v - p)x)/\pi$ for $x \in [0, 1)$ and $\widetilde{G}(x) := \int_0^x \tilde{f}(s)\,ds$. Optimality of $p$ at $v$ implies $(v - (p + (v - p)x))F(p + (v - p)x) \le (v - p)\pi$, i.e., $(1 - x)\tilde{f}(x) \le 1$, while $\tilde{f}(0) = 1$, so $\tilde{f} \in \cP$ with $m_{\tilde{f}} = F(v^-)/\pi$. Changing variables in~\eqref{eq:Yp-def} expresses $Y_p(v)$ and $Y_p'(v)$ in terms of~\eqref{eq:bG-RG}:
\[
Y_p(v) = \beta M_p + J(p, \pi) + P(v) b(\widetilde{G}), \qquad Y_p'(v) = \pi R(\widetilde{G}).
\]
Applying~\eqref{eq:bG-RG-bounds} immediately gives $Y_p'(v) \le \pi h m_{\tilde{f}} = h F(v^-)$ and
\[
\bigl[\beta V(v) + W_B(v) - h P(v)\bigr] - Y_p(v) = \bigl(M_p - J(p, \pi)\bigr) + P(v)\bigl[1 - h + \beta\widetilde{G}(1) - b(\widetilde{G})\bigr] \ge 0. \qedhere
\]
\end{proof}

\subsection{Statement of the one-sided polyline lemma}

Return to the outer induction hypothesis of Section~\ref{sec:minimal-counterexample}: fix $k \ge 0$ and assume Theorem~\ref{thm:finite-strengthened} holds for all finite-support markets with at most $k$ two-way trade pairs. Given a finite-support seller measure $\mu_S$ (with $s_0 = \min\supp\mu_S$, mass $m_0$) and a trial list $(x_1, d_1), \dots, (x_m, d_m)$ ($s_0 \le d_i < x_i$, $p(x_i)$ computed under $\mu_S$), we call a support pair $(s, x_i)$ with $s \in \supp\mu_S$ an \emph{internal trade pair} of the trial list if $s \le p(x_i)$ and $s < d_i$. By Proposition~\ref{prop:polyline-duality}(1), in the realizing market for $X(v)$, every two-way trade pair among the non-top rows is an internal trade pair of the trial list.

\begin{lemma}[One-sided polyline lemma]\label{lem:one-sided-polyline}
Assume Theorem~\ref{thm:finite-strengthened} holds for all finite-support markets with at most $k$ two-way trade pairs. Then for every finite-support seller measure $\mu_S$ and every trial list $(x_i, d_i)_{i=1}^m$ having at most $k$ internal trade pairs, the deficit polyline $X$ satisfies:
\begin{enumerate}
\item $\rho(t) \le h F(t^-)$ at every trial point $t \in \{x_1, \dots, x_m\}$; and
\item $X(v) \le Y_{p(v)}(v)$ for every $v > s_0$ strictly above all trial points ($v > x_m$, or any $v > s_0$ when $m = 0$) whose adverse buyer offer covers all thresholds: $p(v) \ge \max_{1 \le i \le m} d_i$.
\end{enumerate}
\end{lemma}

\paragraph{How Lemma~\ref{lem:one-sided-polyline} completes the proof of Theorem~\ref{thm:finite-strengthened}.}
In the merged market of Section~\ref{subsec:polyline-dp} (obtained from a $(k + 1)$-pair market normalized by~\eqref{eq:mutual-normalization} with $s_0 < 0$), the low buyer rows $s_0 < x_1 < \dots < x_m < 1$ have thresholds $d_i = d(x_i) \le 0$ (since $a(0) = 1 > x_i$). Every internal trade pair $(s, x_i)$ was a two-way trade pair in the original $(k + 1)$-pair market and differs from $(0, 1)$ because $x_i < 1$, so there are at most $k$ internal trade pairs. Moreover, at the top row $v = 1$, $p(1) = 0 \ge \max_i d_i$ and $F(0) = 1$. Proposition~\ref{prop:polyline-duality}(1) and Lemma~\ref{lem:one-sided-polyline}(2) therefore yield
\[
\Phi \le X(1) \le Y_0(1) = h(1 - 0)\cdot 1 + \beta M + J(0, 1) + E_0(1) = \beta M + J(0, 1) + b(G) \le (1 + \beta)M + b(G),
\]
establishing~\eqref{eq:Phi-target}. Lemma~\ref{lem:inductive-reduction} then completes the induction for Theorem~\ref{thm:finite-strengthened}.

Before proving Lemma~\ref{lem:one-sided-polyline}, we isolate the exact point where the outer induction hypothesis on $k$-pair markets enters.

\begin{lemma}[Prefix area bound below an uncovered threshold]\label{lem:prefix-H}
Under the hypotheses of Lemma~\ref{lem:one-sided-polyline}, suppose some trial $(t, d)$ satisfies $p(t) < d$. Then for every $v \in (s_0, t]$, the polyline truncated to trials strictly before $v$ satisfies
\begin{equation}\label{eq:prefix-H}
H(v) = \beta V(v) + W_B(v) - X(v) \ge h P(v).
\end{equation}
\end{lemma}

\begin{proof}
Fix $v \in (s_0, t]$, keep only trials $x_i < v$ (note that arrival height $X(v)$ depends only on trials strictly before $v$), delete any non-lifting trials among them, and form the realizing finite market $\mu_B^*$ with unit top row at $v$ via Proposition~\ref{prop:polyline-duality}(1) (pruning any seller atoms $s \ge v$, which leaves $X(v), V(v), W_B(v), P(v), m_0 U(s_0)$ unchanged). Every non-top two-way trade pair $(s, x_i)$ ($x_i < v$) is an internal trade pair of the original list with $x_i < t$. Every top-row two-way trade pair $(s, v)$ satisfies $s \le p(v) \le p(t) < d$, which implies that $(s, t)$ is an internal trade pair of the excluded trial $(t, d)$ in the original list. Thus the map sending $(s, x_i) \mapsto (s, x_i)$ ($x_i < v$) and $(s, v) \mapsto (s, t)$ injects the two-way trade pairs of $(\mu_S, \mu_B^*)$ into the internal trade pairs of the original list, so $(\mu_S, \mu_B^*)$ has at most $k$ two-way trade pairs. Applying~\eqref{eq:finite-strengthened} to $(\mu_S, \mu_B^*)$ gives
\begin{align*}
h m_0 U(s_0) + h P(v) &\le \cJ(\mu_S, \mu_B^*) = \beta V(v) + W_B(v) - \sum_{x_i < v} \omega_i L(x_i, d_i) \\
&= \beta V(v) + W_B(v) - X(v) + h m_0 U(s_0),
\end{align*}
and canceling $h m_0 U(s_0)$ yields~\eqref{eq:prefix-H}.
\end{proof}

We now prove Lemma~\ref{lem:one-sided-polyline} by inner induction on the number of trials $m$, proving the slope bound~(1) before the height bound~(2) at each $m$. For $m = 0$, only~(2) applies: for $v > s_0$, $p = p(v) \ge s_0$ has $\pi = F(p) \ge m_0$, so $J(p, \pi) \ge \int_{s_0}^p h m_0\,ds = h m_0(p - s_0)$ and $Y_p(v) \ge h(v - p)\pi + h m_0(p - s_0) \ge h m_0(v - s_0) = X(v)$.

Suppose for contradiction that Lemma~\ref{lem:one-sided-polyline} fails for some market with at most $k$ internal trade pairs, and choose a counterexample minimizing the number of trials $m \ge 1$ (breaking ties by failing~(1) before~(2)). Deleting any non-lifting trial leaves $X$ unchanged, does not increase internal trade pairs or $\max_i d_i$, and cannot hide a slope violation because $F(t^-)$ is nondecreasing and $\rho_{\mathrm{init}} = h m_0 \le h F(t^-)$ for $t > s_0$. Hence every trial in our minimal counterexample is a \emph{strict lift}. Let $(t, d) = (x_m, d_m)$ denote the final trial.

\subsection{Proof of the terminal slope bound}\label{subsec:slope-proof}

We first show that~(1) holds at the final trial $(t, d)$, and simultaneously establish~(2) whenever $d \le p(t)$.

\paragraph{Case 1: The buyer offer at $t$ already covers the threshold ($d \le p(t)$).}
Since thresholds are nondecreasing, all $m - 1$ preceding trials have $d_i \le d \le p(t)$. By minimality of $m$, Lemma~\ref{lem:one-sided-polyline}(2) holds for the $(m - 1)$-trial prefix evaluated at $t$, giving $X(t) \le Y_{p(t)}(t)$. Lemma~\ref{lem:Yp-properties} then immediately yields $\rho(t) \le Y'_{p(t)}(t) \le h F(t^-)$, proving~(1). Moreover, for any $v > t$ in~(2), since no trials occur after $t$ and $p(t) \le p(v)$ with $P(t) \ge (t - s_0)m_0 > 0$, we have $X(v) = X(t) + (v - t)\rho(t) \le Y_{p(t)}(t) + (v - t)Y'_{p(t)}(t)$, so~(2) follows at once from the deterministic tangent-extension inequality between reference curves, proved in Appendix~\ref{app:tangent-extension}:

\begin{proposition}[Tangent extension across buyer-offer switches]\label{prop:tangent-extension}
For any seller measure $\mu_S$ and any buyer values $t < v$ with $P(t) > 0$,
\begin{equation}\label{eq:tangent-extension}
Y_{p(t)}(t) + (v - t)Y'_{p(t)}(t) \le Y_{p(v)}(v).
\end{equation}
\end{proposition}

(When $p(t) = p(v)$, inequality~\eqref{eq:tangent-extension} is simply the convexity of $Y_{p(t)}$.)

\paragraph{Case 2: The threshold exceeds the buyer offer at $t$ ($p(t) < d$).}
Suppose for contradiction that $\rho(t) > h F(t^-)$. By Lemma~\ref{lem:prefix-H}, the ordinary area bound $H(x) \ge h P(x)$ holds for all $x \in (s_0, t]$. Shift and rescale types and masses so that
\[
d = 0, \qquad t = 1, \qquad P(1) = 1.
\]
Write $p(1) = -a < 0$ (noting $s_0 \le -a < 0$), $q := F(-a) = 1/(1 + a)$, $f := F(0^-) \ge q$, $N := F(1^-)$, $G(x) := V(x) - V(0)$, and $\xi(x) := X(x) - X(0)$. By optimality of $-a$ at $1$, $(1 - s)F(s) \le P(1) = 1$ for all $s < 1$; thus $F(s) \le 1/(1 - s)$ on $[0, 1/2]$ and $F(s) \le N$ on $[1/2, 1)$, giving $G(1) \le \log 2 + N/2$. Since $C(1, 0) = V(0) + 1 \cdot F(0^-) = V(0) + f$ and $H(1) \ge h P(1) = h$, identity~\eqref{eq:quotient-H-form} at $(1, 0)$ yields
\[
h N < \rho(1) = \frac{V(1) - C(1, 0) - H(1)}{1 - 0} \le G(1) - f - h \le \frac{N}{2} + (\log 2 - h) - f.
\]
Because $h > 1/2$ by~\eqref{eq:coarse-bounds}, we must have $N > 0$ and $(h - 1/2)N > 0$, whence $q \le f < \log 2 - h = \beta\log 2 < (1/5)(7/10) < 1/4$ and therefore $a = 1/q - 1 > 3$. Also, since the trial at $1$ is a strict lift,
\begin{equation}\label{eq:last-lift-jump}
0 < \rho(1) - \xi(1) = X(0) + L(1, 0) = \lambda G(1) - H(1) - f \le \lambda\left(\log 2 + \frac{N}{2}\right) - h - f = \frac{\lambda N}{2} - f,
\end{equation}
which in particular implies $\lambda N > 2f \ge 2q$.

Now examine the $(m - 1)$-trial prefix strictly before $1$ (whose thresholds all satisfy $d_i \le d = 0$). By minimality of $m$, its slope at $0$ obeys $\rho(0) \le h F(0^-) = h f$ (whether $0$ is inherited from $\rho_{\mathrm{init}} = h m_0 \le h f$ or from a trial $x_* \le 0$ where $F(x_*^-) \le f$). Apply the midpoint decomposition~\eqref{eq:midpoint-decomposition} at cut $a_0 = 0 < 1$ to the realizing market of the $(m - 1)$-trial arrival height $X(1)$: let $(x_i, d_i)$ ($0 < x_i < 1$, $d_i = -y_i \le 0$) be the kept trials in $(0, 1)$ with weights $\omega_i > 0$, total tail mass $q_{\mathrm{top}} = 1 + \sum_i \omega_i$, and average threshold $z_{\mathrm{top}} = \bigl(1 + \sum_i \omega_i d_i\bigr)/q_{\mathrm{top}} > 0$. Setting $\sigma := f + q/a \ge h f \ge \rho(0)$,~\eqref{eq:midpoint-decomposition} gives
\begin{align*}
\xi(1) = X(1) - X(0)
&\le \bigl(q_{\mathrm{top}} - 1\bigr)X(0) + q_{\mathrm{top}} z_{\mathrm{top}} \sigma + \sum_{0 < x_i < 1} \omega_i L(x_i, d_i) \\
&= \sigma + \sum_{0 < x_i < 1} \omega_i \bigl[X(0) + L(x_i, -y_i) - y_i\sigma\bigr].
\end{align*}

Let us bound the bracketed summand for any $x \in (0, 1)$ and $y \ge 0$. Expanding $X(0) + L(x, -y)$ via $H(0) = \beta V(0) + W_B(0) - X(0)$ gives
\[
X(0) + L(x, -y) - y\sigma = \lambda G(x) - \bigl[H(0) + W_B(x) - W_B(0)\bigr] - \bigl[C(x, -y) + y\sigma - V(0)\bigr].
\]
For the first bracket, $H(0) \ge h P(0)$ (by Lemma~\ref{lem:prefix-H}) and monotonicity of $W_B - P$ give $H(0) + W_B(x) - W_B(0) \ge h P(0) + P(x) - P(0) \ge h P(x) \ge h(x + a)q = h\bigl[1 - q(1 - x)\bigr]$ (testing offer $-a$ at $x$ and using $(1 + a)q = 1$). For the second bracket, $V(0) - V(-y) \le y F(0^-) = y f$ and $C(x, -y) = V(-y) + (x + y)F((-y)^-)$, so
\[
C(x, -y) + y\sigma - V(0) \ge (x + y)F((-y)^-) + y(\sigma - f) = (x + y)F((-y)^-) + \frac{q y}{a} \ge q x,
\]
because when $y < a$ we have $-y > -a$ so $F((-y)^-) \ge F(-a) = q$, whereas when $y \ge a$ the second term alone is $q y / a \ge q > q x$. Combining both brackets yields
\[
X(0) + L(x, -y) - y\sigma \le g(x) := \lambda G(x) - h - q\bigl[(1 + h)x - h\bigr].
\]
The function $g$ is convex on $[0, 1]$, with $g(0) = -h(1 - q) \le 0$, $g(1/2) \le \lambda\log 2 - h - q(1 - h)/2 = -q(1 - h)/2 \le 0$ (since $G(1/2) \le \log 2$), and $g(1) = \lambda G(1) - h - q \le \lambda(\log 2 + N/2) - h - q = (\lambda N - 2q)/2$. By convexity on $[0, 1/2]$ and $[1/2, 1]$, we obtain $g(x) \le (\lambda N - 2q)(x - 1/2)_+$ for all $x \in [0, 1]$.

Finally, in the realizing market~\eqref{eq:realizing-weights} for $X(1)$, every kept trial has $d_j \le 0$, so $x_j q_j - x_{j+1}q_{j+1} = \omega_j d_j \le 0$ for all $x_j > 0$; summing to the top row $x_{\mathrm{top}} = 1$ ($q_{\mathrm{top}} = 1$) gives $q_j \le 1/x_j$, meaning $\sum_{s < x_j < 1} \omega_j \le 1/s - 1$ for all $s \in (0, 1)$. Integrating $(x_i - 1/2)_+ = \int_{1/2}^1 \ind_{\{x_i > s\}}\,ds$ gives
\[
\xi(1) \le \sigma + (\lambda N - 2q)\int_{1/2}^1 \left(\frac{1}{s} - 1\right)ds = f + \frac{q}{a} + (\lambda N - 2q)\left(\log 2 - \frac{1}{2}\right).
\]
Adding~\eqref{eq:last-lift-jump} ($\rho(1) - \xi(1) \le \lambda N/2 - f$) yields
\[
\rho(1) \le \lambda N\log 2 + q\left(1 + \frac{1}{a} - 2\log 2\right) = h N + q\left(1 + \frac{1}{a} - 2\log 2\right) < h N,
\]
since $a > 3$ and $\log 2 > 2/3$ (see~\eqref{eq:log-rational-bounds}) imply $1 + 1/a < 4/3 < 2\log 2$. This contradiction completes the proof of the slope bound~(1) at $m$ trials.

\subsection{Proof of the height bound under delayed threshold coverage}\label{subsec:delayed-height}

With~(1) established for $m$ trials and Case~1 ($d \le p(t)$) of~(2) settled by Proposition~\ref{prop:tangent-extension}, a minimal counterexample to Lemma~\ref{lem:one-sided-polyline}(2) can only occur when the final trial $(t, d)$ satisfies
\[
p(t) < d \le p(v), \qquad t < v.
\]
Let $R := \rho(t)$ denote the terminal slope after trial $(t, d)$. By Lemma~\ref{lem:prefix-H} we have $H(t) \ge h P(t)$, and by~(1) we already know $R \le h F(t^-)$. Normalize the endpoint buyer offer and endpoint value by setting
\[
p(v) = 0, \qquad v = 1, \qquad F(0) = 1, \qquad P(1) = 1,
\]
and delete any seller mass on $[1, \infty)$ so that $F|_{[0, 1)} \in \cP$. Write $M := V(0)$, $J := J(0, 1)$, and $G(s) := V(s) - M = \int_0^s F(u)\,du$. We must rule out $X(1) > Y_0(1) = \beta M + J + h + E_0(1)$.

\paragraph{Step 1: Platform reduction via zero residual weight.}
Let $\mu_B^*$ be the realizing buyer market~\eqref{eq:realizing-weights} for $X(1)$, and let $Q(s) := \mu_B^*([s, 1])$ for $s \in (0, 1]$. Since all thresholds satisfy $d_i \le d \le 0$, we again have $Q(1) = 1$ and $Q(s) \le 1/s$ on $(0, 1]$, so $\widetilde{F}(s) := Q(1 - s)$ belongs to $\cP$. Hold $\mu_B^*$, the trial list $(x_i, d_i)$, and the nonpositive seller costs $(-\infty, 0]$ fixed, while allowing the positive seller cumulative function $F|_{[0, 1)}$ to vary within $\cP$. For any $\widehat{F} \in \cP$ (extended below $0$ by the original nonpositive costs), no positive offer $p \in (0, 1)$ can beat offer $0$ for any buyer $x \le 1$, so $p(x_i) \le 0$, $W_B(x_i)$, $C(x_i, d_i)$, $M$, $J$, and $U(s_0)$ remain unchanged. Only positive trials $x_i \in (0, 1)$ feel $\widehat{F}$ through $\lambda\int_0^{x_i} \widehat{F}(s)\,ds$, so the realized objective $\Phi(\mu_B^*; \widehat{F})$ satisfies
\[
\Phi(\mu_B^*; \widehat{F}) = \text{const} + \lambda\int_0^1 \widehat{F}(s)\bigl(Q(s) - 1\bigr)\,ds
= \text{const}' + \cL_{\widehat{F}}(Q) - \lambda G_{\widehat{F}}(1).
\]
Meanwhile, by Lemma~\ref{lem:worst-buyer-tail}, $E_{0, \widehat{F}}(1) = T(\widehat{F}) - \lambda G_{\widehat{F}}(1) + 1$, whence
\begin{equation}\label{eq:Phi-minus-E0}
\Phi(\mu_B^*; \widehat{F}) - E_{0, \widehat{F}}(1) = \text{const}'' - \bigl[T(\widehat{F}) - \cL_{\widehat{F}}(Q)\bigr].
\end{equation}

We claim that there exists a platform height $K \in [1, N_1]$, where $N_1 := 1/(1 - \tau)$, such that
\begin{equation}\label{eq:platform-gap-min}
T(F_K) - \cL_{F_K}(Q) \le T(F) - \cL_F(Q).
\end{equation}
For each $c \in [0, \tau]$, set $K(c) := 1/(1 - c) \in [1, N_1]$, let $r_c \in [\tau, 1]$ be the start of the positive part of $\lambda G_{K(c)}(s) - s$ ($r_c := 1$ if nonpositive), and set $w_c(s) := Q(s) - Q_{r_c}(s)$, where $Q_r(s) = \min(1/r, 1/s)$. At $c = 0$, $K(0) = 1$ gives $r_0 = 1$ and $Q_1 \equiv 1 \le Q$, so $\int_0^1 w_0(s)\,ds \ge 0$. At $c = \tau$, $K(\tau) = N_1$ gives $L_{N_1}(\tau) = L_\infty(\tau) = 0$, so $r_\tau = \tau$ and $Q_\tau(s) = 1/s \ge Q(s)$ on $[\tau, 1]$, whence $\int_\tau^1 w_\tau(s)\,ds \le 0$. Because $c \mapsto r_c$ is continuous on $[0, \tau]$, the intermediate value theorem supplies $c \in [0, \tau]$ such that $\int_c^1 w_c(s)\,ds = 0$. Since $c \le \tau \le r_c$, $w_c(s) = Q(s) - 1/r_c$ is nonincreasing on $[0, r_c]$ and $w_c(s) = Q(s) - 1/s \le 0$ on $[r_c, 1]$. Having zero integral on $[c, 1]$ forces $w_c \ge 0$ on $[0, c]$ and ensures that $w_c$ changes sign at most once from nonnegative to nonpositive on $[c, 1]$. For $K = K(c)$, we have $F(s) \le 1/(1 - s) = F_K(s)$ on $[0, c]$ (where $w_c \ge 0$) and $F_K(s) \equiv K$ on $[c, 1)$, so Lemma~\ref{lem:zero-weight} gives $\int_c^1 F(s)w_c(s)\,ds \le 0 = \int_c^1 F_K(s)w_c(s)\,ds$. Summing over $[0, 1]$ yields
\[
\cL_F(Q) - T(F) \le \cL_F(Q) - \cL_F(Q_{r_c}) = \lambda\int_0^1 F(s)w_c(s)\,ds \le \lambda\int_0^1 F_K(s)w_c(s)\,ds = \cL_{F_K}(Q) - T(F_K),
\]
proving~\eqref{eq:platform-gap-min}.

By~\eqref{eq:Phi-minus-E0} and~\eqref{eq:platform-gap-min}, replacing $F|_{[0, 1)}$ by $F_K$ preserves the strict violation $\Phi(\mu_B^*; F_K) > \beta M + J + h + E_{0, F_K}(1)$. Rounding the positive seller mass of $F_K$ upward onto a sufficiently fine finite grid in $(0, c]$ yields a finite-support seller measure $\widehat{F}$ agreeing with $F$ on $(-\infty, 0]$ and satisfying $\widehat{F}(s) \le F_K(s) \le F_{N_1}(s)$ on $[0, 1)$, while preserving $\Phi(\mu_B^*; \widehat{F}) > \beta M + J + h + E_{0, \widehat{F}}(1)$ by uniform convergence of $G_{\widehat{F}} \to G_{F_K}$ (note $E_{0, \widehat{F}}(1)$ integrates only over $[\tau, 1]$). Because all $d_i \le 0$, positive seller costs add zero internal trade pairs (still at most $k$), and re-maximizing over buyer weights via~\eqref{eq:X-market-max} gives $\widehat{X}(1) \ge \Phi(\mu_B^*; \widehat{F}) > \beta M + J + h + E_{0, \widehat{F}}(1) \ge \beta M + J + h$. By minimality of $m$ across all $k$-pair finite markets, every trial in the list remains a strict lift under $\widehat{F}$. Relabeling $\widehat{F}$ back to $F$, we may assume henceforth that $F$ is finite-support with $F(s) \le F_{N_1}(s)$ on $[0, 1)$ and $X(1) > \beta M + J + h$.

\paragraph{Step 2: Opposing bounds from the accepted mass at $t$.}
Since $X(1) = X(t) + (1 - t)R > \beta M + J + h$, let us locate $t$ and $R$. By~(1), every trial $x_i \le 0$ has $\rho(x_i) \le h F(x_i^-) \le h F(0) = h$, so $X(0) = \int_{s_0}^0 \rho(x)\,dx \le h\int_{s_0}^0 F(x)\,dx = h M \le J$. Moreover, if $t \le 0$ then $R = \rho(t) \le h F(t^-) \le h$, giving $X(1) \le X(0) + R \le J + h$, a contradiction; while for $t > 0$, testing offer $t$ for buyer $1$ gives $(1 - t)F(t^-) \le P(1) = 1$, so by~(1) we have $(1 - t)R \le h(1 - t)F(t^-) \le h$. Consequently, $X(1) = X(t) + (1 - t)R > \beta M + J + h$ forces both $t > 0$, $R > h$, and
\[
A := X(t) - \beta M - J > 0.
\]

Set $Q_t := G(t)/t \ge 1$. Because $\tau < 1/2$, $N_1 = 1/(1 - \tau) < 2$, so on $[0, 1)$ we have $F(s) \le F_{N_1}(s) \le F_2(s) \le 1 + 2s$ (for $0 \le s \le 1/2$, $(1 - s)(1 + 2s) = 1 + s(1 - 2s) \ge 1$; for $s \ge 1/2$, $2 \le 1 + 2s$). Integrating from $0$ to $t$ gives $Q_t \le 1 + t$; by convexity of $G$ and~\eqref{eq:coarse-bounds} ($\tau < 2\beta < 2/5 < 32/75 < \lambda h$), we also have
\[
1 \le Q_t \le G(1) \le G_{N_1}(1) = 1 - \log(1 - \tau) = 1 + \frac{\tau}{\lambda} < 1 + h.
\]

Write $d = -w \le 0$, $P := P(t) \ge t F(0) = t$, and $\pi := F(p(t))$. Since $p(t) < -w$, all $\pi$ units of seller mass accepted by $p(t)$ lie strictly below $-w$, giving $C(t, -w) \ge V(-w) + (t + w)\pi$. Also $M - V(-w) = \int_{-w}^0 F(s)\,ds \le w$. Applying~\eqref{eq:quotient-H-form} at $(t, -w)$ together with $H(t) \ge h P$, $Q_t \ge 1$, and $t \le P$ yields
\begin{align*}
(t + w)(R + \pi) &\le V(t) - V(-w) - h P = t Q_t + \bigl(M - V(-w)\bigr) - h P \\
&\le t + w + t(Q_t - 1) - h P \le t + w - (1 + h - Q_t)P.
\end{align*}
Because $1 + h - Q_t > 0$ and $P = (t - p(t))\pi \ge (t + w)\pi$, dividing by $t + w > 0$ gives
\begin{equation}\label{eq:R-upper-pi}
R \le 1 - \pi - (1 + h - Q_t)\pi.
\end{equation}
In particular, $\pi < 1 - R < 1 - h < h$ (as $h > 8/15 > 1/2$), so $\min(F(s), h) = F(s)$ for $s \le p(t)$ and $\min(F(s), h) \ge \pi$ on $[p(t), 0]$, giving $J = \int_{-\infty}^0 \min(F(s), h)\,ds \ge V(p(t)) - p(t)\pi = V(p(t)) + P - t\pi$. Substituting this and $P \ge t$ into $H(t) = \beta(M + t Q_t) + P + V(p(t)) - X(t) \ge h P$ yields the opposing bound
\begin{equation}\label{eq:A-upper-pi}
0 < \frac{A}{t} \le \frac{\beta t Q_t + (1 - h)P + V(p(t)) - J}{t} \le \beta Q_t + \pi - \frac{h P}{t} \le \pi - (h - \beta Q_t).
\end{equation}
Inequality~\eqref{eq:A-upper-pi} forces $\pi > h - \beta Q_t$. Summing~\eqref{eq:R-upper-pi} and~\eqref{eq:A-upper-pi} cancels $\pi - \pi$, and substituting $\pi > h - \beta Q_t$ with positive coefficient $1 + h - Q_t > 0$ gives
\[
\frac{A}{t} + R < 1 - (2 + h - Q_t)(h - \beta Q_t) = h Q_t + 1 - h(2 + h) + \beta Q_t(2 + h - Q_t).
\]
By AM--GM, $Q_t(2 + h - Q_t) \le (1 + h/2)^2$, and~\eqref{eq:coarse-bounds} ($h > 8/15$, $\beta < 1/5$) gives
\[
h(2 + h) - \beta\left(1 + \frac{h}{2}\right)^2 > \frac{8}{15}\cdot\frac{38}{15} - \frac{1}{5}\left(\frac{19}{15}\right)^2 = \frac{1159}{1125} > 1.
\]
Hence $\frac{A}{t} + R < h Q_t$, i.e., $A < t(h Q_t - R)$, and therefore
\[
X(1) - \beta M - J = A + (1 - t)R < t h Q_t + (1 - 2t)R.
\]
We check both cases of $t \in (0, 1)$:
\begin{itemize}
\item If $0 < t \le 1/2$, then $1 - 2t \ge 0$, so using $Q_t \le 1 + t$ and $R \le h/(1 - t)$ gives
\[
t h Q_t + (1 - 2t)R \le h\left[t(1 + t) + \frac{1 - 2t}{1 - t}\right] = h\left(1 - \frac{t^3}{1 - t}\right) < h.
\]
\item If $1/2 < t < 1$, then $1 - 2t < 0$, so using $Q_t < 1 + h$ and $R > h$ gives
\[
t h Q_t + (1 - 2t)R < h\bigl[t(1 + h) + (1 - 2t)\bigr] = h\bigl[1 - t(1 - h)\bigr] < h.
\]
\end{itemize}
In either case $X(1) < \beta M + J + h$, contradicting $X(1) > \beta M + J + h$. This completes the inner induction for Lemma~\ref{lem:one-sided-polyline}, and hence completes the proof of Theorem~\ref{thm:finite-strengthened}.

\section{General Distributions, Strictness, and the Main Theorem}\label{sec:general}

\subsection{Polyline bounds for arbitrary seller distributions}

In this section we return to the general bilateral-trade setting of Section~\ref{sec:model}: $S \ge 0$ and $B \ge 0$ are independent probability distributions on $[0, \infty)$ with $0 < \FB < \infty$, and we consider zero-initialized deficit polylines starting from $X(0) = 0$ and $\rho(0) = 0$ along finite trials $(x_i, d_i)_{i=1}^m$ with $0 \le d_i < x_i$.

\begin{proposition}[Zero-initialized polylines on general seller priors]\label{prop:general-polyline}
Let $F$ be the cumulative distribution function of any nonnegative random variable $S \ge 0$. For every finite trial list $(x_i, d_i)_{i=1}^m$ with $0 \le d_i < x_i$ ($x_1 < \dots < x_m$, $d_1 \le \dots \le d_m$), the deficit polyline starting from $X(0) = 0$ and $\rho(0) = 0$ satisfies, at every $v \ge 0$,
\begin{equation}\label{eq:general-polyline}
H(v) := \beta V(v) + W_B(v) - X(v) \ge h P(v), \qquad \rho(v) \le h F(v) \le h.
\end{equation}
\end{proposition}

\begin{proof}
Suppose first that $S \ge 0$ has finite support, with minimum $s_0 \ge 0$ and atom mass $m_0 = F(s_0) > 0$. Any trial with $x_i \le s_0$ has $V(x_i) = W_B(x_i) = C(x_i, d_i) = 0$ and cannot lift a zero-initialized polyline, so we delete all trials with $x_i \le s_0$. On the remaining trials $x_i > s_0$, replacing $d_i$ by $\tilde{d}_i := \max(d_i, s_0) \in [s_0, x_i)$ leaves $C(x_i, \tilde{d}_i) = C(x_i, d_i)$ unchanged while decreasing or preserving $x_i - d_i$, and raising the initial condition at $s_0$ from $\rho(s_0) = 0$ to $\widetilde{\rho}(s_0) = h m_0$ only increases or preserves $X$ and $\rho$ at every step of~\eqref{eq:slope-update}. Applying Theorem~\ref{thm:finite-strengthened} (via Proposition~\ref{prop:polyline-duality}(1)) and Lemma~\ref{lem:one-sided-polyline}(1) to $\widetilde{X}$ (taking $k$ equal to the total number of support pairs of the finite seller distribution times $m$) gives $\beta V(v) + W_B(v) - X(v) \ge \beta V(v) + W_B(v) - \widetilde{X}(v) \ge h P(v)$ for all $v > s_0$ (and trivially $0 \ge 0$ for $v \le s_0$), as well as $\rho(v) \le \widetilde{\rho}(v) \le h F(v) \le h$.

Now let $S \ge 0$ be an arbitrary seller random variable. Fix a trial list $(x_i, d_i)_{i=1}^m$ and an evaluation point $v \ge 0$, and pick $K > \max(\{v\} \cup \{x_m\}) + 1$. For each $n \ge 1$, let $\mathcal{G}_n \subset [0, K]$ be a finite grid of mesh at most $2^{-n}$ such that $\mathcal{G}_1 \subset \mathcal{G}_2 \subset \cdots$ and $\mathcal{G}_1$ contains $\{0, v\}$, all $x_i, d_i$, and the adverse buyer offers $\{p(v), p(x_1), \dots, p(x_m)\}$. Define the finite-support seller cost $S_n$ by rounding $S$ upward onto $\mathcal{G}_n$ when $S \le K$ (i.e., $S_n := \min\{g \in \mathcal{G}_n : g \ge S\}$) and setting $S_n := K + 1$ when $S > K$. Its CDF $F_n$ satisfies $F_n(p) \le F(p)$ for all $p \le K$ and $F_n(g) = F(g)$ for every $g \in \mathcal{G}_n$. Because each selected adverse offer $p(y)$ ($y \in \{v, x_1, \dots, x_m\}$) lies in $\mathcal{G}_n$, $(y - p(y))F_n(p(y)) = P(y)$ whereas $(y - p)F_n(p) \le (y - p)F(p)$ for all $p \le y$ (strictly for $p < p(y)$ when $P(y) > 0$), so $p_n(y) = p(y)$ and $P_n(y) = P(y)$ are preserved for every $n$. Moreover, $(y - S_n)_+ \to (y - S)_+$ uniformly on $\{S \le K\}$ for $y \le K$, while $\ind_{\{S_n < d_i\}} \uparrow \ind_{\{S < d_i\}}$ pointwise everywhere (since $d_i \in \mathcal{G}_n$ ensures $S_n \ge d_i$ whenever $S \ge d_i$, and any $S < d_i$ falls below the grid predecessor of $d_i$ for large $n$). By bounded convergence, $V_n(y) \to V(y)$, $W_{B,n}(y) \to W_B(y)$, and $C_n(x_i, d_i) \to C(x_i, d_i)$. Continuity of the finite recursion~\eqref{eq:slope-update} then passes~\eqref{eq:general-polyline} from $S_n$ to $S$ (using $F_n(v) = F(v)$ as $v \in \mathcal{G}_n$).
\end{proof}

\subsection{Transfer to general buyer distributions and strictness}

\begin{theorem}[Sharpened universal lower bound]\label{thm:main-lower}
Let $S \ge 0$ and $B \ge 0$ be independent, almost surely finite random variables with $\FB = \E[(B - S)_+] < \infty$. Under the adverse optimal offers $(a, p)$,
\begin{equation}\label{eq:sharpened-expectation}
\E\Bigl[W_B(B) + \min\bigl\{W_S(B),\, V(B) - h_* P(B)\bigr\}\Bigr] \ge \lambda_* \FB.
\end{equation}
Moreover, whenever $0 < \FB < \infty$, every measurable deterministic or randomized profit-maximizing offer rule satisfies the strict inequality
\[
\frac{\RO}{\FB} > \rho_* = \frac{\lambda_*}{2}.
\]
\end{theorem}

\begin{proof}
Let $d(v) := \int_0^\infty \ind_{\{a(s) \le v\}}\,ds$ for $v \ge 0$ ($d(0) = 0$). Because $d$ is nondecreasing, its set of discontinuities on $[0, \infty)$ is at most countable. Choose an increasing sequence of finite subsets $D_1 \subset D_2 \subset \cdots \subset [0, \infty)$ such that $0 \in D_1$ and $D_\infty := \bigcup_{n=1}^\infty D_n$ is countable, dense in $[0, \infty)$, and contains all discontinuity points of $d$.

For each $n \ge 1$, form the zero-initialized deficit polyline $(X_n, \rho_n)$ on $F$ by testing $(x, d(x))$ in increasing order over all $x \in D_n$ having $d(x) < x$. Write $\Delta_{n,j} > 0$ for the slope jumps at the strict lift points $x_{n,j} \in D_n$, so that the right-tangent line of $X_n$ at any $y \ge 0$, evaluated at $c \in \R$, is
\[
\ell_{n, y}(c) := X_n(y) + (c - y)\rho_n(y) = \sum_{x_{n,j} \le y} \Delta_{n,j}(c - x_{n,j}).
\]
By Lemma~\ref{lem:seller-tail}(1), taking expectations over $B$ yields
\[
\E\bigl[\ell_{n, B}(d(B))\bigr] = \sum_j \Delta_{n,j}\,\E\bigl[(d(B) - x_{n,j})\ind_{\{B \ge x_{n,j}\}}\bigr] = \sum_j \Delta_{n,j} A(x_{n,j}) \ge 0.
\]

Now fix any $v \ge 0$, and let $x := \max\{y \in D_n : y \le v\} \in [0, v]$. At $x \in D_n$, we always have $\ell_{n, x}(d(x)) \le X_n(x) \le W_B(x) + \beta V(x) - h P(x) = W_B(x) + \bigl(V(x) - h P(x)\bigr) - \lambda V(x)$ by Proposition~\ref{prop:general-polyline}. If $d(x) < x$, then $(x, d(x))$ was tested in~\eqref{eq:slope-update}, so $\ell_{n, x}(d(x)) \le -L(x, d(x)) = W_B(x) + C(x, d(x)) - \lambda V(x)$; if instead $d(x) = x$, then $C(x, d(x)) = \int_{s < x} (x - s)_+\,dF(s) = V(x) \ge V(x) - h P(x)$, so in \emph{both} cases
\[
\ell_{n, x}(d(x)) \le W_B(x) + \min\bigl\{C(x, d(x)),\, V(x) - h P(x)\bigr\} - \lambda V(x).
\]
Because $D_n$ contains no points in $(x, v]$, $X_n$ is linear on $[x, v]$ with constant slope $\rho_n(v) = \rho_n(x) \in [0, h]$, which gives the exact identity $\ell_{n, v}(d(v)) = \ell_{n, x}(d(x)) + \rho_n(x)\bigl[d(v) - d(x)\bigr]$. Using $W_B(x) \le W_B(v)$, $C(x, d(x)) \le C(v, d(v)) \le W_S(v)$ (as every seller $s < d(v)$ has $a(s) \le v$), and $\rho_n(x) \le h$, we obtain
\[
\ell_{n, v}(d(v)) \le R_n(v) := W_B(v) + \min\bigl\{W_S(v),\, V(x) - h P(x)\bigr\} - \lambda V(x) + h\bigl[d(v) - d(x)\bigr].
\]
As $n \to \infty$, either $v \in D_\infty$ (so $x = v$ and $d(x) = d(v)$ for all large $n$) or $v \notin D_\infty$ (so $x \uparrow v$ and $v$ is a continuity point of $d$, whence $d(x) \to d(v)$). By continuity of $V$ and $P$, $R_n(v)$ converges pointwise for every $v \ge 0$ to $W_B(v) + \min\{W_S(v), V(v) - h P(v)\} - \lambda V(v)$. Moreover, since $0 \le W_B(v), W_S(v), V(x), P(x), d(v) - d(x) \le v$, we have $|R_n(v)| \le 4v$, and $\E[B] < \infty$ by Lemma~\ref{lem:adverse-offers}(1). Dominated convergence therefore gives
\[
0 \le \limsup_{n \to \infty} \E\bigl[\ell_{n, B}(d(B))\bigr] \le \lim_{n \to \infty} \E\bigl[R_n(B)\bigr] = \E\Bigl[W_B(B) + \min\bigl\{W_S(B),\, V(B) - h P(B)\bigr\} - \lambda V(B)\Bigr],
\]
establishing~\eqref{eq:sharpened-expectation}.

Finally, assume $0 < \FB < \infty$ and let $v_{\sup} := \esssup B \in (0, \infty]$. Since $\FB > 0$, there exists $p_0 \in [0, v_{\sup})$ such that $F(p_0) > 0$, whence $P(v) \ge F(p_0)(v - p_0) > 0$ for all $v > p_0$.
\begin{itemize}
\item If $v_{\sup} < \infty$ and $\Prob(B = v_{\sup}) > 0$, then every seller $s < v_{\sup}$ obtains positive profit $(v_{\sup} - s)\Prob(B = v_{\sup}) > 0$ at price $v_{\sup}$ and zero profit above $v_{\sup}$, so $a(s) \le v_{\sup}$. Hence $W_S(v_{\sup}) = V(v_{\sup}) > V(v_{\sup}) - h P(v_{\sup})$ on the positive-probability event $\{B = v_{\sup}\}$.
\item If $\Prob(B = v_{\sup}) = 0$ (including $v_{\sup} = \infty$), then for every seller $s < v_{\sup}$, choosing $p_1 \in (s, v_{\sup})$ gives $Q(p_1) > 0$ and $U(s) > 0$, while any $p \ge v_{\sup}$ has $Q(p) = 0$; hence $a(s) < v_{\sup}$ strictly for every $s < v_{\sup}$. Consequently, $\ind_{\{S < v,\ a(S) > v\}} \to 0$ almost surely as $v \uparrow v_{\sup}$, and for $p_0 < v < v_{\sup}$,
\[
\frac{V(v) - W_S(v)}{v - p_0} = \frac{\E_S\bigl[(v - S)\ind_{\{S < v,\ a(S) > v\}}\bigr]}{v - p_0} \le \frac{v}{v - p_0}\,\Prob\bigl(S < v,\ a(S) > v\bigr) \longrightarrow 0 \quad (v \uparrow v_{\sup}).
\]
Since $h P(v)/(v - p_0) \ge h F(p_0) > 0$, we have $V(v) - h P(v) < W_S(v)$ for all $v < v_{\sup}$ sufficiently close to $v_{\sup}$, an event of strictly positive probability under $B$.
\end{itemize}
In both cases, $\min\{W_S(B), V(B) - h P(B)\} < W_S(B)$ with positive probability, so~\eqref{eq:sharpened-expectation} implies $\BO + \SO > \lambda_*\FB$, i.e., $\RO/\FB > \rho_*$. Lemma~\ref{lem:adverse-offers}(4) extends this strict inequality to all measurable deterministic or randomized profit-maximizing offer rules.
\end{proof}

Combining Theorem~\ref{thm:main-lower} with the finite-support hard-instance family proved in Appendix~\ref{app:necessity} (Theorem~\ref{thm:main-upper}) establishes our main result in full.

\section*{AI Disclosure}

Generative AI tools, including OpenAI Codex/GPT and Google Antigravity/Gemini, played a substantive role in the mathematical research and exposition of this work. Codex and GPT were used extensively to explore dual relaxations, discover the fixed-offer equivalence and minimal two-way-trade-pair induction, and iteratively simplify an initially computer-assisted box-covering proof into the purely analytic derivation presented here. Gemini independently audited the analytic proof steps, identified and repaired an algebraic step in the delayed-threshold height estimate, reorganized the exposition and notation into standard mathematical form, and drafted the manuscript.

\appendix

\section{Tangent Extension Across Buyer-Offer Switches}\label{app:tangent-extension}

In this appendix we prove Proposition~\ref{prop:tangent-extension}: for any seller measure $\mu_S$ and any $t < v$ with $P(t) > 0$,
\begin{equation}\label{eq:app-target}
Y_{p(t)}(t) + (v - t)Y'_{p(t)}(t) \le Y_{p(v)}(v).
\end{equation}
When $p(t) = p(v)$,~\eqref{eq:app-target} holds by convexity of $Y_{p(t)}$. Assume henceforth that $p := p(t) < q := p(v)$. Even when $q$ is uniquely optimal throughout $(t, v]$, the new slope $Y'_q$ can be strictly smaller than the old slope $Y'_p(t)$ across the entire interval $(t, v]$ (see Subsection~\ref{subsec:slope-counterexample}); thus~\eqref{eq:app-target} genuinely relies on the height gap between $Y_q$ and $Y_p$ at the switch.

\begin{remark}[Necessity of~\eqref{eq:app-target} for the polyline invariant]
Inequality~\eqref{eq:app-target} is in fact a \emph{necessary} condition for Lemma~\ref{lem:one-sided-polyline}(2) to hold on all finite-support markets. Indeed, normalize $p(t) = 0$, $t = 1$, $F(0) = 1$. If there are no negative seller costs and $\mu_S$ has finite support, consider all zero-threshold polylines on $(0, 1]$ evaluated at $v > 1$. Since $p(v) \ge 0$ covers $d_i \equiv 0$, Lemma~\ref{lem:one-sided-polyline}(2) requires $X(v) \le Y_{p(v)}(v)$ for every such polyline, and taking the supremum via~\eqref{eq:sup-zero-threshold} yields precisely $Y_0(1) + (v - 1)Y'_0(1) \le Y_{p(v)}(v)$. Adding negative seller costs back increases $\beta V(0)$ identically on both sides and increases $J(q, F(q))$ by at least as much as $J(0, 1)$ because $F(q) \ge F(0) = 1$.
\end{remark}

\paragraph{Logarithmic tangent remainder.}
For $c > 0$ and $a \ge 0$, define the relative-entropy remainder $\cD(a, c) := a\log(a/c) - a + c$ (with $\cD(0, c) := c$). Integrating $(a\log a)'' = 1/a$ twice gives
\begin{equation}\label{eq:E1}
\cD(a, c) = (a - c)^2 \int_0^1 \frac{1 - s}{(1 - s)c + s a}\,ds,
\end{equation}
so $\cD(a, c)/(a - c)^2$ is strictly decreasing in $a$. Applying Jensen's inequality and the endpoint chord to the convex function $x \mapsto 1/x$ under the probability weight $2(1 - s)\,ds$ on $[0, 1]$ (whose barycenter is $\int_0^1 2s(1 - s)\,ds = 1/3$) yields the two-sided rational enclosure
\begin{equation}\label{eq:E2}
\frac{w^2}{2(c + w/3)} \le \cD(c + w, c) \le \frac{w^2}{6}\left(\frac{2}{c} + \frac{1}{c + w}\right) \qquad (c > 0,\ c + w > 0).
\end{equation}

\subsection{Moving the origin at fixed profit}\label{subsec:move-origin}

Fix $P := P(v) > 0$. For any $a \le q = p(v)$, define the virtual mass $\pi_a := P/(v - a)$ (noting $F(a) \le \pi_a$ by optimality of $q$ at $v$, with equality at $a = q$), and define $L_a, E_a, J(a, \pi_a), Y_a$ by~\eqref{eq:Yp-def} using $\pi_a$ in place of $F(a)$.

\begin{lemma}\label{lem:move-origin}
For every $a \le q = p(v)$, we have $Y_a(v) \le Y_q(v)$.
\end{lemma}

\begin{proof}
As $a$ increases to $q$, $\pi_a = P/(v - a)$ increases, so $\min(F(s), h\pi_a) \le \min(F(s), h\pi_q)$ on $(-\infty, a]$ while $\min(F(s), h\pi_q) = h\min(F(s), \pi_q) = h F(s)$ on $(a, q]$ (since $F(s) \le \pi_s \le \pi_q$ and $h < 1$). Thus $J(q, \pi_q) - J(a, \pi_a) \ge h\bigl[V(q) - V(a)\bigr]$, and since $h(v - a)\pi_a = h P = h(v - q)\pi_q$, it suffices to prove
\[
E_a(v) - E_q(v) \le (h + \beta)\bigl[V(q) - V(a)\bigr].
\]

Apply Lemma~\ref{lem:tangent-max} shifted to origin $a$ with $t = v$ and $A = [L_a]_+$, and let $\nu$ be the maximizing measure on $(a, v)$ attaining $E_a(v) = \int [L_a]_+\,d\nu = \int L_a\,d\nu$ (note $t = v$ has no endpoint atom). Its restriction $\nu|_{(q, v)}$ satisfies $\nu([s, v)) \le (v - s)/(s - a) \le (v - s)/(s - q)$ for $s > q$ and is therefore feasible for $E_q(v)$. Extending $L_q(s) := 0$ for $s \le q$, we have $[L_q(s)]_+ \ge L_q(s)$ everywhere, so
\[
E_a(v) - E_q(v) \le \int_{(a, v)} \bigl(L_a(s) - L_q(s)\bigr)\,d\nu(s).
\]
For $s \in \supp\nu$, write $x := (s - a)/(v - a) \in (0, 1)$ and $e := \min(s, q) \in [a, q]$. Because $(v - u)F(u) \le P$ for $u < v$, we have $V(s) - V(a) \le P\int_0^x \frac{du}{1 - u} = -P\log(1 - x)$, so $L_a(s)/P \le L_\infty(x)$; since $L_a(s) \ge 0$ on $\supp\nu$, this forces $x \ge \tau > \beta$. Moreover, $V(e) - V(a) \le (e - a)F(e) \le (e - a)\pi_e$. When $s \le q$, $e = s$ and $(1 - x)(s - a)\pi_s = (v - s)\frac{s - a}{v - a}\frac{P}{v - s} = x P = (s - a)\pi_a$; when $s > q$, $e = q$ and $(s - a)\pi_a - (s - q)\pi_q = P\bigl(\frac{s - a}{v - a} - \frac{s - q}{v - q}\bigr) = (1 - x)(q - a)\pi_q$. In both cases,
\[
L_a(s) - L_q(s) = \lambda\bigl[V(e) - V(a)\bigr] - (1 - x)(e - a)\pi_e \le \bigl[\lambda - (1 - x)\bigr]\bigl(V(e) - V(a)\bigr) \le (x - \beta)\bigl[V(q) - V(a)\bigr].
\]
In the $x$-coordinate, $\nu$ has density $1/x^2$ on a subset of $[\tau, 1)$, so
\[
E_a(v) - E_q(v) \le \bigl[V(q) - V(a)\bigr]\int_\tau^1 \frac{x - \beta}{x^2}\,dx = \left(\log\frac{1}{\tau} - \frac{\beta}{\tau} + \beta\right)\bigl[V(q) - V(a)\bigr].
\]
By~\eqref{eq:coarse-bounds} ($\tau < 2\beta \implies \beta/\tau > 1/2$) and Lemma~\ref{lem:fine-constants} ($\log(1/\tau) < 613/600$ and $h > 8/15 \implies \log(1/\tau) - h < 293/600 < 1/2 < \beta/\tau$), the parenthesis is strictly less than $h + \beta$, proving the lemma.
\end{proof}

\paragraph{Reduction to the profit-cap intersection.}
Normalize $p(t) = 0$, $t = 1$, and $F(0) = 1$, so $P(1) = 1$ and $P = P(v) \ge v F(0) = v > 1$. The two profit caps $1/(1 - s)$ (from $t = 1$) and $P/(v - s)$ (from $v$) intersect at
\[
b := \frac{P - v}{P - 1} \in [0, 1), \qquad m := \frac{1}{1 - b} = \frac{P}{v - b} = \pi_b.
\]
Notice $b \le q$: this is trivial if $q \ge 1$, while if $q < 1$ then $P/(v - q) = F(q) \le 1/(1 - q)$ rearranges to $b \le q$. By Lemma~\ref{lem:move-origin}, $Y_b(v) \le Y_q(v)$. If $b = 0$ (i.e., $P = v$), then $m = 1$ and $Y_0(1) + (v - 1)Y'_0(1) \le Y_0(v) = Y_b(v) \le Y_q(v)$ holds directly by convexity of $Y_0$. Thus we assume $0 < b < 1$ and need only prove $Y_0(1) + (v - 1)Y'_0(1) \le Y_b(v)$.

\subsection{Equal-tail-integral cancellation beyond a cutoff}\label{subsec:equal-tails}

Write $u := 1 - b$, $\delta := m - 1 = b m > 0$, $w := (v - b)m = P$, and $M := V(b) - V(0)$ (note that costs above $1$ do not enter $Y_0(1)$ or $Y'_0(1)$, while on $[0, 1]$ buyer optimality at $1$ and $v$ imposes the combined cap)
\begin{equation}\label{eq:combined-cap}
F(s) \le \bar{F}(s) :=
\begin{cases}
1/(1 - s), & 0 \le s \le b, \\
w/(v - s), & b < s \le 1.
\end{cases}
\end{equation}
Let $T := E_0(1) + (v - 1)E'_0(1)$. Since $J(b, m) - J(0, 1) \ge \int_0^b \min(F(s), h m)\,ds \ge b\min(1, h m)$ (as $F(s) \ge 1$ for $s \ge 0$) and $h(v - b)m - h v = h(w - v) = h\delta(v - 1)$, proving $Y_0(1) + (v - 1)Y'_0(1) \le Y_b(v)$ reduces to proving
\begin{equation}\label{eq:A3}
T - E_b(v) \le h\delta(v - 1) + \beta M + b\min(1, h m).
\end{equation}

If $L_0 \le 0$ on $[0, 1]$, then $T = 0 \le E_b(v)$ and~\eqref{eq:A3} is trivial. Otherwise let $r_F \in [\tau, 1)$ be the unique zero of $L_0$ on $(0, 1)$. By Lemma~\ref{lem:tangent-max} (with $t = 1 < v$), the measure realizing $T$ has density $v/s^2$ on $(r_F, 1)$ and an atom of mass $v - 1$ at $1$; its closed upper tail on $(0, 1]$ is $q_F(s) := v/\max(s, r_F) - 1$, giving
\begin{equation}\label{eq:A2}
T = \int_0^1 q_F(s) L'_0(s)\,ds = \int_{r_F}^1 \left(\frac{v}{s} - 1\right)\bigl(\lambda F(s) - 1\bigr)\,ds.
\end{equation}

Let us first dispose of large $b$ via a platform bound on $T$. Replacing $F$ by $\bar{F}$ only increases $[L_0]_+$ and hence increases $T$ to $\bar{T}(v)$. Using $w = 1 + (v - 1)m$, for all $s \in (0, 1)$ we have the exact identity
\[
\left(\frac{v}{s} - 1\right)\bigl(\lambda\bar{F}(s) - 1\bigr) = 1 - \frac{\beta}{s} + (v - 1)\,\frac{\lambda F_m(s) - 1}{s},
\]
where $F_m(s) = \min\{m, 1/(1 - s)\} \in \cP$ is the height-$m$ platform. Since $1 - \beta/s > 0$ on $[\tau, 1]$ and $r_{\bar{F}} \ge \tau$, applying~\eqref{eq:positive-part-slope} to $F_m$ ($m_{F_m} - 1 = m - 1 = \delta$) gives
\begin{equation}\label{eq:A4}
T \le \bar{T}(v) \le \int_\tau^1 \left(1 - \frac{\beta}{s}\right)ds + h\delta(v - 1) = (1 - \tau + \beta\log\tau) + h\delta(v - 1) = 1 - h + h\delta(v - 1).
\end{equation}
If $h m \ge 1$, then $b = 1 - 1/m \ge 1 - h$, so $T - E_b(v) \le T \le b + h\delta(v - 1)$ and~\eqref{eq:A3} holds. Thus we assume henceforth that $h m < 1$, i.e., $0 < b < 1 - h < 1/2$, for which the right-hand side of~\eqref{eq:A3} simplifies to $h\delta v + \beta M$.

\paragraph{Redistributing the atom at $1$ to match tail integrals.}
Fix any cutoff $c \in [\max(b, r_F), 1]$. On $[c, 1]$, the old tail is $q_F(s) = v/s - 1$, and $q_F(s) := 0$ for $s > 1$. On $(b, v]$, define the new continuous nonincreasing tail
\[
q_c(s) := \min\left(\frac{1}{c} - 1,\ \frac{v}{s} - 1\right) \qquad (b < s \le v),
\]
which stays flat at $1/c - 1$ up to $s = v c$ and then decays as $v/s - 1$ down to $0$ at $s = v$. Because $b \ge 0$, we have $q_c(s) \le v/s - 1 \le (v - s)/(s - b)$ for all $s \in (b, v]$, so the measure $-dq_c$ is feasible in the shifted variational formula (Lemma~\ref{lem:tangent-max}) for $E_b(v)$. Moreover, a direct integration gives
\[
\int_c^v q_c(s)\,ds = (v c - c)\left(\frac{1}{c} - 1\right) + \int_{vc}^v \left(\frac{v}{s} - 1\right)ds = v\log\frac{1}{c} - 1 + c = \int_c^1 q_F(s)\,ds.
\]
Thus $w_c(s) := q_F(s) - q_c(s)$ satisfies $w_c \ge 0$ on $[c, 1]$, $w_c \le 0$ on $(1, v]$, and $\int_c^v w_c(s)\,ds = 0$. Since $L'_b(s) = \lambda F(s) - m$ is nondecreasing, Lemma~\ref{lem:zero-weight} gives $\int_c^v q_c(s)L'_b(s)\,ds \ge \int_c^1 (v/s - 1)L'_b(s)\,ds$, and splitting $\int_b^v q_c L'_b$ at $c$ (using $L_b(b) = 0$) yields
\begin{equation}\label{eq:A5}
E_b(v) \ge \int_b^v q_c(s)L'_b(s)\,ds \ge \left(\frac{1}{c} - 1\right)L_b(c) + \int_c^1 \left(\frac{v}{s} - 1\right)L'_b(s)\,ds =: I_c(F).
\end{equation}
Because $L'_0(s) - L'_b(s) = m - 1 = \delta$ is independent of $F$, subtracting $I_c(F)$ from~\eqref{eq:A2} completely eliminates $F(s)$ on $(c, 1]$.

Specifically, if $r_F \ge b$, we may take $c = r_F$. Using $L_0(r_F) = 0$ and $L_0(s) - L_b(s) = \lambda M + \delta s - m b = \delta(s - D)$ for $s \ge b$, where $D := 1 - \lambda M/\delta \ge \beta$ (since $F \le m$ on $[0, b]$ implies $M \le b m = \delta$), we obtain
\[
T - I_{r_F}(F) = \delta\left[v\log\frac{1}{r_F} - D\left(\frac{1}{r_F} - 1\right)\right].
\]
If $r_F \ge e^{-h}$, then $\log(1/r_F) \le h$ and $D \ge \beta > 0$ already give $T - E_b(v) \le h\delta v$ (note $e^{-h} > 1/2 > b$ since $h < 7/12 < \log 2$). Thus we assume $r_F < e^{-h} < 7/12 < \lambda$ (since $\log(7/6) > 2/13 > (8/41)(25/36) > \beta\log 2 = \log 2 - h$ by Appendix~\ref{app:constants}). Write $\bar{M} := \int_0^b \bar{F} = \log m$, $\bar{D} := 1 - \lambda\bar{M}/\delta$, and let $r \in [\tau, r_F]$ be the positive-part root of $\bar{F}$. We split into $b \le \beta$ and $b \ge \beta$.

\subsection{Comparison from the old root when $b \le \beta$}\label{subsec:small-b}

Suppose $0 < b \le \beta$. Then $b \le \beta < \tau \le r \le r_F < \lambda$, so $c = r_F$ applies. In $T - I_{r_F}(F) - \beta M$, the coefficient of $M$ is $\lambda(1/r_F - 1) - \beta = \lambda/r_F - 1 > 0$, so replacing $M$ by $\bar{M} \ge M$ only increases the expression. Furthermore, $\bar{M} = -\log(1 - b) \ge b$ gives $\bar{D} \le 1 - \lambda b / (b m) = \beta + \lambda b \le 1 - \lambda^2 < \tau$ (by Lemma~\ref{lem:coarse-constants}, $\lambda > \sqrt{1 - \tau}$). Consequently, $s \mapsto v\log(1/s) - \bar{D}(1/s - 1)$ has derivative $(-v + \bar{D}/s)/s < (-1 + \tau/\tau)/s = 0$ on $[\tau, 1]$ and is decreasing, allowing us to replace $r_F$ by $r \le r_F$.

Write $B := (\log m)/\delta$ and $\ell := \log(1/r) > h$. We need $v(\ell - h) \le \beta B + \bar{D}(1/r - 1)$. By~\eqref{eq:E1}, $1 - B = \cD(1 - b, 1)/b \ge b/2$, so $\bar{D} = \beta + \lambda(1 - B) \ge \beta + \lambda b/2$. Multiplying by $r/\beta$ and using $\beta B(r/\beta) + (\beta + \lambda b/2)(1 - r)/\beta = 1 - r(1 - B) + \frac{\lambda(1 - r)b}{2\beta} \ge 1 + \frac{(\lambda - r)b}{2\beta}$, it suffices to prove
\begin{equation}\label{eq:A6}
v f(x) \le W(b) := 1 + \frac{(\lambda - r)b}{2\beta}, \qquad x := \frac{r}{\beta}, \quad f(x) := x\left(\log\frac{1}{\beta x} - h\right).
\end{equation}

Hold $r \in [\tau, e^{-h})$ fixed; then $U(b) := W(b)/f(x)$ is affine in $b$ and $y := x - 1 > 0$. We first verify three properties of $f$ and $U$:
\begin{equation}\label{eq:A7}
U(0) \ge \frac{r}{\tau}, \qquad U'(b) \ge 1, \qquad U(\beta) \ge y^2 + \frac{27}{100}.
\end{equation}
By Appendix~\ref{app:constants} ($\tau > 9/25$, $\beta < 8/41$, $\beta > 23/119$, $\log 2 < 25/36$, and $\beta/\tau > 22/41$), we have $x \ge \tau/\beta > 41/22 > 11/6$. Using $\log\bigl(1/(2\beta x)\bigr) \le \frac{1}{2\beta x} - 1$ (tangent at $1$) and $h = (1 - \beta)\log 2$,
\[
0 < f(x) \le \frac{1}{2\beta} - (1 - \beta\log 2)x \le \frac{6}{7}(3 - x),
\]
because the middle expression decreases with $\beta$, and at $\beta = 23/119$, $\log 2 = 25/36$ the difference $\frac{6}{7}(3 - x) - \bigl[\frac{119}{46} - (1 - \frac{23}{119}\frac{25}{36})x\bigr] = \frac{37 x}{4284} - \frac{5}{322} > 0$ for all $x \ge 11/6$. In particular, $x < 3$. Since $3 - x$ decreases on $[11/6, 3)$ with $\frac{6}{7}(3 - 11/6) = 1$, we get $f(x) \le 1 \le \tau/(\beta x)$, giving $U(0) = 1/f(x) \ge x(\beta/\tau) = r/\tau$. Moreover, $2 f(x) \le \frac{12}{7}(3 - x) < \frac{33}{8} - x < \frac{\lambda}{\beta} - x$ (as $\lambda/\beta > 33/8$), giving $U' = (\lambda/\beta - x)/(2 f(x)) > 1$. Finally, $\beta < 8/41$ gives $W(\beta) = 1 + \frac{1 - \beta(2 + y)}{2} \ge \frac{91 + 8(2 - y)}{82}$. Since $\frac{7}{6}W(\beta) \ge \frac{637}{492} + \frac{14}{123}(2 - y)$ and $\frac{27}{100} - \frac{14}{123} < \frac{5}{32}$, verifying $\frac{6}{7}(2 - y)(y^2 + 27/100) \le W(\beta)$ reduces to checking $(2 - y)(y^2 + 5/32) \le \frac{637}{492}$. Expanding around $s := y - 4/3$ (with $y = x - 1 > 5/6$) gives
\[
(2 - y)\left(y^2 + \frac{5}{32}\right) = \frac{32}{27} + \frac{5}{48} - \frac{5}{32}s - \left(y + \frac{2}{3}\right)s^2 \le \frac{32}{27} + \frac{5}{48} + \frac{(5/32)^2}{4(3/2)} = \frac{32}{27} + \frac{5}{48} + \frac{25}{6144} < \frac{637}{492},
\]
establishing~\eqref{eq:A7}.

Now substitute the root equation $r = \lambda\int_0^r \bar{F}(s)\,ds = \lambda\bigl[\log m + \frac{v - b}{1 - b}\log\frac{v - b}{v - r}\bigr]$: multiplying by $1 - b$ and subtracting $\lambda(r - b)$ yields the identity
\[
G_*(b) := (\beta - b)r + \lambda\cD(1 - b, 1) = \lambda\cD(v - b, v - r).
\]
By~\eqref{eq:E1}, $v \mapsto \cD(v - b, v - r)$ is strictly decreasing on $(r, \infty)$. Since $U(b) \ge U(0) + b \ge r/\tau > r$, proving $v \le U(b)$ is equivalent to proving $G_*(b) \ge \lambda\cD(U(b) - b, U(b) - r)$ for $b \in [0, \beta]$, or upon dividing by $r - b > 0$ and using~\eqref{eq:E1},
\[
\frac{G_*(r)}{r - b} - \int_0^1 G_*'\bigl(b + s(r - b)\bigr)\,ds \ \ge\ \lambda\int_0^1 \frac{(1 - s)(r - b)}{U(b) - r + s(r - b)}\,ds.
\]
As functions of $b \in [0, \beta]$, the left-hand side is \emph{concave} (since $G_*(r) = -(1 - r)L_\infty(r) \le 0$ for $r \ge \tau$ and $G_*'(b) = -r - \lambda\log(1 - b)$ is convex), whereas the right-hand side is \emph{convex} (since $U'(b) \ge 1$ makes the denominator $U(b) - r + s(r - b) > 0$ positive, affine, and nondecreasing in $b$, so its reciprocal and $r - b$ are both nonnegative, nonincreasing, convex functions of $b$, whose product is convex). Hence it suffices to verify the endpoints $b = 0$ and $b = \beta$:
\begin{itemize}
\item At $b = 0$, $G_*(0) = \beta r = \lambda\cD(r/\tau, r/\tau - r)$ (because $L_\infty(\tau) = 0$), and $U(0) \ge r/\tau$ gives $\lambda\cD(U(0), U(0) - r) \le G_*(0)$.
\item At $b = \beta$, write $U := U(\beta)$. Since $U - \beta \ge U(0) \ge 1/f(x)$, we have $z := \frac{r - \beta}{U - \beta} \le \beta y f(x) \le \frac{8}{41}\cdot\frac{6}{7}y(2 - y) < \frac{1}{5}$. The upper bound of~\eqref{eq:E2} gives $\cD(U - \beta, U - r) \le \frac{(r - \beta)^2}{2[U - \beta - 2(r - \beta)/(3 - z)]}$ (by $\frac{1}{3}(\frac{2}{1 - z} + 1) = \frac{3 - z}{3(1 - z)} \le \frac{1}{1 - 2z/(3 - z)}$). Using $2/(3 - z) < 5/7$, $\beta(1 + 5y/7 - y^2/3) \le \frac{8}{41}(1 + \frac{75}{196}) < \frac{27}{100}$, and $U \ge y^2 + 27/100$, the denominator in brackets satisfies $U - \beta - \frac{2(r - \beta)}{3 - z} \ge U - \beta - \frac{5}{7}\beta y \ge y^2(1 - \beta/3)$, so
\[
\cD(U - \beta, U - r) \le \frac{\beta^2 y^2}{2 y^2(1 - \beta/3)} = \frac{\beta^2}{2(1 - \beta/3)} \le \cD(1 - \beta, 1) = \frac{G_*(\beta)}{\lambda}
\]
by the lower bound of~\eqref{eq:E2}.
\end{itemize}
This proves~\eqref{eq:A6} for all $b \le \beta$.

\subsection{Affine log-cutoff comparison when $b \ge \beta$}\label{subsec:large-b}

Now suppose $\beta \le b < 1 - h$, and choose any cutoff $c \in [e^{-h}, 1]$; since $\max(b, r_F) < e^{-h}$, we have $c > \max(b, r_F)$. Holding $q_F$ fixed in~\eqref{eq:A2} and expanding $\int_0^1 q_F L'_0 - I_c(F) - \beta M$ in $F(s)$ shows that $F(s)$ has coefficient $0$ on $(c, 1)$, $\lambda\bigl(q_F(s) - (1/c - 1)\bigr) \ge 0$ on $(b, c)$ (as $q_F(s) \ge v/c - 1 > 1/c - 1$), and $\lambda q_F(s) - \beta \ge \lambda(v/\max(b, r_F) - 1) - \beta > \lambda(1/\lambda - 1) - \beta = 0$ on $(0, b)$. Replacing $F$ by $\bar{F}$ therefore only increases the difference, reducing~\eqref{eq:A3} to
\begin{equation}\label{eq:A-bar-target}
\bar{T}(v) - I_c(\bar{F}) \le h\delta v + \beta\log m.
\end{equation}

Write $x := b - \beta \ge 0$, $u := 1 - b$, $L := \log(1/\tau) < 613/600$, $\eta := 9/40$, and $\kappa := 1 - \eta = 31/40$. Note from Appendix~\ref{app:constants} and~\eqref{eq:E2} that $5/9 < h < 9/16$ and $\cD(\lambda, 1) \le \frac{\beta^2}{2} + \frac{\beta^3}{6\lambda} < \frac{(8/41)^2}{2} + \frac{(8/41)^3}{6(33/41)} < \frac{1}{48}$.

\paragraph{Step 1: Upper bound on $u\bar{T}(v)$.}
Let $F^{(v)}(s) := w/(v - s)$ on $[0, 1]$. Integrating against $F^{(v)}$ over $[\tau, 1]$ gives
\[
u\int_\tau^1 \left(\frac{v}{s} - 1\right)\bigl(\lambda F^{(v)}(s) - 1\bigr)\,ds = u\bigl[1 - \tau + (\lambda w - v)L\bigr] = u(1 - h) + x L(v - 1),
\]
using $1 - \tau - \beta L = 1 - h$ and $u(\lambda w - v) = \lambda(1 + (v - 1)m)u - u v = (b - \beta)(v - 1) = x(v - 1)$. Compared to $u\bar{T}(v) = u\int_r^1 (v/s - 1)(\lambda\bar{F}(s) - 1)\,ds$, where $r \ge \tau$ is the root of $\bar{L}_0$ and $\lambda\bar{F}(s) \ge 1$ on $[\tau, 1]$ (since $\lambda/(1 - \tau) > 1$ and $m \ge 1/\lambda$), the excess over $[\tau, r]$ is at least
\begin{align*}
u\left(\frac{v}{r} - 1\right)\int_\tau^r (\lambda\bar{F} - 1)\,ds
&= \lambda u\left(\frac{v}{r} - 1\right)\int_0^\tau \left(\frac{1}{1 - s} - \bar{F}(s)\right)ds \\
&= \lambda(v - 1)\left(\frac{v}{r} - 1\right)\int_0^\tau \frac{(s - b)_+}{(1 - s)(v - s)}\,ds,
\end{align*}
using $\int_0^\tau (\lambda/(1 - s) - 1) = 0 = \int_0^r (\lambda\bar{F} - 1)$. When $b < \tau$, lowering the cap intersection from $b$ to $\beta$ only decreases $\bar{F}$, so at $r$ we have $\lambda\cD(v - \beta, v - r) \le G_*^{\text{at }\beta}(\beta) = \lambda\cD(\lambda, 1) < \lambda/48$, whence~\eqref{eq:E1} gives $\frac{(r - \beta)^2}{2(v - \beta)} < \frac{1}{48}$. Since $r \in (\tau, 7/12)$ and $(1 - 3r/2)(r - 1/5) > 1/24$ on $[1/3, 7/12]$, we get
\[
\frac{v/r - 1}{v - b} \ge \frac{1}{r}\left(1 - \frac{r - \beta}{v - \beta}\right) > \frac{1}{r}\left(1 - \frac{1}{24(r - 1/5)}\right) > \frac{3}{2}.
\]
Using $v - s \le v - b$ on $[b, \tau]$ and~\eqref{eq:E2} on $\int_b^\tau \frac{s - b}{1 - s}\,ds = \cD(1 - b, 1 - \tau) \ge \frac{3(\tau - b)^2}{2[2(1 - \tau) + 1 - b]} \ge \frac{2}{3}(\tau - b)^2$, the product is at least $\frac{3}{2}\cdot\frac{2}{3}\lambda(\tau - b)^2(v - 1)$, yielding
\begin{equation}\label{eq:A8}
u\bar{T}(v) \le u(1 - h) + \bigl[x L - \lambda(\tau - b)_+^2\bigr](v - 1).
\end{equation}

\paragraph{Step 2: Lower bound on $u I_c(\bar{F})$.}
Set $z := \log(1/c) \in [0, h]$ and $d := b + \beta(v - b)$. Extending $\bar{F}(s) = w/(v - s)$ to $[b, v)$, we have $u\bar{L}'_b(s) = (s - d)/(v - s)$, whose minimum on $[b, v)$ is attained at $s = d$ with value $u\bar{L}_b(d) = -(v - b)\cD(\lambda, 1)$. Using $e^z \le (1 + z/2)/(1 - z/2)$ on $[0, 9/16]$ (so $(e^z - 1)/z \le 1/(1 - z/2) \le 32/23$) and $\beta + \cD(\lambda, 1)(e^z - 1)/z < \frac{8}{41} + \frac{1}{48}\cdot\frac{32}{23} < \frac{9}{40} = \eta$,~\eqref{eq:A5} gives
\begin{equation}\label{eq:A9}
u I_c(\bar{F}) = u(e^z - 1)\bar{L}_b(c) + \int_{e^{-z}}^1 \left(1 - \frac{d}{s}\right)ds \ge 1 - e^{-z} - \bigl[b + \eta(v - b)\bigr]z.
\end{equation}

\paragraph{Step 3: Linear choice of $z = \log(1/c)$.}
Comparing both the value at $v = 1$ and the slope in $v - 1$ between~\eqref{eq:A8}--\eqref{eq:A9} and $u(h\delta v + \beta\log m) = h b + \beta u\log(1/u) + h b(v - 1)$,~\eqref{eq:A-bar-target} holds provided we choose $z \in [0, h]$ satisfying
\begin{equation}\label{eq:A10}
1 - e^{-z} - (1 - \kappa u)z \ge u - h + \beta u\log u \qquad \text{and} \qquad \eta z \le h b - x L + \lambda(\tau - b)_+^2.
\end{equation}
If $x \ge 1/5$, then $b \ge \frac{11}{57} + \frac{1}{5} = \frac{112}{285}$, so $h/u - \beta\log u \ge \frac{5/9}{1 - b} + \frac{11}{57}(b + b^2/2) > 1$, meaning $u - h + \beta u\log u < 0$ and $z = 0$ (i.e.,~\eqref{eq:A4}) already suffices. For $0 \le x \le 1/5$, set $z := h(1 - 5x) \in [0, h]$.
\begin{itemize}
\item In the first inequality of~\eqref{eq:A10}, the right-hand side is convex in $x$ while the left-hand side has second derivative $5h(2\kappa - 5h e^{-z}) < 0$ (as $e^{-z} \ge e^{-h} = e^{\beta\log 2}/2 > 1/2$, in fact $h < 9/16 \implies e^{-h} > 1 - 9/16 + \frac{81}{512} > \frac{9}{16}$, so $5h e^{-z} > 5\cdot\frac{5}{9}\cdot\frac{9}{16} = \frac{25}{16} > \frac{31}{20} = 2\kappa$) and is concave. At $x = 1/5$ ($z = 0$), it holds as just checked. At $x = 0$ ($b = \beta, u = \lambda, z = h$), integrating $e^{-h t} \ge 1 - \frac{9}{16}t + \frac{1}{2}(\frac{9}{16}t)^2 - \frac{1}{6}(\frac{9}{16}t)^3$ on $[0, 1]$ gives $(1 - e^{-h})/h > 16/21$, while $-\beta\log\lambda \ge 2\beta^2/(2 - \beta) > 242/5871$ at $\beta > 11/57$; dividing by $\lambda$ gives
\[
\left(\frac{1 - e^{-h}}{h} + \kappa\lambda\right)\log 2 - 1 - \beta\log\lambda > \left(\frac{16}{21} + \frac{31}{40}\cdot\frac{33}{41}\right)\frac{9}{13} - 1 + \frac{242}{5871} > 0.
\]
\item For the second inequality of~\eqref{eq:A10}, let $p_1 := 4/25$. Since $h = (1 - \beta)\log 2 > \frac{33}{41}\cdot\frac{9}{13} = \frac{297}{533}$, we have $(1 + 5\eta)h - L > \frac{17}{8}\cdot\frac{297}{533} - \frac{613}{600} > \frac{4}{25} = p_1$. Completing the square in $b$ (and noting $h > p_1$) gives
\[
h b - x L + \lambda(\tau - b)_+^2 - \eta h(1 - 5x) \ge \lambda(\tau - b)_+^2 + p_1(b - \beta) - (\eta - \beta)h \ge p_1(\tau - \beta) - (\eta - \beta)h - \frac{p_1^2}{4\lambda} > 0,
\]
evaluating at $\tau > 9/25$, $\beta > 11/57$, $h < 9/16$, and $\lambda > 4/5$: $\frac{4}{25}(\frac{9}{25} - \frac{11}{57}) - (\frac{9}{40} - \frac{11}{57})\frac{9}{16} - \frac{5}{16}(\frac{4}{25})^2 > 0$.
\end{itemize}
Both inequalities in~\eqref{eq:A10} hold, proving~\eqref{eq:app-target} in full.

\subsection{Counterexample to pure slope comparison}\label{subsec:slope-counterexample}

To see why $Y'_q(v)$ need not dominate $Y'_p(t)$, take three seller atoms at $0, 1/3, 1/2$ with cumulative masses $F(0) = 1$, $F(1/3) = 3/2$, $F(1/2) = 15/8$. At $t = 1$, $p(1) = 0$; for $v \in (1, 7/6]$, $p(v) = 1/3$. On $[1/3, 7/6]$, the average cumulative mass at $v = 7/6$ is $\frac{1}{5/6}\bigl(\frac{3}{2}\cdot\frac{1}{6} + \frac{15}{8}\cdot\frac{2}{3}\bigr) = \frac{9}{5} = \frac{6}{5}\cdot\frac{3}{2}$, so $\lambda < 5/6$ and convexity force $L_{1/3} \le 0$ on $[1/3, 7/6]$ and $Y'_{1/3}(v) \equiv \frac{3}{2}h$. Yet $L_0(9/16) = \lambda\cdot\frac{269}{384} - \frac{9}{16} > 0$ (since $\lambda > 4/5$), so $Y'_0(1) - h \ge (\frac{15}{8}\lambda - 1)\log\frac{16}{9} > \frac{1}{2}\cdot\frac{4}{7} > \frac{h}{2}$, giving $Y'_0(1) > \frac{3}{2}h = Y'_{1/3}(v)$ on $(1, 7/6]$.

\section{Analytic Bounds on the Critical Constants}\label{app:constants}

In this appendix we give a brief pen-and-paper proof of all rational bounds on $\tau, \lambda, \beta, h, \log 2$ used in Section~\ref{sec:reference-curves} and Appendix~\ref{app:tangent-extension}. Express the logarithmic mean of $1 - x$ and $1$ as
\[
m(x) := \frac{x}{-\log(1 - x)} = \int_0^1 (1 - x)^s\,ds, \qquad \beta(x) := 1 - m(x), \qquad \tilde{f}(x, c) := x + c\log\frac{2}{x}.
\]
The critical system~\eqref{eq:critical-system} is equivalent to $\lambda = m(\tau)$, $\beta = \beta(\tau)$, and $\tilde{f}(\tau, \beta(\tau)) = \log 2$. By strict convexity of $s \mapsto (1 - x)^s$ and its derivatives in $x$, $\beta(x)$ is strictly increasing and convex on $(0, 1)$ with $\beta(0^+) = 0$ and $0 < \beta(x) < x$, while $\tilde{f}(x, c)$ is strictly increasing in both variables for $0 < c < x \le 1/2$ ($\partial_x \tilde{f} = 1 - c/x > 0$). For any $q > 1$, setting $u := (q - 1)/(q + 1) \in (0, 1)$ and expanding $1/(1 - s^2) = \sum_{j=0}^{n-1} s^{2j} + s^{2n}/(1 - s^2)$ in $\log q = 2\int_0^u \frac{ds}{1 - s^2}$ gives, for $n \in \{1, 2\}$ with $P_1(u) := 2u$ and $P_2(u) := 2u + 2u^3/3$,
\begin{equation}\label{eq:log-rational-bounds}
\frac{2 u^{2n+1}}{2n + 1} < \log q - P_n(u) = 2\int_0^u \frac{s^{2n}}{1 - s^2}\,ds < \frac{2 u^{2n+1}}{(2n + 1)(1 - u^2)}.
\end{equation}

\begin{lemma}[Coarse rational bounds]\label{lem:coarse-constants}
The critical constants satisfy~\eqref{eq:coarse-bounds}: $4/5 < \lambda < 5/6$, $8/15 < h < 7/12$, and $1 - \lambda^2 < \tau < 2\beta$.
\end{lemma}

\begin{proof}
Applying the midpoint and chord bounds to the convex integrand $s \mapsto (1 - \tau)^s$ on $[0, 1]$ gives $\sqrt{1 - \tau} < \lambda < 1 - \tau/2$, which rearranges immediately to $1 - \lambda^2 < \tau < 2\beta$. By~\eqref{eq:log-rational-bounds}, $u = 1/3$ ($q = 2, n = 1$) gives $2/3 < \log 2 < 3/4$ (in fact $2/3 + 2/(81\cdot 8/9) < 7/10$), $u = 1/2$ ($q = 3, n = 1$) gives $\log 3 < 1 + 1/9 < 4/3$, and $u = 1/4$ ($q = 5/3$) gives $2\log(5/3) > 1$. If $\beta \ge 1/5$, then $\lambda \le 4/5$ and $\tau > 1 - 16/25 = 9/25$; since $x - (\log x)/5$ increases for $x > 1/5$, $h = \tau - \beta\log\tau \ge \frac{9}{25} + \frac{1}{5}\log\frac{25}{9} > \frac{9}{25} + \frac{1}{5} = \frac{14}{25} > \frac{4}{5}\cdot\frac{7}{10} > \frac{4}{5}\log 2 \ge h$, a contradiction. If $\beta \le 1/6$, then $\lambda \ge 5/6$ and $\tau < 2\beta \le 1/3$; since $x - \beta\log x$ increases for $x > \beta$, $h < \frac{1}{3} + \frac{1}{6}\log 3 < \frac{1}{3} + \frac{2}{9} = \frac{5}{9} = \frac{5}{6}\cdot\frac{2}{3} < \frac{5}{6}\log 2 \le h$, a contradiction. Thus $4/5 < \lambda < 5/6$, and $h = \lambda\log 2 \in \bigl(\frac{4}{5}\cdot\frac{2}{3}, \frac{5}{6}\cdot\frac{7}{10}\bigr) = (8/15, 7/12)$.
\end{proof}

\begin{lemma}[Refined rational bounds for Appendix~\ref{app:tangent-extension}]\label{lem:fine-constants}
We have
\begin{equation}\label{eq:fine-bounds}
\frac{9}{25} < \tau < \frac{4}{11}, \qquad \frac{11}{57} < \frac{23}{119} < \beta < \frac{8}{41}, \qquad \frac{9}{13} < \log 2 < \frac{25}{36}, \qquad \log\frac{1}{\tau} < \frac{613}{600}.
\end{equation}
\end{lemma}

\begin{proof}
Evaluating~\eqref{eq:log-rational-bounds} at $u = 1/3$ ($q = 2$) with $n = 2$ below and $n = 1$ above yields $\frac{9}{13} < \frac{2}{3} + \frac{2}{81} + \frac{2}{1215} < \log 2 < \frac{2}{3} + \frac{1}{36} = \frac{25}{36}$. Evaluating at $u = 1/4$ ($q = 5/3, n = 2$) gives $\frac{49}{48} < 2\log\frac{5}{3} = \log\frac{25}{9} < 1 + \frac{1}{48} + \frac{1}{1200} = \frac{613}{600}$.

Set $x_0 := 9/25 = 1 - (4/5)^2$, and compare $b_0 := \beta(x_0) = 1 - \frac{x_0}{2\log(5/4)}$ with $a_0 := \frac{\log 2 - x_0}{\log 2 + \log(25/9)}$ (which satisfies $\tilde{f}(x_0, a_0) = \log 2$). At $u = 1/9$ ($q = 5/4, n = 1$),~\eqref{eq:log-rational-bounds} gives $4(\frac{1}{9} + \frac{1}{2187}) < 2\log\frac{5}{4} < 4(\frac{1}{9} + \frac{1}{2160})$, whence $\frac{22}{41}x_0 < \frac{23}{119} < b_0 < \frac{6}{31}$. Meanwhile, $a_0$ increases with $\log 2$, so
\[
\frac{6}{31} < \frac{9/13 - 9/25}{9/13 + 613/600} < a_0 < \frac{25/36 - 9/25}{25/36 + 49/48} < \frac{8}{41}.
\]
Because $b_0 < a_0$, we have $\tilde{f}(x_0, \beta(x_0)) < \tilde{f}(x_0, a_0) = \log 2 = \tilde{f}(\tau, \beta(\tau))$, which forces $\tau > x_0 = 9/25$ (and hence $\log(1/\tau) < \log(25/9) < 613/600$) and $\beta = \beta(\tau) > b_0 > 23/119 > 11/57$. Conversely, $\tilde{f}(x_0, a_0) = \tilde{f}(\tau, \beta)$ and $\tau > x_0$ force $\beta < a_0 < 8/41$. Finally, convexity of $\beta(x)$ with $\beta(0^+) = 0$ implies that $\beta(x)/x$ is nondecreasing, so $\beta/\tau \ge b_0/x_0 > 22/41$, and dividing $\beta < 8/41$ by $\beta/\tau > 22/41$ yields $\tau < 4/11$.
\end{proof}

\section{Necessity of the Fixed-Offer Criterion and Finite-Support Hard Instances}\label{app:necessity}

In this appendix we prove the necessity half of Theorem~\ref{thm:fixed-offer-criterion} and establish Part~2 of our Main Result.

\begin{theorem}[General two-ended finite-support hard instances]\label{thm:main-upper}
Let $F, \widetilde{F}, A, \widetilde{A} \in \cP$ with $m := m_F > 1$. There exists a sequence of pairs of independent finite-support probability distributions on $[0, 1]$ such that in every market of the sequence, $0 < \FB < \infty$, every buyer and seller type with positive optimal profit has a unique profit-maximizing offer, and
\begin{equation}\label{eq:C1-ratio}
\frac{\SO + \BO}{\FB} \longrightarrow \frac{2 g_{\widetilde{F}}/(m - 1) + g_A + g_{\widetilde{A}}}{2\cW(F, \widetilde{F})/(m - 1) + \cW(A, \widetilde{A})}.
\end{equation}
In particular, taking $F = F_M$ and $\widetilde{F} = A = \widetilde{A} = F_N$ for any real numbers $M, N \ge 2$ yields finite-support markets with unique positive-profit optimal offers whose ratio $\RO/\FB = (\SO + \BO)/(2\FB)$ converges to
\begin{equation}\label{eq:C3-entropy-ratio}
\frac{M g_N}{2\bigl[K(M) + M K(N)\bigr]} = \frac{1 + \log N}{2\bigl[\cH(1/M) + N\cH(1/N)\bigr]}.
\end{equation}
\end{theorem}

Notice that the limiting fraction in~\eqref{eq:C1-ratio} falls strictly below $\lambda$ if and only if $(F, \widetilde{F})$ and $(A, \widetilde{A})$ violate~\eqref{eq:fixed-offer-criterion}, proving necessity in Theorem~\ref{thm:fixed-offer-criterion}, while setting $(M, N) = (2, N_*)$ in~\eqref{eq:C3-entropy-ratio} shows $\rho_{\RO} \le \rho_*$.

\begin{proof}
First discretize $F, \widetilde{F}, A, \widetilde{A}$: rounding each associated measure on $[0, 1)$ upward onto the uniform grid $\{k/n : 0 \le k < n\}$ and discarding mass rounded to $1$ preserves the unit atom at $0$ and only lowers cumulative functions, keeping all four distributions in $\cP$. As $n \to \infty$, total masses and cumulative functions converge almost everywhere on $[0, 1)$, so every term in~\eqref{eq:C1-ratio} converges (with $m_n \to m > 1$). We may therefore assume that $F, \widetilde{F}, A, \widetilde{A} \in \cP$ already have \emph{finite support} in $[0, 1)$, with $m = m_F > 1$. Choose $\delta \in (0, 1/4)$ so that all positive support points of all four measures lie in $[\delta, 1 - \delta]$, and pick $L > \max\{m_F, m_{\widetilde{F}}, m_A, m_{\widetilde{A}}\} + 2$. Write $(dF)^+$ for the positive-cost part of the measure $dF$ (removing the unit atom at $0$), and define the maps $R(x) := 1 - x$, $T_\epsilon(x) := \epsilon x$, $S_\epsilon(x) := x + \epsilon$, and $a_\epsilon := (1 - L\epsilon)/\epsilon$ for small $\epsilon > 0$.

\paragraph{Step 1: Single-ended recursive embedding.}
Consider pairs $(\mu, \nu)$ where $\mu$ is a finite-support seller probability measure on $[0, 1)$, $\nu$ is a finite-support nonnegative buyer measure on $(0, 1]$ satisfying $\nu([p, 1]) \le 1/p$ for all $p > 0$, and every positive-profit buyer type in $\supp\nu$ has a unique optimal offer against $\mu$. Denote their first-best and buyer-offering welfares by $(W_0, B_0)$. Starting from $(\mu_0, \nu_0) = (\delta_0, 0)$ (where $(W_0, B_0) = (0, 0)$), for any such pair $(\mu, \nu)$ with $z := \max\supp\mu < 1$ and sufficiently small $\epsilon > 0$, define
\[
\mu' := \frac{(T_\epsilon)_\#\mu + (S_\epsilon)_\#(dF)^+}{m}, \qquad
\nu' := a_\epsilon(T_\epsilon)_\#\nu + R_\#(d\widetilde{F}).
\]
Since $(dF)^+$ has total mass $m - 1 > 0$ on $[\delta, 1 - \delta]$, $\mu'$ is a finite-support probability measure on $[0, 1)$ (for $\epsilon < \delta$) whose maximum support point always carries a positive atom when $k \ge 1$ (and for $\mu_0 = \delta_0$, $z = 0$ has atom $\alpha = 1$). For $0 < p \le \epsilon$, $\nu'([p, 1]) \le a_\epsilon(\epsilon/p) + m_{\widetilde{F}} = (1 - L\epsilon)/p + m_{\widetilde{F}} \le 1/p$; for $p > \epsilon$, $\nu'([p, 1]) = \widetilde{F}(1 - p) \le 1/p$.

Against $\mu'$, scaled inner buyers $\epsilon y \in \supp(T_\epsilon)_\#\nu$ ($y \le 1$) lie strictly below $\delta + \epsilon$ and face a rescaled copy of $\mu$, retaining unique optimal offers and contributing $\frac{1 - L\epsilon}{m}(W_0, B_0)$. Any outer buyer $x \in \supp R_\#(d\widetilde{F}) \subset [\delta, 1]$ (note $\widetilde{F}(0) = 1$ places an atom at $x = 1$, and positive points of $\widetilde{F}$ map into $[\delta, 1 - \delta]$) achieves $m$ times profit equal to $x - b$ by offering $b := \epsilon z$. Offering below $b$ misses at least the top inner atom $\alpha := \mu(\{z\}) > 0$, yielding $m$-scaled profit at most $x(1 - \alpha) < x - \epsilon z$ once $\epsilon < \alpha\delta$; offering any outer seller point $s + \epsilon$ ($s \in [\delta, 1 - \delta]$, $s + \epsilon < x$) yields $m$-scaled profit $(x - s - \epsilon)F(s) \le (x - s - \epsilon)/(1 - s) \le x - \epsilon < x - \epsilon z$. Hence $b = \epsilon z$ is the unique optimal offer for every outer buyer. As $\epsilon \downarrow 0$, $(W'_0, B'_0) \to \frac{1}{m}\bigl((W_0, B_0) + (\cW(F, \widetilde{F}), g_{\widetilde{F}})\bigr)$. Because $1/m < 1$, iterating $k$ times with sufficiently small $\epsilon_1, \dots, \epsilon_k$ produces finite-support pairs $(\mu, \nu)$ (with $z = \max\supp\mu < 1$ and $\alpha = \mu(\{z\}) > 0$) approaching the fixed point
\begin{equation}\label{eq:C2-fixed-point}
(W_0, B_0) \longrightarrow \frac{1}{m - 1}\bigl(\cW(F, \widetilde{F}),\, g_{\widetilde{F}}\bigr).
\end{equation}

\paragraph{Step 2: Two-ended reflection across $(A, \widetilde{A})$.}
Fix $(\mu, \nu)$ from Step~1 (after $k \ge 1$ iterations, so $\alpha = \mu(\{z\}) > 0$) and form independent unnormalized finite-support seller and buyer measures on $[0, 1]$ by summing three separated blocks for small $\epsilon > 0$:
\[
\begin{aligned}
\mu_S &:= (T_\epsilon)_\#\mu + (S_\epsilon)_\#(dA)^+ + a_\epsilon(R \circ T_\epsilon)_\#\nu, \\
\mu_B &:= a_\epsilon(T_\epsilon)_\#\nu + (R \circ S_\epsilon)_\#(d\widetilde{A})^+ + (R \circ T_\epsilon)_\#\mu.
\end{aligned}
\]
The three blocks lie in $[0, \epsilon]$, $[\delta - \epsilon, 1 - \delta + \epsilon]$, and $[1 - \epsilon, 1]$, respectively. Low-block buyers $a_\epsilon(T_\epsilon)_\#\nu$ can only profitably buy from $(T_\epsilon)_\#\mu$, replicating Step~1 with buyer-offering welfare $(1 - L\epsilon)B_0$; by reflection $(S, B) \mapsto (1 - B, 1 - S)$ (which swaps $A \leftrightarrow \widetilde{A}$), high-block sellers $a_\epsilon(R \circ T_\epsilon)_\#\nu$ have unique positive-profit optimal offers in $(R \circ T_\epsilon)_\#\mu$ and contribute seller-offering welfare $(1 - L\epsilon)B_0$.

Every low- or middle-block seller $s \le 1 - \delta + \epsilon$ achieves profit $1 - s - \epsilon z$ by offering the lowest high-block buyer point $1 - \epsilon z$ (since $(R \circ T_\epsilon)_\#\mu$ has total mass $1$). Higher offers miss at least $\alpha = \mu(\{z\}) > 0$ and give at most $(1 - s)(1 - \alpha) < 1 - s - \epsilon z$ for small $\epsilon$. Offering a middle-block buyer price $p \in [\delta - \epsilon, 1 - \delta - \epsilon]$ gives upper tail $\widetilde{A}(1 - p - \epsilon) \le 1/(p + \epsilon)$ and profit at most $(p - s)/(p + \epsilon) \le 1 - s - \epsilon < 1 - s - \epsilon z$ (as $z < 1$). Offering a low-block buyer price $p = \epsilon x$ ($x \in (0, 1]$, $s < \epsilon$) gives upper tail at most $m_{\widetilde{A}} + a_\epsilon/x$ and profit at most $\epsilon x(m_{\widetilde{A}} + a_\epsilon/x) \le \epsilon m_{\widetilde{A}} + 1 - L\epsilon \le 1 - 2\epsilon < 1 - s - \epsilon z$. Thus $1 - \epsilon z$ is the unique optimal offer for all low- and middle-block sellers. By reflection, $\epsilon z$ is the unique optimal offer for all middle- and high-block buyers.

As $\epsilon \downarrow 0$, the unnormalized welfares satisfy $\BO \to B_0 + g_{\widetilde{A}}$, $\SO \to B_0 + g_A$, and $\FB \to 2 W_0 + \cW(A, \widetilde{A}) \ge \cW(A, \widetilde{A}) \ge 1$ (since $A(0) = \widetilde{A}(0) = 1$). Normalizing $\mu_S$ and $\mu_B$ to probability distributions preserves all ratios and unique optimal offers; sending $(W_0, B_0)$ to~\eqref{eq:C2-fixed-point} establishes~\eqref{eq:C1-ratio}, and Lemma~\ref{lem:platform-convolution} immediately specializes~\eqref{eq:C1-ratio} to~\eqref{eq:C3-entropy-ratio}.
\end{proof}

\end{document}